\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{53beba2c58ea96ceafb838f3447347729c6a373d038a6f4c915314f891cdb134}
\newcommand{\revb}{5c3f73c2b7125ce0c35ec1d6327caa10a8403462f5fcdeb0390690c76a6b5396}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\Fbar}[1]{\overline{\mathbb F}_{#1}}
\newcommand{\nset}[1]{[#1]}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\one}{\mathbf 1}
\newcommand{\pr}[1]{\pi_{#1}}
\newcommand{\zr}[1]{Z_{#1}}
\newcommand{\orth}[1]{#1^{\perp}}
\newcommand{\spn}[1]{\langle #1\rangle}
\newcommand{\dual}[1]{#1^{*}}
\newcommand{\Lch}[1]{L(#1)}
\newcommand{\Ach}[1]{A(#1)}
\newcommand{\Fch}[1]{F(#1)}
\newcommand{\Lb}[1]{L_{\mathrm b}(#1)}
\newcommand{\bases}[1]{\mathcal B(#1)}
\newcommand{\init}[3]{\mathcal I(#1,#2,#3)}
\newcommand{\vb}[1]{[#1]}
\newcommand{\prism}[2]{M_{#1,#2}}
\newcommand{\Pts}[2]{E_{#1,#2}}
\newcommand{\Par}[1]{\mathcal Q_{#1}}
\newcommand{\fD}{\mathcal D}
\newcommand{\CN}[1]{C_{#1}}
\newcommand{\prk}[2]{r_{#1}(#2)}
\newcommand{\Hch}[1]{H(#1)}
\newcommand{\Spec}[4]{S(#1,#2,#3,#4)}
\newcommand{\Rl}[2]{\mathcal R(#1,#2)}
\newcommand{\Cf}[1]{\mathcal C(#1)}
\newcommand{\xd}[2]{\Delta_{#1}(#2)}
\newcommand{\tsub}[2]{(#1-#2)_{+}}
\newcommand{\Dr}{\mathbb D}
\newcommand{\Ok}[1]{\mathcal O_{#1}}
\newcommand{\Fcyc}[2]{\mathcal F_{#1}(#2)}
\newcommand{\Eqv}[2]{\mathcal E_{#1}(#2)}
\DeclareMathOperator{\chr}{char}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\ord}{ord}

\title{Frobenius flock characteristic sets of matroids and existential difference equations}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Flock characteristic sets and difference equations}

\hypersetup{
  pdftitle={Frobenius flock characteristic sets of matroids and existential difference equations},
  pdfauthor={Yifeng Li},
  pdfsubject={We characterise the Frobenius flock characteristic sets of finite matroids. They are exactly the sets of primes p for which a fixed finite system of difference polynomial equations over the integers has a solution in a finite field of characteristic p, with finitely many automorphisms of that field chosen existentially. For every such set S and every finite set L contained in S we construct a simple matroid of rank three with linear characteristic set L, algebraic characteristic sets of the matroid and of its dual both equal to S, and Frobenius flock characteristic set S. Conversely, for a finite matroid these equalities force L to be finite and contained in S. This answers the question of Cartwright and Varghese on cofinite sets and gives examples defined by multiplicative orders and by automorphisms of number fields. For finite S=L, a separate construction gives such a matroid with, for every valuation with values in a linearly ordered abelian group, a weight whose minimising bases are linearly realisable only in characteristics in S. Every numbered statement of this paper is formalised in Lean 4.},
  pdfkeywords={matroid, characteristic set, Frobenius flock, algebraic matroid, difference equation, existential spectrum, matroid valuation, rank three, formal verification}
}

\appto\biburlsetup{}
\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
We characterise the Frobenius flock characteristic sets of finite matroids. They are exactly the
sets of primes $p$ for which a fixed finite system of difference polynomial equations over $\Z$ has a
solution in a finite field of characteristic $p$, with finitely many automorphisms of that field
chosen existentially. For every such set $S$ and every finite set $L\subseteq S$ we construct a
simple matroid of rank three with linear characteristic set $L$, algebraic characteristic sets of the
matroid and of its dual both equal to $S$, and Frobenius flock characteristic set $S$. Conversely,
for a finite matroid these equalities force $L$ to be finite and contained in $S$. This answers the
question of Cartwright and Varghese on cofinite sets and gives examples defined by multiplicative
orders and by automorphisms of number fields. For finite $S=L$, a separate construction gives such a
matroid with, for every valuation with values in a linearly ordered abelian group, a weight whose
minimising bases are linearly realisable only in characteristics in $S$.
Every numbered statement of this paper is formalised in Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}

A matroid $M$ on a finite set $E$ has four characteristic sets (\cref{def:flock}): the linear
characteristic set $\Lch M$, the algebraic characteristic sets $\Ach M$ of $M$ and $\Ach{\dual M}$ of
its dual, and the Frobenius flock characteristic set $\Fch M$. Bollen, Draisma and Pendavingh
\cite{BollenDraismaPendavingh2018} introduced Frobenius flocks; following Cartwright and Varghese
\cite[p.~2]{CartwrightVarghese2024}, $\Fch M$ is the set of primes $p$ for which $M$ has a Frobenius
flock representation in characteristic $p$. We write $\Hch M=(\Lch M,\Ach M,\Ach{\dual M},\Fch M)$,
and $\Hch M=(l,s,t,f)$ means equality in each entry. This paper determines which sets are Frobenius
flock characteristic sets: they are the sets of primes at which a fixed finite system of difference
equations over $\Z$ has a solution in a finite field, with finitely many existentially chosen
automorphisms of the same finite field, and each of them is realised, together with any finite subset
of it as linear characteristic set, by a simple matroid of rank three.

Let $m,k\in\N$. A \emph{difference polynomial} in $m$ variables and $k$ automorphism symbols is a
term built from variables $X_i$ ($i\in\nset m$) and integer constants by sum, product, negation and
the unary symbols $s_j$ ($j\in\nset k$). For a field $K$, automorphisms
$\sigma=(\sigma_j)_{j\in\nset k}$ of $K$ and $x\in K^m$, the value $f^\sigma(x)\in K$ of such a term
$f$ is defined recursively: $X_i$ takes the value $x_i$, an integer its image in $K$, sums, products
and negatives are taken in $K$, and $s_j(g)$ takes the value $\sigma_j(g^\sigma(x))$. For finite
lists $e$ and $d$ of difference polynomials in $m$ variables and $k$ symbols let $\Spec mked$ be the
set of primes $p$ for which there are a finite field $K$ with $\chr K=p$, $\sigma\in(\Aut K)^k$ and
$x\in K^m$ with $f^\sigma(x)=0$ for every $f$ in $e$ and $f^\sigma(x)\ne0$ for every $f$ in $d$; the
field $K$ need not be a prime field. A set $s\subseteq\N$ is an \emph{existential spectrum} if
$s=\Spec mked$ for some $m$, $k$, $e$ and $d$. For $l,s\subseteq\N$ let $\Rl ls$ be the assertion
that there are $n\in\N$ and a matroid $M$ on $\nset n$ with full ground that is simple of rank three
(\cref{def:flock}(f)) and has $\Hch M=(l,s,s,s)$, and let $\Cf s$ be the assertion that $\Rl lt$
holds for every $t\subseteq\PP$ such that $s\setminus t$ and $t\setminus s$ are finite and every
finite $l\subseteq t$.

\begin{theorem}\label{thm:spectra}
Let $s\subseteq\N$. The following are equivalent.
\begin{enumerate}[label=(\roman*)]
\item There are $n\in\N$ and a matroid $M$ on $\nset n$ with full ground and $\Fch M=s$.
\item $s$ is an existential spectrum.
\item $s=\Spec mke\varnothing$ for some $m,k\in\N$ and some finite list $e$ of difference
polynomials in $m$ variables and $k$ automorphism symbols.
\item $\Rl\varnothing s$.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{thm:prescription}
Let $l,s\subseteq\N$. The following are equivalent: (i) there are $n\in\N$ and a matroid $M$ on
$\nset n$ with full ground and $\Hch M=(l,s,s,s)$; (ii) $\Rl ls$; (iii) $s$ is an existential
spectrum, $l$ is finite and $l\subseteq s$. Moreover, if $s$ is an existential spectrum, then $\Cf s$
holds.
\end{corollary}

The last assertion follows from (iii)$\Rightarrow$(ii), since by \cref{lem:operations}(f) every
$t\subseteq\PP$ with $s\setminus t$ and $t\setminus s$ finite is an existential spectrum. Kahn
\cite{Kahn1982} shows that every finite set of primes is the linear and the skew characteristic set
of some matroid, and B\'erczi et al.\ \cite[Proposition~2.5]{BercziEtAl2026} state that every finite
set of primes, and every set containing $0$ and all but finitely many primes, is the linear
characteristic set of a computable connected matroid of rank three.

For finite sets of primes, a construction independent of the one behind \cref{thm:prescription}
adds a valuation clause.

\begin{theorem}\label{thm:main}
Let $C\subseteq\PP$ be finite. There are $n\in\N$, a matroid $M$ on $\nset n$ and a set $\fD$ of
bases of $M$ such that $n=102$ if $C=\varnothing$, $M$ has full ground, $M$ is simple of rank three,
$\Hch M=(C,C,C,C)$, $\Lb S\subseteq C$ for every $S$ with $\fD\subseteq S\subseteq\bases M$, and for
every linearly ordered abelian group $R$ and every $R$-valued matroid valuation $\nu$ of $M$ there is
$a\colon\nset n\to R$ with $\fD\subseteq\init M\nu a$.
\end{theorem}

The additional conclusion is the valuation obstruction: as $\fD\subseteq\init M\nu a\subseteq\bases M$,
it gives $\Lb{\init M\nu a}\subseteq C$. The construction also gives a $102$-point example when
$C=\varnothing$.

Cartwright and Varghese \cite{CartwrightVarghese2024} state that for every finite $C\subseteq\PP$
some matroid $M$ has $\Lch M=\Ach M=C$ (Proposition~9, pp.~6--7), and that for every Gordon--Brylawski
set $C$, the sets satisfying the condition of their Definition~17, some matroid $M$ has
$\Lch M=\Ach M=\Fch M=C$ (Theorem~6, p.~3). For the matroid $M$ of their three-row matrix they state
$\Fch M\subseteq C$ in general and $\Fch M=C$ under that condition (Proposition~19,
pp.~18--19); for the column matroid $M$ of the integer matrix $N(n)$ obtained from the binary expansion of $n=1+\prod_{p\in C}p$, reduced
over the prime field of one prime $p_1\in C$, Gordon \cite[Theorems~5 and~6, pp.~70--71]{Gordon1988}
proves under the same condition $\Ach M=\Lch M=C$, attributing the construction and Theorem~5 to
Brylawski \cite{Brylawski1982}. For one prime $p$, Bollen \cite[Theorems~6.8 and~6.11,
pp.~90--91]{Bollen2018} proves that over a field of characteristic $p$ with an automorphism every
linear flock of the Lazarson matroid $M_p$, and of the Reid geometry $N_p$, has an index at which it
realises the matroid, and that in other characteristics no such flock exists. Bollen, Draisma and
Pendavingh \cite[Lemma~55 and Theorem~56, pp.~19--20]{BollenDraismaPendavingh2018} show that for
every real valuation of the Lazarson matroid $M_n$, $n\ge2$, one weight retains all noncentral bases,
and derive that $M_n$ is algebraic in characteristic $p$ only if $p\mid n$. \Cref{thm:main} holds for
every finite set $C$ of primes, and its valuation clause develops the retention method of Bollen,
Draisma and Pendavingh.

Cartwright and Varghese ask whether the flock characteristic set can be an arbitrary cofinite set
\cite[p.~3, after Theorem~3]{CartwrightVarghese2024}. The following corollary answers this.

\begin{corollary}\label{cor:cofinite}
For every $t\subseteq\PP$ with $\PP\setminus t$ finite and every finite $l\subseteq t$, $\Rl lt$
holds.
\end{corollary}

It follows from \cref{thm:prescription}, (iii)$\Rightarrow$(ii), since by \cref{lem:operations}(f)
every such $t$ is an existential spectrum. For $l=\varnothing$ and $t=\{p\in\PP:p\nmid N\}$ with
$N>0$, \cref{prop:reciprocal} gives an explicit witness on exactly $116(N-1)+47$ points, and every
$t\subseteq\PP$ with $\PP\setminus t$ finite has, for some $N>0$, a witness of $\Rl\varnothing t$ on
$\nset{116(N-1)+47}$.

Other existential spectra come from arithmetic. \Cref{thm:arithmetic} proves $\Cf s$ for sets $s$
defined by multiplicative orders modulo $p$, for instance the set of odd primes $p$ modulo which $2$
has odd multiplicative order, and for sets defined by Frobenius elements in Galois number fields and
by equivariant reductions of rings of integers of number fields.

\paragraph{The forward implication.} The forward implication eliminates the unbounded integral
valuation from the finite-field description of flock representability.
\Cref{sec:systems,sec:matrices,sec:records} prove that (i) implies (ii) in \cref{thm:spectra}. A
flock representation of $M$ in characteristic $p$ determines one integral valuation $\nu$ of $M$
(\cref{prop:integral-valuation}), and \cref{lem:finite-field} turns it into nonzero coefficients over
a finite field of characteristic $p$ with an automorphism $\sigma$ that satisfy the exchange equations
\eqref{eq:exchange}, in which $\sigma$ occurs with the exponents $\nu(B-i+j)-\nu(B)$. These exponents
depend on $\nu$, and $M$ has infinitely many integral valuations. The proof therefore keeps only a
finite record of $\nu$: the equalities among sums of two of its values, together with its initial
families. For each record we allow a new existentially quantified integral function $\mu$ satisfying
its linear conditions, and we require the exchange equations with the exponents of $\mu$ on every
family of the record. The original valuation is an admissible choice in the forward direction.
Conversely, from any solution of these new equations we construct a valuation $\rho=q\nu+\mu$
realising the required matrix criterion: for $q$ a multiple of the order of $\sigma$ that is large
compared with the differences of $\mu$, $\rho$ is again a valuation of $M$, rounding a weight for
$\rho$ to the cells of $\nu$ after a uniform shift places its initial families inside those of $\nu$,
and $\sigma^q=1$ makes $\sigma^{\rho(B-i+j)-\rho(B)}=\sigma^{\mu(B-i+j)-\mu(B)}$. Expressed in
generators of the lattice of solutions, the exponents become integral linear forms, so each of the
finitely many records contributes an existential spectrum, and $\Fch M$ is their union
(\cref{prop:forward}).

\paragraph{The reverse implication.} The reverse implication encodes an arbitrary existential
difference system in one matroid of rank three while prescribing the finite linear characteristic
set. \Cref{sec:gates,sec:skew,sec:encoding,sec:prescription} prove $\Rl ls$ for every existential
spectrum $s$ and every finite $l\subseteq s$. A finite partial linear space defining a simple
rank-three matroid encodes additions and ordered products (\cref{lem:gates}, \cref{tab:gates}); on a
flock its line ratios obey the twisted multiplication $c_z=c_x\sigma^{w_x}(c_y)$ of
\cref{prop:homogeneous}. A flock distinguishes the weights of labels but need not distinguish their
leading coefficients. We therefore encode the inputs by separated sums, force the scalar weights to
vanish, and recover the operator actions from ordered products, so that an automorphism symbol
becomes a label whose weight is the exponent of $\sigma$ (\cref{lem:triples,lem:exponent,lem:operators}).
Additive polynomials with their Ore division ring of fractions supply algebraic representations of
$M$ and of $\dual M$ (\cref{lem:ore}, \cref{prop:skew-rows}(a)). Write $s=\Spec mkE\varnothing$ by
\cref{lem:operations}(g), let $N$ be the product of the primes in $l$, and add a variable $z$ and an
automorphism symbol $\tau$ with the equations
\[
\tau(z)-z=N,\qquad Nf=0\quad(f\in E).
\]
With every automorphism the identity, the first equation forces $N=0$, so the characteristic lies in
$l$, while for $p\in l$ all variables $0$ solve the system. Over a finite field either $p\mid N$, so
$p\in l\subseteq s$, or $N$ is invertible and $E$ is solved, so $p\in s$; for $p\in s$ a solution of
$E$ extends, with $\tau$ a large power of Frobenius, by a root of $z^{p^b}-z=N$ in an algebraically
closed field. For $s\ne\varnothing$ one configuration built from this system, independent of the
tested prime, has linear characteristic set $l$ and the other three characteristic sets equal to $s$
(\cref{prop:simultaneous}); for $s=\varnothing$ the witness is the $102$-point matroid of
\cref{thm:construction}(b). \Cref{sec:sums} proves the necessity in \cref{thm:prescription} and
the common base field of \cref{cor:common-field}. \Cref{sec:arithmetic}
proves \cref{thm:arithmetic}, and \cref{sec:reciprocal} proves \cref{prop:reciprocal}.

\paragraph{The ordered-group conclusion.} \Cref{sec:prism,sec:roots,sec:planes} prove
\cref{thm:main} on the prism $\prism N\ell$, with $N=\prod_{p\in C}p$ and a prime $\ell>N$ satisfying
\eqref{eq:avoid}. Additive relations along two cycles of transversals confine a prescribed family
$\fD$ of bases to characteristics dividing $N$ (\cref{prop:bases}); multiplication gates along the
binary word of $\ell$, as in \cref{tab:gates}, keep $\fD$ among the minimisers for every valuation
with values in a linearly ordered abelian group; and \cref{prop:transfer} turns this into the
exclusion of every other prime. \Cref{thm:construction} supplies the realisations, and for
$C=\varnothing$ the exclusion alone suffices, with $N=1$, $\ell=2$ and $102$ points
(\cref{thm:construction}(b)).

\paragraph{Formal verification.} Every numbered statement is verified in Lean~4 with Mathlib from
batches \texttt{B0178} and \texttt{B0181} of the repository \cite{clarelab2026math}, published by
the author, through the Lake projects \path{papers/P0058/lean} (on \texttt{B0178}: \cref{thm:main}
and the finite-set construction) and \path{papers/P0058/lean-spectra} (on \texttt{B0181}: the
classification, the prescription, the cofinite and the arithmetic results) of \cite{li2026math}.
\Cref{app:lean} names the results of the batches and the commits used and lists the declarations of
every numbered statement.

\section{Characteristic sets and initial bases}\label{sec:defs}

Here $0\in\N$, $\nset n=\{0,\dots,n-1\}$ and $\PP$ is the set of primes. For $N\in\N$ put
$\CN N=\{p\in\PP:p\mid N\}$; thus $\CN0=\PP$, $\CN1=\varnothing$, and $\PP\setminus\CN N$ is the set of
primes not dividing $N$. For $a,b\in\N$ we write $\tsub ab=\max(a-b,0)$. Sets of elements, fields,
field extensions and ordered groups lie in one fixed universe of sets, over which the quantifiers on
fields and groups range. The characteristic $\chr K\in\{0\}\cup\PP$ of a field $K$ generates the
kernel of $\Z\to K$. Independence of $(v_e)_{e\in I}$ is that of an indexed family. For a finite set
$U$ and $a\colon E\to R$ put $a(U)=\sum_{i\in U}a_i$, and $U-i+j=(U\setminus\{i\})\cup\{j\}$. A
matroid $M$ on a set $E$ has a ground set $E(M)\subseteq E$ and an independence predicate on all
subsets of $E$; $\bases M$ is its set of bases and $\dual M$ its dual, whose ground set is $E(M)$ and
whose bases are the complements in $E(M)$ of the members of $\bases M$. $M$ has \emph{full ground} if
$E(M)=E$. A \emph{linearly ordered abelian group} is an additive commutative group $R$ with a linear
order in which $x\le y$ implies $x+z\le y+z$; it need not be Archimedean.

\begin{definition}\label{def:flock}
Let $M$ be a matroid on a set $E$. In (a)--(c) let $E$ be finite, $K$ a field, $r\in\N$ and
$V=(V_a)_{a\in\Z^E}$ subspaces of $K^E$; for $i\in E$ let $e_i\in\Z^E$ be the unit vector and
$\one\in\Z^E$ the constant vector $1$, let $\pr i\colon K^E\to K$ be the coordinate at $i$,
$\zr i\colon K^E\to K^E$ replace it by $0$, and $\pr B\colon K^E\to K^B$ be restriction to
$B\subseteq E$.
\begin{enumerate}[label=(\alph*)]
\item $V$ is \emph{compatible of dimension $r$} if $\dim V_a=r$ and
$V_a\cap\ker\pr i=\zr i(V_{a+e_i})$ for all $a\in\Z^E$ and $i\in E$.
\item For $p\in\N$, $V$ is a \emph{Frobenius flock} of dimension $r$ and exponent $p$ if it is
compatible of dimension $r$ and $w\in V_{a+\one}\iff(w_j^p)_{j\in E}\in V_a$ for all $a$ and
$w\in K^E$.
\item The \emph{Frobenius flock characteristic set} $\Fch M$ is the set of primes $p$ for which there
are an algebraically closed field $K$ with $\chr K=p$, an $r\in\N$ and a Frobenius flock $V$ over $K$
of dimension $r$ and exponent $p$ such that for every $B\subseteq E$, $B\in\bases M$ if and only if
$\pr B|_{V_a}$ is bijective for some $a\in\Z^E$.
\item The \emph{linear characteristic set} $\Lch M$ is the set of $c\in\N$ for which there are a
field $K$ with $\chr K=c$, an $m\in\N$ and $v\colon E\to K^m$ such that for every $I\subseteq E$,
$I$ is independent in $M$ if and only if $(v_e)_{e\in I}$ is linearly independent over $K$.
\item $M$ is \emph{algebraic over} a field $K$ if there are a field $H$ with a $K$-algebra structure
and $x\colon E\to H$ such that for every $I\subseteq E$, $I$ is independent in $M$ if and only if
$(x_e)_{e\in I}$ is algebraically independent over $K$. The \emph{algebraic characteristic set}
$\Ach M$ is the set of $c\in\N$ such that $M$ is algebraic over some field $K$ with $\chr K=c$.
\item $M$ is \emph{simple of rank three} if its rank, in $\N\cup\{\infty\}$, is $3$ and every subset
of $E$ with at most two elements is independent.
\end{enumerate}
We write $B\sim a$ if $\pr B|_{V_a}$ is bijective, and say that $V$ has \emph{support} $M$ if for every
$B\subseteq E$, $B\in\bases M$ if and only if $B\sim a$ for some $a$. The tuple $\Hch M$ lists $\Lch M$,
$\Ach M$, $\Ach{\dual M}$ and $\Fch M$ in this order.
\end{definition}

\begin{definition}\label{def:valuation}
Let $M$ be a matroid on a set $E$, $R$ an additive commutative group with a linear order, and $\nu$ a
map from the finite subsets of $E$ to $R$.
\begin{enumerate}[label=(\alph*)]
\item $\nu$ is a \emph{matroid valuation} of $M$ if for all finite $U,V\in\bases M$ and every
$i\in U\setminus V$ there is $j\in V\setminus U$ with $U-i+j,\,V-j+i\in\bases M$ and
$\nu(U-i+j)+\nu(V-j+i)\le\nu(U)+\nu(V)$.
\item For a \emph{weight} $a\colon E\to R$, the \emph{initial family} $\init M\nu a$ is the set of
finite $U\in\bases M$ with $\nu(U)-a(U)\le\nu(V)-a(V)$ for every finite $V\in\bases M$.
\item For a set $S$ of finite subsets of $E$, $\Lb S$ is the set of $c\in\N$ for which there are a
field $K$ with $\chr K=c$, an $m\in\N$ and $v\colon E\to K^m$ such that for every finite $B\subseteq E$,
$B\in S$ if and only if $(v_e)_{e\in B}$ is linearly independent and
$\spn{v_e:e\in B}=\spn{v_e:e\in E}$.
\end{enumerate}
\end{definition}

Values of $\nu$ off $\bases M$ play no role, $\init M\nu a$ contains every minimiser, ties included,
and the span on the right in $\Lb S$ is that of the whole configuration $(v_e)_{e\in E}$, possibly
zero. If $\nu(B)=\sum_{e\in B}h_e+c$ for every finite $B\in\bases M$, then at $a=h$ every finite basis
has adjusted value $c$, so $\init M\nu h$ is the set of all finite bases; this includes $\nu=0$, $a=0$.
For finite $E$ and full ground, $\Lb S=\Lch M$ for the set $S$ of all bases, since vectors with
exactly these spanning independent subfamilies have, by extending independent sets to bases on either
side, exactly the independent sets of $M$ as independent subfamilies.

For $v\colon E\to K^m$ let $W(v)=\{(c\cdot v_e)_{e\in E}:c\in K^m\}$, and for $W\le K^E$ let
$\orth W=\{u:u\cdot w=0\text{ for all }w\in W\}$, with the dot product. We use four facts on a finite
set $E$, a field $K$ and a matroid $M$ on $E$.
\begin{enumerate}[label=(F\arabic*),ref=(F\arabic*)]
\item\label{fact:rows} $\dim W(v)=\dim\spn{v_e:e\in E}$, and $\pr B|_{W(v)}$ is bijective if and only
if $(v_e)_{e\in B}$ is linearly independent and $\spn{v_e:e\in B}=\spn{v_e:e\in E}$. Every $W\le K^E$
is $W(u)$ for some $k\in\N$ and $u\colon E\to K^k$, and $\pr B|_W$ is bijective for some $B\subseteq E$.
For $W\le K^E$, $\pr B|_W$ is bijective if and only if $\pr{E\setminus B}|_{\orth W}$ is. If $M$ has
full ground, then $\Lch{\dual M}=\Lch M$.
\item\label{fact:lin} $\Lch M\subseteq\Ach M$, also for a matroid on an arbitrary set. If $M$ has
full ground, then $\Lch M\subseteq\Ach M\cap\Ach{\dual M}$.
\item\label{fact:zero} $0\in\Ach M\iff0\in\Lch M$. If $M$ has full ground, then
$0\in\Ach{\dual M}\iff0\in\Ach M$.
\item\label{fact:finite} Let $M$ have full ground. If $0\notin\Lch M$, then $\Lch M$ is finite; if
$0\in\Lch M$, then $(\{0\}\cup\PP)\setminus\Lch M$ is finite. For every prime $p\in\Lch M$ there are
$m\in\N$ and $v\colon E\to\Fbar p^m$, and also a field $K'$ that is a finite extension of $\F_p$
together with $m'\in\N$ and $v'\colon E\to K'^{m'}$, such that for every $I\subseteq E$, $I$ is
independent in $M$ if and only if $(v_e)_{e\in I}$ is linearly independent, and if and only if
$(v'_e)_{e\in I}$ is.
\end{enumerate}

\ref{fact:rows} is rank--nullity and double annihilation in $K^E$; for its last claim, if $v$ realises
$M$, full ground makes the bijective sets of $W(v)$ the bases of $M$ and those of $\orth{W(v)}=W(u)$
their complements, the bases of $\dual M$, so $u$ realises $\dual M$ by the remark after \cref{def:valuation}, and the same argument for $\dual M$
gives equality. \ref{fact:lin} uses the linear forms $\sum_jv_{ej}X_j$ in $K(X_1,\dots,X_m)$ and
\ref{fact:rows}. For \ref{fact:zero}, in characteristic $0$ algebraic independence of the $x_e$ is
linear independence of the differentials $dx_e$; take the span of the finitely many differentials,
choose coordinates on this span and use \ref{fact:rows} and \ref{fact:lin}. For \ref{fact:finite}, by
\ref{fact:rows} a realisation may be taken with $m\le\card E$ coordinates. For such $m$ and a choice
$h(I)\in I$ for every dependent $I$, the realisations are the $x$-parts of the solutions of a finite
system $\Sigma_{m,h}$ of integer polynomials in variables $x_{ej}$ (the coordinates), $y_{Iaj}$ (a left
inverse on each independent $I$) and $z_{Ie}$ (a relation on each dependent $I$, supported on $I$ and
normalised by $z_{I,h(I)}=1$). So $\Lch M$ is the union of the finitely many sets $\Lambda(\Sigma)$ of
characteristics of fields in which such a $\Sigma$ is solvable. If $0\notin\Lambda(\Sigma)$, the ideal
of $\Z[x,y,z]$ generated by $\Sigma$ contains a nonzero integer $n$, since otherwise a prime ideal
containing it and missing $\Z\setminus\{0\}$ yields a solution in characteristic $0$; so
$\Lambda(\Sigma)$ consists of divisors of $n$. If $0\in\Lambda(\Sigma)$, the Nullstellensatz gives a
solution $\xi$ in a field $S$ finite over $\Q$; with a nonzero integer $D$ such that every $D\xi_i$ is
integral over $\Z$, the ring $T\subseteq S$ generated by $1/D$ and the $\xi_i$ does not contain $1/p$ for
a prime $p\nmid D$, as some $D^k/p$ would be a rational integer, and a maximal ideal of $T$ containing
$p$ gives a solution in characteristic $p$. Finally, if $\Sigma$ is solvable in a field of
characteristic $p$, it generates a proper ideal of $\F_p[x,y,z]$; the quotient by a maximal ideal
containing it is a field $K'$ finite over $\F_p$ by the Nullstellensatz, $K'$ embeds into $\Fbar p$,
and the $x$-coordinates of the solution give $v'$ and $v$.

Let $E$ be finite, $M$ a matroid on $E$, $R$ a linearly ordered abelian group, $\nu$ an $R$-valued
matroid valuation of $M$
and $a\colon E\to R$. Since $a(U-i+j)+a(V-j+i)=a(U)+a(V)$, $\nu-a$ is a matroid valuation of $M$. It
has a least value $\mu$ on the finite nonempty set $\bases M$, and for minimisers $U,V$ and $i\in
U\setminus V$ its exchange $j$ gives two bases with values at least $\mu$ and sum at most $2\mu$, so
$U-i+j$ is a minimiser. Hence $\init M\nu a$ is nonempty and is the set of bases of a matroid $M_a$ on
$E$ with full ground, and $\Lch{M_a}=\Lb{\init M\nu a}$ by the remark after \cref{def:valuation}.

Both constructions of this paper keep prescribed bases in an initial family by the following test.
Part (a) checks membership by single exchanges; part (b) chooses the weight at a basis $B_0$ so that,
for every outside point $j$, all replacements by $j$ that attain a prescribed lower bound become ties.

\begin{lemma}\label{lem:translation}
Let $E$ be finite, $M$ a matroid on $E$, $R$ a linearly ordered abelian group, $\nu$ an $R$-valued
matroid valuation of $M$ and $B_0\in\bases M$.
\begin{enumerate}[label=(\alph*)]
\item If $a\colon E\to R$ and $\nu(B_0)-a(B_0)\le\nu(B_0-i+j)-a(B_0-i+j)$ for all $i\in B_0$ and
$j\in E\setminus B_0$ with $B_0-i+j\in\bases M$, then $B_0\in\init M\nu a$.
\item For all $d,t\colon E\to R$ there is $a\colon E\to R$ with $B_0\in\init M\nu a$ such that for
every $j\in E\setminus B_0$ the following holds: if
\[
t_j\le\nu(B_0-i+j)+d_i\quad\text{for every }i\in B_0\text{ with }B_0-i+j\in\bases M,
\]
then $B_0-i+j\in\init M\nu a$ for every $i\in B_0$ with $B_0-i+j\in\bases M$ and
$t_j=\nu(B_0-i+j)+d_i$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $a\colon E\to R$ put $\nu_a(U)=\nu(U)-a(U)$; as in the paragraph on initial families before this lemma, $\nu_a$ is a matroid
valuation of $M$ and $\init M\nu a$ is the set of bases at which $\nu_a$ is least.

(a) Let $\mu$ be the least value of $\nu_a$ on the finite nonempty set $\bases M$ and choose a basis
$C$ with $\nu_a(C)=\mu$ and $\card{C\setminus B_0}$ least. If $i\in C\setminus B_0$, exchange for
$\nu_a$ gives $k\in B_0\setminus C$ with $C-i+k,\,B_0-k+i\in\bases M$ and
$\nu_a(C-i+k)+\nu_a(B_0-k+i)\le\nu_a(C)+\nu_a(B_0)$. As $\nu_a(B_0)\le\nu_a(B_0-k+i)$, we get
$\nu_a(C-i+k)\le\mu$, so $C-i+k$ is a minimiser nearer to $B_0$, a contradiction. Hence
$C\subseteq B_0$, so $C=B_0$ as no basis contains another, and $\nu_a(B_0)=\mu$.

(b) Let $j\notin B_0$, let $S_j$ be the set of $i\in B_0$ with $B_0-i+j\in\bases M$ and put
$f_{ji}=\nu(B_0-i+j)+d_i$. If $t_j\le f_{ji}$ for all $i\in S_j$, which includes the case
$S_j=\varnothing$, let $r_j=t_j$; otherwise $r_j=\min_{i\in S_j}f_{ji}$. In both cases $r_j\le f_{ji}$
for $i\in S_j$. Let $a_i=d_i$ for $i\in B_0$ and $a_j=r_j-\nu(B_0)$ for $j\notin B_0$. For $i\in B_0$
and $j\notin B_0$ we have $a(B_0-i+j)=a(B_0)-d_i+r_j-\nu(B_0)$, that is,
\[
\nu_a(B_0-i+j)=\nu_a(B_0)+f_{ji}-r_j .
\]
So $\nu_a(B_0)\le\nu_a(B_0-i+j)$ for $i\in S_j$, and $B_0\in\init M\nu a$ by (a). If $j$ satisfies the
hypothesis, then $r_j=t_j$, and every $i\in S_j$ with $t_j=f_{ji}$ gives $\nu_a(B_0-i+j)=\nu_a(B_0)$, so
$B_0-i+j\in\init M\nu a$.
\end{proof}

\subsection{Algebraic representations and dual spaces}\label{sec:twists}


An algebraic representation of $M$ in positive characteristic gives a Frobenius flock, and an algebraic
representation of $\dual M$ gives a compatible family whose bijective coordinate projections are the bases of
$M$, with the Frobenius shift reversed. Bollen, Draisma and Pendavingh obtain Frobenius flocks from twisted
tangent spaces of an irreducible variety over an algebraically closed field of positive characteristic
\cite[Theorems~34 and~38 and Corollary~36, pp.~13--15]{BollenDraismaPendavingh2018}, and Bollen takes a linear
flock $V$ of dimension $d$ to the family $(\orth{(V_{-a})})_a$ of dimension $\card E-d$ for the inverse
automorphism \cite[Definition~4.15 and Theorem~4.16, p.~51]{Bollen2018}.

\begin{proposition}\label{prop:twisted}
Let $E$ be finite and $M$ a matroid on $E$. Then $\Ach M\setminus\{0\}\subseteq\Fch M$.
\end{proposition}

\begin{proof}
Let $p\in\Ach M\setminus\{0\}$ via $K$, $H$ and $x\colon E\to H$ (\cref{def:flock}(e)); $p$ is prime.
Let $\Omega$ be an algebraic closure of $H$, $k$ the algebraic closure of $K$ in $\Omega$ and
$\phi(z)=z^p$, an automorphism of $\Omega$ with $\phi(k)=k$; $I$ is independent in $M$ if and only if
$x_I$ is algebraically independent over $k$. For $a\in\Z^E$ put $y_e(a)=\phi^{-a_e}(x_e)$ and
$H_a=k(y(a))$, and let $V_a\le\Omega^E$ consist of the vectors $(D(y_e(a)))_e$ for the additive maps
$D\colon H_a\to\Omega$ vanishing on $k$ with $D(bc)=bD(c)+cD(b)$. A $p$-th power change of one
coordinate preserves algebraic independence over $k$ in both directions, so $y_I(a)$ is algebraically
independent exactly when $I$ is independent in $M$. The coordinate derivations of a separating
transcendence basis of $H_a/k$ give $\dim V_a\ge r$, the rank of $M$. If the projection $\pr B|_{V_a}$
is onto, differentiating a polynomial relation and prescribing the values of the derivation on the
coordinates in $B$ shows that all its partial derivatives vanish at $y_B(a)$. A nonzero relation of
least degree has a nonzero partial derivative, since otherwise it is a $p$-th power over the perfect
field $k$. This contradicts minimality, so $y_B(a)$ is algebraically independent; with \ref{fact:rows}
of \cref{sec:defs} this gives $\dim V_a=r$ and shows that every $B\sim a$ is a basis. A basis $B$
satisfies $B\sim a$ for $a=0$ on $B$ and $p^{-a_e}$ the inseparable degree of $x_e$ over $k(x_B)$ off
$B$, as then $H_a$ is separable algebraic over $k(x_B)$. For compatibility let $z=y_i(a+e_i)$, so
$z^p=y_i(a)$ and $H_{a+e_i}=H_a(z)$; derivations on $H_a(z)$ vanish at $z^p$. If $z\in H_a$, the two
fields coincide and the derivation already has the required extension. If $z\notin H_a$, a derivation
$D$ on $H_a$ with $D(z^p)=0$ extends by $D(z)=0$, since $b\mapsto b+\varepsilon D(b)$ extends over the
minimal polynomial $X^p-z^p$ into $\Omega[\varepsilon]/(\varepsilon^2)$. Hence
$V_a\cap\ker\pr i=\zr i(V_{a+e_i})$. Conjugation by $\phi$ takes the derivations on $H_{a+\one}$ to
those on $H_a$, so $V_a=\{(w_j^p)_j:w\in V_{a+\one}\}$, and $V$ is a Frobenius flock over $\Omega$ of
dimension $r$ and exponent $p$ with support $M$.
\end{proof}

For $n\in\N$ and a matroid $M$ on $\nset n$ with full ground and $0\notin\Lch M$, it follows that
$\Lch M$ is finite by \ref{fact:finite} and that $\Lch M\subseteq\Fch M$ by
\ref{fact:lin} and \cref{prop:twisted}.

Let $M$ be a matroid with full ground on a finite set $E$ and of rank at most two. Over every infinite
field $K$ there is $v\colon E\to K^2$ realising $M$: loops go to $0$, the elements of one parallel
class to one nonzero vector, and different classes to pairwise independent vectors. Algebraic closures
of $\Q$ and of the $\F_p$ thus give $\Lch M=\{0\}\cup\PP$, and with \ref{fact:lin} and
\cref{prop:twisted}, $\Hch M=(\{0\}\cup\PP,\{0\}\cup\PP,\{0\}\cup\PP,\PP)$. Hence a matroid with full
ground on a finite set has rank at least three if $\Fch M\ne\PP$, or if $\Hch M=(c,c,c,c)$ for some
$c\subseteq\N$; so the matroids of \cref{thm:spectra}(i) and \cref{thm:prescription}(i) with
$s\ne\PP$, and those of \cref{thm:main}, have rank at least three.

\begin{lemma}\label{lem:dual-flock}
Let $E$ be finite, $K$ a field, $V=(V_a)_{a\in\Z^E}$ subspaces of $K^E$ and $W_a=\orth{(V_{-a})}$ for $a\in\Z^E$.
\begin{enumerate}[label=(\alph*)]
\item If $V$ is compatible of dimension $r\in\N$, then $W$ is compatible of dimension $\card E-r$.
\item If $p\in\PP$, $\chr K=p$, $K$ is perfect and $V$ is a Frobenius flock of dimension $r\in\N$ and
exponent $p$, then for all $a\in\Z^E$ and $u\in K^E$
\begin{equation}\label{eq:reverse}
u\in W_a\iff(u_j^p)_{j\in E}\in W_{a+\one}.
\end{equation}
\item Let $M$ be a matroid on $E$ with full ground. If for every $B\subseteq E$, $B\in\bases M$ if and
only if $B\sim a$ for some $a$, then for every $B\subseteq E$, $B\in\bases{\dual M}$ if and only if
$\pr B|_{W_a}$ is bijective for some $a$.
\item Let $M$ be a matroid on $E$ with full ground and $p\in\Ach{\dual M}$ prime. There are an
algebraically closed field $L$ with $\chr L=p$, an $s\in\N$ and subspaces $U_a\le L^E$ $(a\in\Z^E)$,
compatible of dimension $s$, with $u\in U_a\iff(u_j^p)_{j\in E}\in U_{a+\one}$ for all $a$ and
$u\in L^E$, such that for every $B\subseteq E$, $B\in\bases M$ if and only if $\pr B|_{U_a}$ is
bijective for some $a$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\dim\orth X=\card E-\dim X$. Let $X,Y\le K^E$ with $Y\cap\ker\pr i=\zr i(X)$; we show
$\orth X\cap\ker\pr i=\zr i(\orth Y)$. As $\zr i$ is self-adjoint and $\zr i(X)\subseteq Y$, $\zr iw\cdot x=w\cdot\zr ix=0$
for $w\in\orth Y$ and $x\in X$. Conversely let $z\in\orth X$ with $z_i=0$; then $z\cdot\zr ix=z\cdot x=0$, so $z$ is
orthogonal to $Y\cap\ker\pr i$. If $u_i=0$ for all $u\in Y$, then $z\in\orth Y$. Otherwise fix $u^0\in Y$ with
$u^0_i\ne0$; testing against $u-(u_i/u^0_i)u^0\in Y\cap\ker\pr i$ shows $z-((z\cdot u^0)/u^0_i)e_i\in\orth Y$, and
$\zr i$ maps it to $z$. Take $X=V_{-a}$ and $Y=V_{-a-e_i}$. (b) Since $K$ is perfect, every vector of $K^E$ is
$(w_j^p)_j$ for exactly one $w$, and by \cref{def:flock}(b) at the index $-a-\one$, $w\in V_{-a}$ if and only if
$(w_j^p)_j\in V_{-a-\one}$. As $(u_j^p)_j\cdot(w_j^p)_j=(u\cdot w)^p$, the vector $(u_j^p)_j$ is orthogonal to
$V_{-a-\one}$ exactly when $u$ is orthogonal to $V_{-a}$, which is \eqref{eq:reverse}. The shift runs opposite to
\cref{def:flock}(b): there $p$-th powers lower the index, here they raise it. (c) By \ref{fact:rows}, $\pr B|_{W_a}$ is bijective if and only if $\pr{E\setminus B}|_{V_{-a}}$ is, and
$\bases{\dual M}$ consists of the complements of the bases of $M$. (d) By \cref{prop:twisted}, $p\in\Fch{\dual M}$, and (a)--(c) for a Frobenius flock of $\dual M$ over an
algebraically closed, hence perfect, field $L$ with $\chr L=p$, and for $\dual M$, which has full ground
and dual $M$, give $U=W$ and $s=\card E-r$.
\end{proof}

\subsection{One valuation for all indices}\label{sec:exchange}

Integrating ranks of coordinate projections gives one $\Z$-valued valuation for all weights, which
proves \cref{prop:transfer} below. Here $E$ is finite, $K$ is a field and $V=(V_a)_{a\in\Z^E}$ is
compatible of dimension $r$ (\cref{def:flock}). A finite $B\subseteq E$ is \emph{supported} if
$B\sim a$ for some $a\in\Z^E$. For $J\subseteq E$ put $\prk aJ=\dim\pr J(V_a)$; for $t\in\Z$ let
$a^t_e=\min(a_e,t)$ and $S_t(a)=\{e\in E:a_e>t\}$, and put $\|a\|=\sum_{e\in E}\card{a_e}$. The
\emph{rank sum} $g$ and the \emph{flock valuation} $\nu$ are
\[
g(a)=-\|a\|\,r+\sum_{t=-\|a\|}^{\|a\|-1}\prk{a^t}{S_t(a)},\qquad \nu(B)=a_B(B)-g(a_B),
\]
where for each supported $B$ one $a_B$ with $B\sim a_B$ is fixed, and $\nu(B)=0$ if $B$ is not
supported.

For disjoint $I,J\subseteq E$, all $a\in\Z^E$ and $n\in\N$,
\[
\prk a{I\cup J}=\prk aI+\prk{a+\one_I}J,\qquad g(a+\one_J)=g(a)+\prk aJ,\qquad g(a+n\one)=g(a)+nr.
\]
The first identity is rank--nullity for the coordinate $i\notin J$ on $\pr{\{i\}\cup J}(V_a)$, whose
kernel is the image of $V_a\cap\ker\pr i=\zr i(V_{a+e_i})$, and induction on $I$. For the second with
$J=\{i\}$ let $s=a_i$ and compare the layers of $g(a)$ and $g(a+e_i)$ over a common range of $t$ (a
layer added below all coordinates is $\prk{t\one}E=r$, offset by the first term, and one above is $0$).
For $t<s$ the layers agree. At $t=s$ the truncation $a^s$ is unchanged and $S_s$ gains $i$; as
$a^s+\one_{S_s(a)}=a^{s+1}$, the first identity for $S_s(a)$ and $\{i\}$ shows that the layer grows by
$\prk{a^{s+1}}{\{i\}}$. At $t>s$ the set $S_t(a)$ is unchanged and $a^t$ becomes $a^t+e_i$; the first
identity for $S_t(a)$ and $\{i\}$ in both orders gives
$\prk{a^t}{S_t(a)}+\prk{a^{t+1}}{\{i\}}=\prk{a^t}{\{i\}}+\prk{a^t+e_i}{S_t(a)}$, so the layer grows by
$\prk{a^{t+1}}{\{i\}}-\prk{a^t}{\{i\}}$. Summation telescopes to $\prk a{\{i\}}$, as $a^t=a$ for large
$t$, and induction on $J$ gives the second identity in general; $J=E$ gives the third. So $g$ is
nondecreasing.

\begin{proposition}\label{prop:integral-valuation}
Let $E$ be finite, $K$ a field, $V$ compatible of dimension $r$ over $K$, and $\nu$ as above.
\begin{enumerate}[label=(\alph*)]
\item For supported $B,C$ and $i\in B\setminus C$ there is $j\in C\setminus B$ such that $B-i+j$
and $C-j+i$ are supported and $\nu(B-i+j)+\nu(C-j+i)\le\nu(B)+\nu(C)$.
\item Let $M$ be a matroid on $E$ such that for every $B\subseteq E$, $B\in\bases M$ if and only if
$B\sim a$ for some $a\in\Z^E$. Then $\nu$ is a matroid valuation of $M$, and for all $a\in\Z^E$ and
$B\subseteq E$, $B\sim a$ if and only if $B\in\init M\nu a$.
\end{enumerate}
\end{proposition}

For matroid flocks, Bollen, Draisma and Pendavingh \cite[Theorem~7, p.~5]{BollenDraismaPendavingh2018}
show that a family of matroids indexed by $\Z^E$ is a matroid flock if and only if its members are the
initial matroids of one valuation with values in $\Z\cup\{\infty\}$, and for an extension $L/K$ of
characteristic $p>0$, finite over $K(x_1,\dots,x_n)$, Cartwright \cite[Theorem~1, p.~2]{Cartwright2018}
shows that $B\mapsto\log_p[L:K(x_B)]_i$, with the inseparable degree, is a valuation of the algebraic
matroid whose matroid flock is that of the extension.

\begin{proof}
If $B\sim a$ and $i\in B$, then $B\sim a+e_i$: a vector of $V_{a+e_i}$ vanishing on $B$ is fixed by
$\zr i$, hence lies in $V_a$ and is $0$, and $\dim V_{a+e_i}=r=\card B$. So $\prk a{\{i\}}=1$, and
raising a coordinate in $B$ by one raises $g$ by one. Given $B\sim a$ and $b\in\Z^E$, choose $n\in\N$
with $a\le b+n\one$ and raise the coordinates of $a$ in $B$ to those of $b+n\one$; the end point lies
below $b+n\one$ and $\card B=r$, so monotonicity and the constant shift give
$g(a)+b(B)-a(B)\le g(b)$. Applied to $a_B$ and any $a$ with $B\sim a$, in both orders, this gives
$\nu(B)=a(B)-g(a)$ whenever $B\sim a$, and
\[
b(B)-\nu(B)\le g(b)\qquad\text{for every supported $B$ and every $b\in\Z^E$.}
\]
If equality holds, the inequality at $b+\one_B$ and the second identity give
$b(B)+r-\nu(B)\le g(b)+\prk bB$, so $\prk bB=r=\card B$ and $B\sim b$; conversely $B\sim b$ gives
equality. As some $C\sim b$ exists (\ref{fact:rows} of \cref{sec:defs}), $B\sim b$ if and only if $B$
is supported and maximises $b(B)-\nu(B)$ among supported sets.

Two further facts are used. First, if $\pr B|_W$ is bijective, $j\notin B$ and some $w\in W$ has
$w_j\ne0$, then $\pr{B-i+j}|_W$ is bijective for some $i\in B$: $w$ is a combination of the vectors of
$W$ that are unit vectors on $B$, so one of them, at some $i\in B$, is nonzero at $j$, and a vector of
$W$ vanishing on $B-i+j$ is a multiple of it, hence $0$. Second, the local test: if $B$ is supported
and $b\in\Z^E$ satisfies
\begin{equation}\label{eq:local}
b_j-b_i\le\nu(B-i+j)-\nu(B)
\end{equation}
for all $i\in B$ and $j\notin B$ with $B-i+j$ supported, then $B\sim b$. Indeed, let $B\sim c$. By the
constant shift and the equality criterion, $B\sim c-n\one$ for every $n\in\N$, so we may assume $c\le
b$; raising the coordinates in $B$ we may assume $c=b$ on $B$. Raise the coordinates off $B$ one unit at
a time up to $b$. At a step from $c$ to $c+e_j$ with $B\sim c$ and $c_j<b_j$: if $\prk c{\{j\}}=0$, then
$g(c+e_j)=g(c)$ and $B$ attains equality at $c+e_j$; otherwise the first fact gives $i\in B$ with
$B-i+j\sim c$, and then $\nu(B-i+j)-\nu(B)=c_j-c_i<b_j-b_i$, contrary to \eqref{eq:local}.

(a) Suppose that no $j\in C\setminus B$ has the stated properties, and let $Q\in\N$ bound
$\card{\nu}$. Put $t_e=\nu(B-i+e)-\nu(B)$ if $B-i+e$ is supported and $t_e=4Q+1$ otherwise, so that
$-2Q\le t_e\le4Q+1$. Let $w_i=0$, $w_e=8Q+2$ for $e\in B\setminus\{i\}$, $w_e=t_e$ for $e\in C\setminus
B$ and $w_e=-(8Q+2)$ otherwise. By the local test $B\sim w$: the left side of \eqref{eq:local} for
$w$ is $t_j$ or $-(8Q+2)$ at $i$, and below $-2Q$ at $k\in B\setminus\{i\}$. So $\prk w{\{i\}}=1$
and some vector of $V_w$ is nonzero at $i$. Lowering a coordinate $k\ne i$ by one keeps such a vector,
as $V_{c-e_k}\cap\ker\pr k=\zr k(V_c)$; so the weight $w'$ that is $0$ at $i$, $8Q+2$ on $B\cap C$,
$t$ on $C\setminus B$ and $-(8Q+2)$ elsewhere also has a vector of $V_{w'}$ nonzero at $i$. By the local
test $C\sim w'$: for $c\in C$ and $d\notin C$ with $C-c+d$ supported, $w'_d-w'_c$ is at most
$-(8Q+2)+2Q$ unless $c\notin B$ and $d=i$, where it is $-t_c$, which is $-(4Q+1)$ if $B-i+c$ is not
supported and otherwise is less than $\nu(C-c+i)-\nu(C)$ by the assumption. The first fact gives $j\in
C$ with $C-j+i\sim w'$, and $\nu(C-j+i)-\nu(C)=w'_i-w'_j=-w'_j$. If $j\in B$ this is $-(8Q+2)$; if
$j\notin B$ it is $-t_j$, which is $-(4Q+1)$ or gives $\nu(B-i+j)+\nu(C-j+i)=\nu(B)+\nu(C)$. Each case
contradicts the bound $Q$ or the assumption.

(b) The supported sets are the bases of $M$, so (a) is the exchange condition of
\cref{def:valuation} for $\nu$, and the maximiser criterion reads $B\sim a\iff B\in\init M\nu a$.
\end{proof}

The four characteristic sets meet initial families in the following obstruction criterion.

\begin{proposition}\label{prop:transfer}
Let $E$ be finite and $M$ a matroid on $E$.
\begin{enumerate}[label=(\alph*)]
\item For every $p\in\Fch M$ there is a $\Z$-valued matroid valuation $\nu$ of $M$ with
$p\in\Lb{\init M\nu a}$ for every $a\colon E\to\Z$.
\item If $M$ has full ground, the conclusion of (a) holds for every prime $p\in\Ach{\dual M}$.
\item Let $M$ have full ground and $C\subseteq\N$, and suppose that every $\Z$-valued matroid
valuation $\nu$ of $M$ has some $a\colon E\to\Z$ with $\Lb{\init M\nu a}\subseteq C$. Then no prime
$p\notin C$ lies in $\Fch M$, in $\Ach M$ or in $\Ach{\dual M}$.
\item Let $M$ have full ground, $C\subseteq\PP$ and $\Lch M=C$. If the hypothesis of (c) holds, then
$\Lch M=\Ach M=\Ach{\dual M}=\Fch M=C$. This conclusion also holds if there is a set $\mathcal G$ of
finite subsets of $E$ such that every $\Z$-valued matroid valuation $\nu$ of $M$ has some
$a\colon E\to\Z$ with $\mathcal G\subseteq\init M\nu a$, and $\Lb S\subseteq C$ for every set $S$ of
finite subsets of $E$ with $\mathcal G\subseteq S\subseteq\bases M$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $p\in\Fch M$, witnessed by a Frobenius flock $V$ over a field with characteristic $p$, or let $M$
have full ground, $p\in\Ach{\dual M}$ be prime and $V$ the family of \cref{lem:dual-flock}(d). In both
cases $V$ is compatible over a field $K$ with $\chr K=p$ and its supported sets are the bases of $M$,
so \cref{prop:integral-valuation}(b) gives one $\Z$-valued matroid valuation $\nu$ of $M$ with
$B\sim a\iff B\in\init M\nu a$. By \ref{fact:rows}, $V_a=W(u)$ for some $u\colon E\to K^k$, and the
$B$ on which $u$ is independent and spans $\spn{u_e:e\in E}$ are those with $B\sim a$; so
$p\in\Lb{\init M\nu a}$ for every $a$. This proves (a) and (b).

Under the hypothesis of (c), a prime $p\notin C$ in $\Fch M$ or in $\Ach{\dual M}$ would give, for
the $\nu$ just obtained and the weight $a$ chosen for this $\nu$, $p\in\Lb{\init M\nu a}\subseteq C$;
the weight depends on $\nu$, which depends on $p$. A prime in $\Ach M$ lies in $\Fch M$ by
\cref{prop:twisted}. In (d), $0\notin C=\Lch M$, so $0$ lies in neither $\Ach M$ nor $\Ach{\dual M}$ by
\ref{fact:zero}, and as characteristics lie in $\{0\}\cup\PP$, (c) puts $\Fch M$, $\Ach M$ and
$\Ach{\dual M}$ inside $C$. Conversely $C=\Lch M\subseteq\Ach M\cap\Ach{\dual M}$ by
\ref{fact:lin}, and $C\subseteq\Ach M\setminus\{0\}\subseteq\Fch M$ by \cref{prop:twisted}. For
the set $\mathcal G$, the hypothesis of (c) follows by taking $S=\init M\nu a$, a set of bases
containing $\mathcal G$.
\end{proof}

\section{Difference equations over finite fields}\label{sec:systems}

This section collects facts on the difference polynomials, their values $f^\sigma(x)$ and the
spectra $\Spec mked$ of \cref{sec:intro}. Throughout, $e$ and $d$ are finite lists unless stated
otherwise, and $\varnothing$ in the last place of $\Spec mke\varnothing$ is the empty list of
inequations. For $u\colon\nset m\to\nset{m'}$ and $v\colon\nset k\to\nset{k'}$ let $\rho_{u,v}$ replace
every variable $X_i$ by $X_{u(i)}$ and every symbol $s_j$ by $s_{v(j)}$. Induction on terms gives
\[
(\rho_{u,v}f)^\sigma(x)=f^{\sigma\circ v}(x\circ u)
\]
for every field $K$, $\sigma\in\Aut(K)^{k'}$ and $x\in K^{m'}$. For a list $d=(g_1,\dots,g_r)$ write
$\prod d=g_1\cdot(g_2\cdots(g_r\cdot1))$, with $\prod\varnothing=1$ the constant; then
$(\prod d)^\sigma(x)\ne0$ if and only if $g^\sigma(x)\ne0$ for every $g$ in $d$. We write $f-g$ for the difference
polynomial $f+(-g)$.

\begin{lemma}\label{lem:operations}
\begin{enumerate}[label=(\alph*)]
\item Every existential spectrum is a subset of $\PP$.
\item For every $N\in\N$ the sets $\CN N$ and $\PP\setminus\CN N$ are existential spectra; in
particular $\varnothing=\CN1$ and $\PP=\CN0$ are.
\item Every finite subset of $\PP$ is an existential spectrum.
\item If $s$ and $t$ are existential spectra, so is $s\cup t$.
\item If $s$ is an existential spectrum, then so are $\{p\in s:p\nmid N\}$ for every $N\in\N$ and
$s\setminus\{q\}$ for every $q\in\N$.
\item If $s$ is an existential spectrum and $t\subseteq\PP$ with $s\setminus t$ and $t\setminus s$
finite, then $t$ is an existential spectrum. In particular every $t\subseteq\PP$ with $\PP\setminus t$
finite is an existential spectrum.
\item For all $m,k\in\N$ and all finite lists $e,d$ of difference polynomials in $m$ variables and $k$
symbols there is a list $f$ of difference polynomials in $m+1$ variables and $k$ symbols with
$\card f=\card e+1$ and $\Spec{m+1}kf\varnothing=\Spec mked$.
\item Let $p$ be a prime, $m,k\in\N$, $n\colon\nset k\to\Z$, let $e$ be a set, possibly infinite, and
$d$ a finite list of difference polynomials in $m$ variables and $k$ symbols. Let $K$ be a field of
characteristic $p$ with an automorphism $\varphi$ such that $\varphi(z)=z^p$ for every $z\in K$, put
$\sigma_j=\varphi^{n_j}$ for $j\in\nset k$, and let $x\in K^m$ satisfy $f^\sigma(x)=0$ for every
$f\in e$ and $f^\sigma(x)\ne0$ for every $f$ in $d$. Then there are a finite field $L$ of
characteristic $p$, an automorphism $\psi$ of $L$ with $\psi(z)=z^p$ for every $z\in L$ and $y\in L^m$
such that, for $\tau_j=\psi^{n_j}$, $f^\tau(y)=0$ for every $f\in e$ and $f^\tau(y)\ne0$ for every $f$
in $d$.
\item If $s$ and $t$ are existential spectra, so is $s\cap t$.
\end{enumerate}
\end{lemma}

\begin{proof}
(g) Let $\rho=\rho_{u,\mathrm{id}}$ with $u(i)=i+1$, which moves the old variables to
$X_1,\dots,X_m$, and let $f$ consist of $h=X_0\cdot\rho(\prod d)+(-1)$ followed by the $\rho(g)$ for $g$
in $e$. For a field $K$, $\sigma\in\Aut(K)^k$ and $x\in K^{m+1}$ with $x'=(x_1,\dots,x_m)$, every entry
of $f$ vanishes at $x$ if and only if $x_0\cdot(\prod d)^\sigma(x')=1$ and $g^\sigma(x')=0$ for every
$g$ in $e$. Then $(\prod d)^\sigma(x')\ne0$, so $x'$ satisfies the tests of $(e,d)$; conversely, if
$y\in K^m$ satisfies them, $((\prod d)^\sigma(y)^{-1},y_0,\dots,y_{m-1})$ annihilates $f$ with the same
$K$ and $\sigma$.

(h) By the construction of (g), applied to the possibly infinite set $e$ in place of a list, $x$ yields
a common zero $\hat x\in K^{m+1}$ of a set $e'$ of difference polynomials in $m'=m+1$ variables, and a
common zero of $e'$ in a field with some automorphisms gives a solution of the tests of $(e,d)$ with the
same automorphisms. So it suffices to treat $e'$ without inequations. For a difference polynomial $f$
define $b(f)\in\Z$ by $b(X_i)=b(c)=0$ for variables and integer constants,
$b(f+g)=b(fg)=\max(b(f),b(g))$, $b(-f)=b(f)$ and $b(s_jf)=b(f)-n_j$, and for $t\in\Z$ define
$P_t(f)\in\Z[X_0,\dots,X_{m'-1}]$ by $P_t(X_i)=X_i^{p^{\max(t,0)}}$, $P_t(c)=c$,
$P_t(f+g)=P_t(f)+P_t(g)$, $P_t(fg)=P_t(f)P_t(g)$, $P_t(-f)=-P_t(f)$ and $P_t(s_jf)=P_{t+n_j}(f)$.
Induction on $f$ shows that for every field $K$ of characteristic $p$ with an automorphism $\varphi$
satisfying $\varphi(z)=z^p$, every $x\in K^{m'}$, $\sigma_j=\varphi^{n_j}$ and every $t\ge b(f)$,
\[
P_t(f)(x)=\varphi^t\bigl(f^\sigma(x)\bigr):
\]
at a variable $t\ge0$ and $\varphi^t(x_i)=x_i^{p^t}$; constants are fixed and $\varphi^t$ is a ring
automorphism; and at $s_jf$, $t+n_j\ge b(f)$ and $\varphi^{t+n_j}=\varphi^t\varphi^{n_j}$. As
$\varphi^{b(f)}$ is injective, $P(f)=P_{b(f)}(f)$ vanishes at $x$ if and only if $f^\sigma(x)=0$; each
$f$ uses its own shift, so no bound common to the set $e'$ is needed. Hence $\{P(f):f\in e'\}$ has the
common zero $\hat x$ in $K$, and as evaluation at $\hat x$ is an $\F_p$-algebra map, it generates a
proper ideal of $\F_p[X_0,\dots,X_{m'-1}]$. The quotient by a maximal ideal containing it is a field $L$
finite over $\F_p$ by the Nullstellensatz, in which the images $v$ of the variables are a common zero.
On the finite field $L$, $\psi(z)=z^p$ is an automorphism, and the identity for $L$, $\psi$ and
$\tau_j=\psi^{n_j}$ gives $f^\tau(v)=0$ for every $f\in e'$, which yields $y$.

(a) holds by the definition of $\Spec mked$. For the first set in (b) take $m=k=0$, the single
equation $N$ (a constant) and no inequation. In a field of characteristic $p$ the integer $N$ vanishes
if and only if $p\mid N$, and $\F_p$ is a finite field of characteristic $p$, so the spectrum is
$\CN N$; every prime divides $0$ and none divides $1$. The first part of (e) follows by appending the constant $N$ to the inequations of a system
with spectrum $s$, since $N\ne0$ in a field of characteristic $p$ if and only if $p\nmid N$; applied to
$s=\PP$ it gives the second set in (b). For $s\setminus\{q\}$: if $q$ is prime, a prime $p$ divides $q$
only if $p=q$, so by (a) $s\setminus\{q\}=\{p\in s:p\nmid q\}$; if $q$ is not prime,
$s\setminus\{q\}=s$ by (a).

(d) By (g) write $s=\Spec mke\varnothing$ and $t=\Spec{m'}{k'}{e'}\varnothing$. Use $m+m'$ variables
and $k+k'$ symbols, embed the first system by $\rho_{u,v}$ with $u(i)=i$, $v(j)=j$ and the second by
$\rho_{u',v'}$ with $u'(i)=m+i$, $v'(j)=k+j$, and let $g$ be the list of all products
$\rho_{u,v}(f)\cdot\rho_{u',v'}(f')$ with $f$ in $e$ and $f'$ in $e'$. By the identity for renaming,
the entries of $g$ vanish at $x$ for $\sigma$ if and only if all of $e$ vanish at the first block of
$x$ for the first $k$ automorphisms, or all of $e'$ vanish at the second block for the last $k'$: if
some $f$ in $e$ does not vanish, each product with it forces every $f'$ to vanish. A solution of one
system extends to a solution of $g$ by the coordinates $0$ and the identity automorphisms on the other
block, in the same field. Hence $\Spec{m+m'}{k+k'}g\varnothing=s\cup t$.

(c) By induction on the finite set, from $\varnothing$ in (b), the singletons $\{q\}=\CN q$ for prime
$q$ and (d).

(f) Removing the finitely many elements of $s\setminus t$ one at a time by (e) shows that
$s\setminus(s\setminus t)=s\cap t$ is an existential spectrum. The finite set $t\setminus s\subseteq\PP$
is one by (c), and $t=(s\cap t)\cup(t\setminus s)$ by (d). For the last assertion take $s=\PP$, which is
an existential spectrum by (b): $\PP\setminus t$ is finite and $t\setminus\PP$ is empty.

(i) Let $s=\Spec mked$ and $t=\Spec{m'}{k'}{e'}{d'}$. With $\rho=\rho_{u,v}$ and $\rho'=\rho_{u',v'}$
as in (d), let $g$ be $\rho(e)$ followed by $\rho'(e')$ and $g'$ be $\rho(d)$ followed by $\rho'(d')$.
By the identity for renaming, a solution of $(g,g')$ in a finite field consists of solutions of both
systems in that field, so $\Spec{m+m'}{k+k'}g{g'}\subseteq s\cap t$. Conversely let $p\in s\cap t$,
with solutions in finite fields $K_1$, $K_2$ of characteristic $p$ and degrees $a_1$, $a_2$ over
$\F_p$. Both fields embed into the field $L$ with $p^{a_1a_2}$ elements, and every automorphism of
$K_i$ is $z\mapsto z^{p^c}$ for some $c\in\N$; replacing each automorphism by the same power of the
Frobenius of $L$ and the solutions by their images, which keeps equations and inequations as field
homomorphisms are injective, gives a solution of $(g,g')$ in $L$.
\end{proof}

By (g) every existential spectrum is of the form $\Spec mke\varnothing$; this gives the equivalence of
(ii) and (iii) in \cref{thm:spectra}.

\section{Coordinates of a flock}\label{sec:matrices}


In coordinates, a compatible family with a shift becomes a finite system of equations in field elements
and powers of one automorphism; over finite fields these systems characterise $\Fch M$.

Let $E$ be finite. For $\nu$ from the subsets of $E$ to $\Z$, $B\subseteq E$ and $i,j\in E$ put
$\xd\nu{B,i,j}=\nu(B-i+j)-\nu(B)$, where $B-i+j=(B\setminus\{i\})\cup\{j\}$ also when $j\in B$, so that
$\xd\nu{B,i,i}=0$ for $i\in B$. For a set $T$ of subsets of $E$, a field $K$ and a map $c$ from
$2^E\times E\times E$ to $K$, $(B,i,j)\mapsto c_{Bij}$, put
\[
P^T_{Bij}=\begin{cases}\delta_{ij}&\text{if }j\in B,\\ c_{Bij}&\text{if }j\notin B\text{ and }B-i+j\in T,\\
0&\text{otherwise,}\end{cases}
\]
with $\delta_{ij}=1$ if $i=j$ and $\delta_{ij}=0$ otherwise. For $\sigma\in\Aut(K)$ we say that
$(\nu,\sigma,c)$ \emph{satisfies \eqref{eq:exchange} on $T$} if
\begin{equation}\label{eq:exchange}
\sum_{u\in C}P^T_{Biu}\,\sigma^{\xd\nu{B,i,u}}\bigl(P^T_{Cuj}\bigr)=P^T_{Bij}\qquad
\text{for all }B,C\in T,\ i\in B,\ j\in E.
\end{equation}
The sum runs over all of $C$; a summand with $u\in B\setminus\{i\}$ vanishes, and the summand $u=i$ has
exponent $0$. For $w\in K^E$ write $\sigma w=(\sigma(w_e))_{e\in E}$.

Let $W\le K^E$ and $B\subseteq E$ with $\pr B|_W$ bijective. For $i\in B$ the \emph{normalised row}
$R_{Bi}(W)$ is the unique $w\in W$ with $w_k=\delta_{ik}$ for every $k\in B$. Every $w\in W$ equals
$\sum_{i\in B}w_iR_{Bi}(W)$, since both lie in $W$ and agree on $B$. For a compatible family $V$ we write
$R^a_{Bi}=R_{Bi}(V_a)$, with $j$-entry $R^a_{Bi}(j)$, when $B\sim a$.


\begin{lemma}\label{lem:entry}
Let $E$ be finite, $K$ a field, $r\in\N$, $V$ compatible of dimension $r$ over $K$, $M$ a matroid on $E$
such that for every $B\subseteq E$, $B\in\bases M$ if and only if $B\sim a$ for some $a\in\Z^E$, $\nu$ the valuation of \cref{prop:integral-valuation} and
$T_a=\init M\nu a$, so that $B\sim a$ if and only if $B\in T_a$ by \cref{prop:integral-valuation}(b).
\begin{enumerate}[label=(\alph*)]
\item Let $W\le K^E$, $B\subseteq E$ with $\pr B|_W$ bijective, $i\in B$ and $j\in E\setminus B$. Then
$R_{Bi}(W)_j\ne0$ if and only if $\pr{B-i+j}|_W$ is bijective.
\item If $B\in T_a$, $i\in B$, $j\in E\setminus B$ and $B-i+j\in\bases M$, then $R^a_{Bi}(j)\ne0$ if and
only if $a_j-a_i=\xd\nu{B,i,j}$.
\item If $B\sim a$, $B\sim b$, $i\in B$, $j\in E$, $a_i=b_i$ and $a_j=b_j$, then
$R^a_{Bi}(j)=R^b_{Bi}(j)$.
\item Let $\sigma\in\Aut(K)$ with $w\in V_a\iff\sigma w\in V_{a+\one}$ for all $a\in\Z^E$ and $w\in K^E$.
Then there is $c\colon2^E\times E\times E\to K\setminus\{0\}$ with
$R^a_{Bi}(j)=\sigma^{a_i}\bigl(P^{T_a}_{Bij}\bigr)$ for all $a\in\Z^E$, $B\in T_a$, $i\in B$ and $j\in E$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $R=R_{Bi}(W)$; here $\card{B-i+j}=\dim W$. If $R_j\ne0$, a vector $x\in W$ vanishing on
$B-i+j$ equals $x_iR$, as both agree on $B$, and $x_iR_j=0$ gives $x=0$. If $R_j=0$, the nonzero vector
$R$ vanishes on $B-i+j$.

(b) By (a), $R^a_{Bi}(j)\ne0$ if and only if $B-i+j\in T_a$, that is, if and only if the
number $\xd\nu{B,i,j}-(a_j-a_i)$, the difference of the values of $\nu-a$ at the basis $B-i+j$ and at $B$, is $0$;
it is nonnegative as $B$ minimises $\nu-a$ on $\bases M$.

(c) If $B\sim x$ and $k\in B$, then $B\sim x+e_k$: a vector $w\in V_{x+e_k}$ vanishing on $B$ has $w_k=0$,
so $w=\zr kw\in V_x$ by compatibility, hence $w=0$, and $\dim V_{x+e_k}=r=\card B$. First let $a\le b$
with $a_i=b_i$ and $a_k=b_k$ for $k\notin B$. Raise the coordinates of $a$ in $B\setminus\{i\}$ one unit
at a time. At a step from $x$ to $x+e_k$ the row $w=R^{x+e_k}_{Bi}$ has $w_k=0$, so $w=\zr kw\in V_x$, and
$w$ agrees with $R^x_{Bi}$ on $B$; hence $w=R^x_{Bi}$, and $R^b_{Bi}=R^a_{Bi}$.

In general let $a'$ and $b'$ agree with $\max(a,b)$ on $B$, and with $a$, respectively $b$, off $B$. The
first case gives $B\sim a'$, $B\sim b'$, $R^{a'}_{Bi}=R^a_{Bi}$ and $R^{b'}_{Bi}=R^b_{Bi}$, and $a',b'$ agree on
$J=B\cup\{j\}$. If $x\le y$ agree on $J$, then $\pr J(V_y)\subseteq\pr J(V_x)$: for $k\notin J$,
$\pr J(V_{z+e_k})=\pr J(\zr k(V_{z+e_k}))\subseteq\pr J(V_z)$, and we step from $x$ to $y$. For the
coordinatewise minimum $a'\wedge b'$, the spaces $\pr J(V_{a'})$ and $\pr J(V_{b'})$ lie in
$\pr J(V_{a'\wedge b'})$, of dimension at most $r$, and have dimension at least $\card B=r$, as they project
onto $K^B$. Hence $\pr J(V_{a'})=\pr J(V_{b'})$. So some $w\in V_{b'}$ agrees with $R^{a'}_{Bi}$ on $J$; it
agrees with $R^{b'}_{Bi}$ on $B$, so $w=R^{b'}_{Bi}$ and $R^{b'}_{Bi}(j)=w_j=R^{a'}_{Bi}(j)$.

(d) Induction on $\card m$ gives $w\in V_a\iff\sigma^mw\in V_{a+m\one}$ for $m\in\Z$. As $w\mapsto\sigma^mw$
is bijective and acts coordinatewise, $B\sim a$ implies $B\sim a+m\one$ and
$R^{a+m\one}_{Bi}=\sigma^mR^a_{Bi}$. Hence if $B\sim a$, $B\sim b$, $i\in B$ and $a_j-a_i=b_j-b_i$, then (c)
for $b$ and $a+(b_i-a_i)\one$ gives
\[
R^b_{Bi}(j)=\sigma^{b_i-a_i}\bigl(R^a_{Bi}(j)\bigr).
\]
Fix $(B,i,j)$ with $B,B-i+j\in\bases M$, $i\in B$ and $j\notin B$. \Cref{lem:translation}(b) with $B_0=B$,
$t=0$ and $d_k=-\nu(B-k+j)$ for $k\in E$ gives $b\in\Z^E$ with $B\in T_b$ and $B-k+j\in T_b$ for every
$k\in B$ with $B-k+j\in\bases M$, as the hypothesis there holds with equality for this $j$. Put
$c_{Bij}=\sigma^{-b_i}(R^b_{Bi}(j))$, which is nonzero by (a). For every other triple put $c_{Bij}=1$. Now let
$B\in T_a$ and $i\in B$. For $j\in B$, $R^a_{Bi}(j)=\delta_{ij}=\sigma^{a_i}(\delta_{ij})$. For $j\notin B$ with
$B-i+j\notin T_a$, $R^a_{Bi}(j)=0$ by (a). For $j\notin B$ with $B-i+j\in T_a$, both sets minimise $\nu-a$,
so $a_j-a_i=\xd\nu{B,i,j}=b_j-b_i$, and the display gives $R^a_{Bi}(j)=\sigma^{a_i-b_i}(R^b_{Bi}(j))
=\sigma^{a_i}(c_{Bij})$.
\end{proof}

Pendavingh \cite[Theorem~9, p.~21]{Pendavingh2018} shows that a map from $\Z^E$ to left $H$-matroids
of rank $r$ over a skew hyperfield $H$ with automorphism $\sigma$ is an $H^\sigma$-flock if and only if it
is $\alpha\mapsto(M^{\tau(\alpha)})_0$ for a left matroid $M$ over the skew hyperfield $H^\sigma$. Over a field we use the following explicit coordinate criterion, on which the
elimination of the valuation in \cref{sec:records} rests.

\begin{proposition}\label{prop:matrix}
Let $E$ be finite, $K$ a field, $\sigma\in\Aut(K)$ and $M$ a matroid on $E$. The following are
equivalent.
\begin{enumerate}[label=(\roman*)]
\item There are $r\in\N$ and subspaces $V_a\le K^E$ $(a\in\Z^E)$, compatible of dimension $r$, with
$w\in V_a\iff\sigma w\in V_{a+\one}$ for all $a\in\Z^E$ and $w\in K^E$, such that for every $B\subseteq E$,
$B\in\bases M$ if and only if $B\sim a$ for some $a\in\Z^E$.
\item There are a $\Z$-valued matroid valuation $\nu$ of $M$ and $c\colon2^E\times E\times E\to
K\setminus\{0\}$ such that $(\nu,\sigma,c)$ satisfies \eqref{eq:exchange} on $\init M\nu a$ for every
$a\in\Z^E$.
\end{enumerate}
\end{proposition}

\begin{proof}
For $\nu$, $c$ and $a\in\Z^E$ let $Q^a_{Bi}\in K^E$ have entries $Q^a_{Bi}(j)=\sigma^{a_i}(P^{T_a}_{Bij})$,
where $T_a=\init M\nu a$, for $B\in T_a$ and $i\in B$. If $P^{T_a}_{Biu}\ne0$, then $u=i$ or $B-i+u\in T_a$; in
both cases $\nu(B-i+u)-a(B-i+u)=\nu(B)-a(B)$, that is, $a_u=a_i+\xd\nu{B,i,u}$. Hence, for $B,C\in T_a$,
$i\in B$ and $j\in E$, applying $\sigma^{a_i}$ to the left side of \eqref{eq:exchange} gives
$\sum_{u\in C}Q^a_{Bi}(u)Q^a_{Cu}(j)$, and to the right side $Q^a_{Bi}(j)$. So \eqref{eq:exchange} on $T_a$
holds if and only if
\[
Q^a_{Bi}=\sum_{u\in C}Q^a_{Bi}(u)\,Q^a_{Cu}\qquad\text{for all }B,C\in T_a\text{ and }i\in B.\tag{$\dagger$}
\]

(i)$\Rightarrow$(ii). Take $\nu$ from \cref{prop:integral-valuation} and $c$ from \cref{lem:entry}(d), so
that $Q^a_{Bi}=R^a_{Bi}$. For $B,C\in T_a$ the row $R^a_{Bi}\in V_a$ equals
$\sum_{u\in C}R^a_{Bi}(u)R^a_{Cu}$, which is $(\dagger)$.

(ii)$\Rightarrow$(i). Each $Q^a_{Bi}$ restricts on $B$ to the unit vector at $i$, so the span $X^a_B$ of
$\{Q^a_{Bi}:i\in B\}$ has $\pr B|_{X^a_B}$ bijective, with $R_{Bi}(X^a_B)=Q^a_{Bi}$. By $(\dagger)$,
$X^a_B\subseteq X^a_C$ for $B,C\in T_a$, and by symmetry $X^a_B=X^a_C$. As $T_a\ne\varnothing$ by
the paragraph on initial families before \cref{lem:translation}, $V_a=X^a_B$ for any $B\in T_a$ is well defined, and $\dim V_a=r$ for the common
size $r$ of the bases of $M$.

No further sets are bijective. Let $\pr D|_{V_a}$ be bijective and choose $B\in T_a$ with $\card{B\cap D}$
largest. If $j\in D\setminus B$, some $x\in V_a$ is $1$ at $j$ and $0$ on $D\setminus\{j\}$. As
$x=\sum_{i\in B}x_iQ^a_{Bi}$ and $x_i=0$ for $i\in B\cap D$, some $i\in B\setminus D$ has
$Q^a_{Bi}(j)\ne0$, so $B-i+j\in T_a$, and $\card{(B-i+j)\cap D}>\card{B\cap D}$, a contradiction. Hence
$D\subseteq B$, and $D=B$ as $\card D=\dim V_a=\card B$. Thus $B\sim a$ if and only if $B\in T_a$. Every
basis $B$ lies in some $T_a$ by \cref{lem:translation}(b) with $B_0=B$ and $d=t=0$, so the bases of $M$
are the sets $B$ with $B\sim a$ for some $a$.

Compatibility. Fix $a$ and $j$ and put $a'=a+e_j$, so that $\nu(U)-a'(U)$ is $\nu(U)-a(U)$ minus $1$ if
$j\in U$ and minus $0$ otherwise. There is $B\in T_a\cap T_{a'}$ such that every member of $T_{a'}$
contains $j$ if $j\in B$, and no member of $T_a$ contains $j$ if $j\notin B$. Indeed, if some member of
$T_a$ contains $j$, let $B$ be one; it minimises $\nu-a'$, and a member of $T_{a'}$ without $j$ would
have a value of $\nu-a$ below the minimum. Otherwise let $B\in T_a$; a basis $U\ni j$ is not in $T_a$, so
$\nu(U)-a(U)\ge\nu(B)-a(B)+1$ by integrality, and $B$ minimises $\nu-a'$. In both cases a basis $U$ with
$j\in U\iff j\in B$ lies in $T_a$ if and only if it lies in $T_{a'}$, since $\nu-a$ and $\nu-a'$ differ on
$U$ and on $B$ by the same amount. Now let $i\in B$; at $k\in B$ both $Q^{a'}_{Bi}$ and $Q^a_{Bi}$ have the
entry $\delta_{ik}$. Let $k\in E\setminus(B\cup\{j\})$. If $i\ne j$, then
$a'_i=a_i$ and $j\in B-i+k\iff j\in B$, so $Q^{a'}_{Bi}(k)=Q^a_{Bi}(k)$. If $i=j$, then $B-j+k\notin
T_{a'}$ as it misses $j$, so $Q^{a'}_{Bj}(k)=0$. Finally $Q^a_{Bi}(j)=0$ for $i\ne j$: it is $\delta_{ij}$ if $j\in B$, and if
$j\notin B$ no member of $T_a$ contains $j$. Thus $\zr jQ^{a'}_{Bi}=Q^a_{Bi}$ for $i\in B\setminus\{j\}$, and, if
$j\in B$, $\zr jQ^{a'}_{Bj}=0$. For $u\in V_{a'}$ this gives $\zr ju=\sum_{i\in B\setminus\{j\}}u_iQ^a_{Bi}\in V_a\cap
\ker\pr j$. Conversely, for $w\in V_a$ with $w_j=0$ the vector $u=\sum_{i\in B}w_iQ^{a'}_{Bi}\in V_{a'}$ has
$\zr ju=w$. So $V_a\cap\ker\pr j=\zr j(V_{a+e_j})$.

Shift. As all bases have $r$ elements, $\nu-(a+\one)$ and $\nu-a$ differ by the constant $r$ on
$\bases M$, so $T_{a+\one}=T_a$ and $Q^{a+\one}_{Bi}=\sigma Q^a_{Bi}$. For $B\in T_a$, $w\in V_a$ if and only if
$w=\sum_{i\in B}w_iQ^a_{Bi}$, and $\sigma w\in V_{a+\one}$ if and only if $\sigma w=\sum_{i\in B}\sigma(w_i)\,
\sigma Q^a_{Bi}$; the two conditions are equivalent.
\end{proof}

The finite-field form of the criterion passes from one set of bases to a smaller one by the following
restriction.

\begin{lemma}\label{lem:restriction}
Let $E$ be finite, $K$ a field, $\sigma\in\Aut(K)$, $\nu$ a map from the subsets of $E$ to $\Z$,
$c\colon2^E\times E\times E\to K$, $T\subseteq S$ sets of subsets of $E$ and $h\colon E\to\Z$. Suppose
that $(\nu,\sigma,c)$ satisfies \eqref{eq:exchange} on $S$ and that for all $B\in T$, $i\in B$ and $j\in
E$, $P^T_{Bij}=P^S_{Bij}$ if $h_j=h_i$, $P^T_{Bij}=0$ otherwise, and $P^S_{Bij}\ne0$ implies $h_j\le
h_i$. Then $(\nu,\sigma,c)$ satisfies \eqref{eq:exchange} on $T$.
\end{lemma}

\begin{proof}
Let $B,C\in T$, $i\in B$ and $j\in E$. A summand on the left of \eqref{eq:exchange} for $T$ is nonzero
only if $h_u=h_i$ and $h_j=h_u$. If $h_j\ne h_i$, both sides vanish. If $h_j=h_i$, a nonzero summand
for $S$ has $h_j\le h_u\le h_i=h_j$, so it equals the summand for $T$, and the summands for $T$ vanish
where those for $S$ do; so both sides are those for $S$, and the exponents are the same.
\end{proof}

\begin{lemma}\label{lem:finite-field}
Let $E$ be finite and $M$ a matroid on $E$.
\begin{enumerate}[label=(\alph*)]
\item A prime $p$ lies in $\Fch M$ if and only if there are a finite field $L$ of characteristic $p$,
$\tau\in\Aut(L)$, a $\Z$-valued matroid valuation $\nu$ of $M$ and $c\colon2^E\times E\times E\to
L\setminus\{0\}$ such that $(\nu,\tau,c)$ satisfies \eqref{eq:exchange} on $\init M\nu a$ for every
$a\in\Z^E$.
\item If $M$ has full ground, then $\Fch{\dual M}=\Fch M$ and $\Ach{\dual M}\setminus\{0\}\subseteq\Fch M$,
and for all $l,s,t,f\subseteq\N$, $\Hch{\dual M}=(l,t,s,f)$ if and only if $\Hch M=(l,s,t,f)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Descent. Let $p$ be prime, $K$ a field of characteristic $p$ with an automorphism $\varphi$,
$\varphi(z)=z^p$, $q\in\Z$, $\nu\colon2^E\to\Z$ and $c\colon2^E\times E\times E\to K\setminus\{0\}$ such that
$(\nu,\varphi^q,c)$ satisfies \eqref{eq:exchange} on $\init M\nu a$ for every $a$. Then there are a finite
field $L$ of characteristic $p$, its automorphism $\psi(z)=z^p$ and $c'\colon2^E\times E\times E\to
L\setminus\{0\}$ such that $(\nu,\psi^q,c')$ satisfies \eqref{eq:exchange} on $\init M\nu a$ for every $a$.
To see this, take one variable $X_t$ and one symbol $s_t$ for each triple $t=(B,i,j)$ in
$2^E\times E\times E$. Let $g^T_{Bij}$ be the constant $\delta_{ij}$ if $j\in B$, the variable
$X_{(B,i,j)}$ if $j\notin B$ and $B-i+j\in T$, and the constant $0$ otherwise. The equations are
$\sum_{u\in C}g^T_{Biu}\cdot s_{(B,i,u)}(g^T_{Cuj})-g^T_{Bij}$ for $T=\init M\nu a$, $a\in\Z^E$, $B,C\in T$,
$i\in B$, $j\in E$; the inequations are all variables; the power of $s_{(B,i,u)}$ is
$n_{(B,i,u)}=q\,\xd\nu{B,i,u}$. At $x=c$ with $\sigma_t=\varphi^{n_t}$, these tests are \eqref{eq:exchange}
for $(\nu,\varphi^q,c)$ and $c\ne0$. \Cref{lem:operations}(h) gives $L$, $\psi$ and $y$ satisfying the tests with
$\psi^{n_t}$; put $c'_t=y_t$.

(a) Let $p\in\Fch M$ via an algebraically closed field $K$ and a Frobenius flock $V$. As $K$ is perfect,
$\varphi(z)=z^p$ is an automorphism of $K$, and the shift of \cref{def:flock}(b) says
$w\in V_a\iff\varphi^{-1}w\in V_{a+\one}$. \Cref{prop:matrix} with $\sigma=\varphi^{-1}$ gives $\nu$ and $c$,
and the descent with $q=-1$ gives $L$, $\psi$ and $c'$, with the power $-\xd\nu{B,i,u}$ of Frobenius on
$s_{(B,i,u)}$; take $\tau=\psi^{-1}$.

Conversely let $L$, $\tau$, $\nu$ and $c$ be given. The automorphism group of $L$ is generated by the
Frobenius $\varphi_L$, which has finite order, so $\tau=\varphi_L^{-q}$ for some integer $q\ge1$. Let $K$ be
an algebraic closure of $L$ and $\theta$ the inverse of the Frobenius of $K$. The inclusion $f\colon L\to K$
satisfies $f\circ\varphi_L^{n}=\theta^{-n}\circ f$ for $n\in\Z$, so $(\nu,\theta^q,f\circ c)$ satisfies
\eqref{eq:exchange} on every $\init M\nu a$, with nonzero entries. As $(\theta^q)^{\xd\nu{B,i,u}}=
\theta^{\xd{q\nu}{B,i,u}}$ and $P^T$ depends only on $T$ and $c$, this is \eqref{eq:exchange} for
$(q\nu,\theta,f\circ c)$ on the same sets, and $q\nu$ is a matroid valuation of $M$.

We pass to the initial families of $q\nu$. Fix $a\in\Z^E$, let $b_e=\fl{a_e/q}$, $h=a-qb$,
$T=\init M{q\nu}a$ and $S=\init M\nu b$. Let $B\in T$, $i\in B$ and $j\notin B$ with $B-i+j\in\bases M$. As
$B$ minimises $q\nu-a$, $a_j-a_i\le q\,\xd\nu{B,i,j}$; as $qb_j\le a_j$ and $a_i<qb_i+q$, this gives
$b_j-b_i\le\xd\nu{B,i,j}$, that is, $\nu(B)-b(B)\le\nu(B-i+j)-b(B-i+j)$. A basis with this property for
all such $i,j$ lies in $\init M\nu b$ by \cref{lem:translation}(a); so $T\subseteq S$. If moreover $B-i+j\in S$, then $\xd\nu{B,i,j}=b_j-b_i$, so the
inequality reads $h_j\le h_i$, and $B-i+j\in T$ if and only if $h_j=h_i$. If $B-i+j\notin S$, then
$B-i+j\notin T$. Hence the hypotheses of \cref{lem:restriction} hold for $T\subseteq S$ and $h$, and
$(q\nu,\theta,f\circ c)$ satisfies \eqref{eq:exchange} on $\init M{q\nu}a$ for every $a$. By
\cref{prop:matrix} there is a compatible family $V$ over $K$ with support $M$ and
$w\in V_a\iff\theta w\in V_{a+\one}$. Applied to $(w_j^p)_{j\in E}$ in place of $w$, this is
$(w_j^p)_{j\in E}\in V_a\iff w\in V_{a+\one}$. So $V$ is a Frobenius flock of exponent $p$ over the
algebraically closed field $K$, and $p\in\Fch M$.

(b) Let $p\in\Fch M$ via $K$ and $V$ of dimension $r$. By \cref{lem:dual-flock}(a)--(c) the family
$W_a=\orth{(V_{-a})}$ is compatible, has support $\dual M$ as $M$ has full ground, and satisfies $w\in W_a\iff\varphi w\in
W_{a+\one}$ for the Frobenius $\varphi$ of $K$ by \eqref{eq:reverse}. \Cref{prop:matrix} for $\dual M$
and $\sigma=\varphi$ and the descent with $q=1$ give the data of (a) for $\dual M$, so $p\in\Fch{\dual
M}$; by symmetry $\Fch{\dual M}=\Fch M$. Then $\Ach{\dual M}\setminus\{0\}\subseteq\Fch{\dual M}$ by
\cref{prop:twisted}, $\Lch{\dual M}=\Lch M$ by \ref{fact:rows} of \cref{sec:defs}, and
$\Ach{\dual{(\dual M)}}=\Ach M$, so $\Hch{\dual M}$ is $\Hch M$ with the two middle entries exchanged.
\end{proof}

\section{Eliminating the valuation}\label{sec:records}

Bollen shows that a skeleton representation of a matroid flock extends uniquely to a linear-flock
representation \cite[Theorem~4.30, p.~55]{Bollen2018}, and gives a positive Gr\"obner test for the
Frobenius-flock representability of the matroid flock of a given valuation of a connected matroid at a
given prime \cite[Algorithm~2 and Theorem~7.11, p.~108]{Bollen2018}. He shows
\cite[Theorem~7.13, p.~110]{Bollen2018} that two rational valuations of the same combinatorial type
have the same initial matroids, and deduces \cite[Theorem~7.14, p.~111]{Bollen2018} that a matroid $M$ is
not linear-flock representable over a field $K$ if every combinatorial type has a valuation with an initial matroid
that is not linear over $K$; his flock condition \cite[Definition~7.15, p.~112]{Bollen2018}, that some
valuation has only initial matroids linear in characteristic $p$, is necessary for algebraicity, and he
leaves open whether finitely many valuations of a type decide representability
\cite[p.~111]{Bollen2018}. Cartwright and Varghese prove that a matroid and its dual have the same
Frobenius flock characteristic set by placing the skeleton of a given flock of the dual over a finite
extension of $\F_p$ and using the periodicity of Frobenius there \cite[proof of Theorem~5,
p.~18]{CartwrightVarghese2024}, and they state \cite[Lemma~16, p.~14]{CartwrightVarghese2024} that a
$\varphi$-linear flock can be stretched to a $\psi$-linear flock with $\psi^m=\varphi$,
$V'_{m\alpha}=V_\alpha$ and the same support matroid.

Throughout this section $E$ is a finite set and $M$ a matroid on $E$, with no hypothesis on its ground
set. By \cref{lem:finite-field}(a) a prime $p$ lies in $\Fch M$ exactly when \eqref{eq:exchange} holds
over a finite field of characteristic $p$ with some automorphism, for some $\Z$-valued matroid
valuation $\nu$ of $M$ and some everywhere nonzero $c$. The valuation enters this test through its
initial families and through the exponents $\xd\nu{B,i,j}$. We remove it in two steps: only finitely
many combinatorial records of valuations exist, and for a fixed record we may quantify over the whole
module of perturbations, imposing the exchange equations on the fixed families of the record. Every
solution of this enlarged search problem yields a solution for a genuine valuation. The exponents then become integral linear
forms in the coordinates of the perturbation, which a difference system absorbs.

Functions $\mu$ below map the subsets of $E$ to $\Z$. For a set $T$ of subsets of $E$, a field $L$ and $c\colon2^E\times E\times E\to L$, defined on all triples, $\xd\mu{B,i,j}$ and $P^T_{Bij}$ are as at the start of \cref{sec:matrices}, and we say that $(T,\mu,\sigma,c)$ \emph{satisfies} \eqref{eq:exchange} if $(\mu,\sigma,c)$ satisfies \eqref{eq:exchange} on $T$; so \cref{prop:matrix} asks this of $(\init M\nu a,\nu,\sigma,c)$ for every $a\in\Z^E$.

A \emph{record} on $E$ is a pair $\mathfrak r=(\mathcal Q,\mathcal T)$ of a set $\mathcal Q$ of
quadruples of subsets of $E$ and a set $\mathcal T$ of sets of subsets of $E$; as $E$ is finite, there
are finitely many records on $E$. The record of $\nu$ is
\[
\mathfrak r_M(\nu)=\bigl(\{(B,C,D,H):\nu(B)+\nu(C)=\nu(D)+\nu(H)\},\ \{\init M\nu a:a\in\Z^E\}\bigr),
\]
and $\mathfrak R(M)$ is the finite set of records $\mathfrak r_M(\nu)$ of the $\Z$-valued matroid
valuations $\nu$ of $M$. For a record $\mathfrak r=(\mathcal Q,\mathcal T)$ let $U_{\mathfrak r}$ be the
set of $\mu$ with $\mu(B)+\mu(C)=\mu(D)+\mu(H)$ for $(B,C,D,H)\in\mathcal Q$ such that every
$T\in\mathcal T$ has a \emph{potential} $d\in\Z^E$, that is, $\xd\mu{B,i,j}=d_j-d_i$ whenever $B\in T$,
$i\in B$, $j\notin B$ and $B-i+j\in T$. Both conditions are kept by sums (add the potentials) and by
integer multiples, so $U_{\mathfrak r}$ is a $\Z$-submodule of $\Z^{2^E}$. Finally
$\mathcal S_{\mathfrak r}$ is the set of primes $p$ for which there are a finite field $L$ of
characteristic $p$, $\sigma\in\Aut L$, $\mu\in U_{\mathfrak r}$ and $c$ with values in $L\setminus\{0\}$
such that $(T,\mu,\sigma,c)$ satisfies \eqref{eq:exchange} for every $T\in\mathcal T$.

A valuation lies in the module of its own record: $\nu\in U_{\mathfrak r_M(\nu)}$. Indeed, if
$T=\init M\nu a$, then $d=a$ is a potential, since $B$ and $B-i+j$ in $T$ have the same value of
$\nu-a$, which says $\xd\nu{B,i,j}=a_j-a_i$.

\begin{proposition}\label{prop:forward}
Let $E$ be finite and $M$ a matroid on $E$.
\begin{enumerate}[label=(\alph*)]
\item $\Fch M=\bigcup_{\mathfrak r\in\mathfrak R(M)}\mathcal S_{\mathfrak r}$.
\item For every record $\mathfrak r$ on $E$, $\mathcal S_{\mathfrak r}$ is an existential spectrum.
\item $\Fch M$ is an existential spectrum.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) If $p\in\Fch M$, \cref{lem:finite-field}(a) gives a finite field $L$ of characteristic $p$,
$\sigma\in\Aut L$, a $\Z$-valued matroid valuation $\nu$ of $M$ and an everywhere nonzero $c$ such that
$(\init M\nu a,\nu,\sigma,c)$ satisfies \eqref{eq:exchange} for every $a$. Then
$\mathfrak r=\mathfrak r_M(\nu)\in\mathfrak R(M)$ and $\mu=\nu\in U_{\mathfrak r}$ witness
$p\in\mathcal S_{\mathfrak r}$.

Conversely let $\mathfrak r=(\mathcal Q,\mathcal T)=\mathfrak r_M(\nu)$ for a $\Z$-valued matroid
valuation $\nu$ of $M$, and let $L$, $\sigma$, $\mu\in U_{\mathfrak r}$ and $c$ witness
$p\in\mathcal S_{\mathfrak r}$. By \cref{lem:finite-field}(a) it suffices to find a $\Z$-valued matroid
valuation $\rho$ of $M$ such that $(\init M\rho a,\rho,\sigma,c)$ satisfies \eqref{eq:exchange} for
every $a\in\Z^E$.

\emph{Step 1: the period.} As $E$ is finite, fix an integer $m\ge1$ with $\mu(C)-\mu(B)\le m$ for all
$B,C\subseteq E$. The group $\Aut L$ is finite; put $q=\ord(\sigma)(\card E+2)m$, so that $\sigma^q=1$
and $q\ge(\card E+2)m\ge2m$, and put $\rho=q\nu+\mu$. Then $\rho$ is a matroid valuation of $M$. Let
$U,V\in\bases M$ and $i\in U\setminus V$, let $j$ be the element given by $\nu$, and put $U'=U-i+j$ and
$V'=V-j+i$. If $\nu(U')+\nu(V')=\nu(U)+\nu(V)$, then $(U',V',U,V)\in\mathcal Q$, so $\mu$ and hence
$\rho$ satisfy the same equality. Otherwise $\nu(U')+\nu(V')\le\nu(U)+\nu(V)-1$, and
\[
\rho(U')+\rho(V')\le\rho(U)+\rho(V)-q+\bigl(\mu(U')-\mu(U)\bigr)+\bigl(\mu(V')-\mu(V)\bigr)
\le\rho(U)+\rho(V)-q+2m,
\]
which is at most $\rho(U)+\rho(V)$. Since $\xd\rho{B,i,j}=q\,\xd\nu{B,i,j}+\xd\mu{B,i,j}$ and
$\sigma^q=1$, the powers $\sigma^{\xd\rho{B,i,j}}$ and $\sigma^{\xd\mu{B,i,j}}$ agree, so for every $T$,
$(T,\rho,\sigma,c)$ satisfies \eqref{eq:exchange} if and only if $(T,\mu,\sigma,c)$ does.

\emph{Step 2: a uniform shift before rounding.} Fix $a\in\Z^E$ and put $T'=\init M\rho a$. Some
$c_0\in\{0,m,\dots,\card Em\}$ makes every residue $r_i=(a_i+c_0)\bmod q$ at least $m$. Indeed, if
$km<k'm$ both failed at $i$ and $r=(a_i+km)\bmod q<m$, then $r+(k'-k)m<(\card E+1)m\le q$, so
$(a_i+k'm)\bmod q=r+(k'-k)m\ge m$; thus each of the $\card E$ coordinates rules out at most one of the
$\card E+1$ values. Put $b_i=\fl{(a_i+c_0)/q}$, so that $a_i+c_0=qb_i+r_i$ with $m\le r_i\le q-1$, and
$T=\init M\nu b\in\mathcal T$. Then $T'\subseteq T$. By \cref{lem:translation}(a) it suffices that every $B\in T'$ satisfies $b_j-b_i\le\xd\nu{B,i,j}$ whenever
$i\in B$, $j\notin B$ and $B-i+j\in\bases M$. Minimality of $B$ for $\rho-a$ gives
$a_j-a_i\le\xd\rho{B,i,j}\le q\,\xd\nu{B,i,j}+m$, while
$a_j-a_i=q(b_j-b_i)+r_j-r_i\ge q(b_j-b_i)+m-(q-1)$. Hence $q(b_j-b_i)\le q\,\xd\nu{B,i,j}+q-1$, and
$b_j-b_i\le\xd\nu{B,i,j}$.

\emph{Step 3: the potential.} As $T\in\mathcal T$ and $\mu\in U_{\mathfrak r}$, $T$ has a potential
$d$ for $\mu$. Put $w=a-qb-d$. We claim that for $B\in T'$, $i\in B$ and $j\in E$,
\[
P^T_{Bij}\ne0\implies w_j\le w_i,\qquad
P^{T'}_{Bij}=\begin{cases}P^T_{Bij}&w_j=w_i,\\0&\text{otherwise}.\end{cases}
\]
For $j\in B$ both entries are $1$ if $j=i$ and $0$ otherwise. If $j\notin B$ and $B-i+j\notin T$, then
$B-i+j\notin T'$ and both vanish. If $j\notin B$ and $B-i+j\in T$, then, as $B\in T$ as well,
$\xd\nu{B,i,j}=b_j-b_i$ (both minimise $\nu-b$) and $\xd\mu{B,i,j}=d_j-d_i$, so
$\xd\rho{B,i,j}=q(b_j-b_i)+d_j-d_i$. Minimality of $B$ for $\rho-a$ gives
$a_j-a_i\le\xd\rho{B,i,j}$, that is $w_j\le w_i$, with equality if and only if $B-i+j\in T'$. This is
the claim.

\emph{Step 4: restriction.} By Step 2 and the claim, \cref{lem:restriction}, applied to $T'\subseteq T$ and $h=w$, shows that $(T',\mu,\sigma,c)$ satisfies \eqref{eq:exchange}, since $(T,\mu,\sigma,c)$ does; by Step 1 so does $(T',\rho,\sigma,c)$. As $a$ was arbitrary, $\rho$ is as required and $p\in\Fch M$.

(b) Let $\mathfrak r=(\mathcal Q,\mathcal T)$. As $\Z$ is Noetherian, $U_{\mathfrak r}\le\Z^{2^E}$ is
generated by finitely many $\rho_1,\dots,\rho_k$. Index the triples $\tau=(B,i,j)$, $B\subseteq E$,
$i,j\in E$, by $\nset n$ and use one variable $X_\tau$ and one automorphism symbol $s_\tau$ for each.
For $T\in\mathcal T$ let $\gamma^T_{Bij}$ be the constant $1$ if $j=i\in B$, the constant $0$ if
$j\in B\setminus\{i\}$, $X_{(B,i,j)}$ if $j\notin B$ and $B-i+j\in T$, and $0$ otherwise. Let $e$ be the
finite set of the terms
\[
\sum_{u\in C}\gamma^T_{Biu}\,s_{(B,i,u)}\bigl(\gamma^T_{Cuj}\bigr)-\gamma^T_{Bij}
\qquad(T\in\mathcal T,\ B,C\in T,\ i\in B,\ j\in E),
\]
and $d$ the set of the terms $X_\tau$. At $x_\tau=c_\tau$, with $s_\tau$ acting as
$\sigma^{\xd\mu\tau}$, the terms of $e$ vanish if and only if $(T,\mu,\sigma,c)$ satisfies
\eqref{eq:exchange} for every $T\in\mathcal T$, and those of $d$ are nonzero if and only if $c$ is
everywhere nonzero. For $\mu=\sum_lz_l\rho_l$ with $z\in\Z^k$ we have $\xd\mu\tau=w_\tau\cdot z$ with
$w_\tau=(\xd{\rho_1}\tau,\dots,\xd{\rho_k}\tau)$. Hence $\mathcal S_{\mathfrak r}$ is the set of
primes $p$ for which some finite field $L$ of characteristic $p$, $\sigma\in\Aut L$, $z\in\Z^k$ and
$x\in L^n$ satisfy $e$ and $d$ with $s_\tau$ acting as $\sigma^{w_\tau\cdot z}$.

It remains to replace these operators by $k$ independent ones. For a term $f$ in the symbols $s_\tau$
define $t(f)\in\Z^k$ by $t=0$ at variables and constants, the componentwise maximum at sums and
products, no change at negation and $t(s_\tau f)=t(f)-w_\tau$. For every $u\in\Z^k$ with $u\ge t(f)$
there is a term $g_u$ in the same variables and $k$ symbols $s'_1,\dots,s'_k$ such that for every field
$K$, $\sigma\in\Aut K$, $z\in\Z^k$ and $x\in K^n$,
\[
g_u^{(\sigma^{z_1},\dots,\sigma^{z_k})}(x)=\sigma^{u\cdot z}\bigl(f^{(\sigma^{w_\tau\cdot z})_\tau}(x)\bigr).
\]
At a variable $u\ge0$, and $g_u$ applies each $s'_l$ $u_l$ times to it; an integer constant is its own $g_u$;
at sums, products and negations we combine the terms $g_u$ of the arguments, as $\sigma^{u\cdot z}$ is
a ring automorphism; and for $s_\tau f$ we take the term $g_{u+w_\tau}$ of $f$, as $u+w_\tau\ge t(f)$
and $\sigma^{(u+w_\tau)\cdot z}=\sigma^{u\cdot z}\sigma^{w_\tau\cdot z}$. As $\sigma^{u\cdot z}$ is
injective, $g=g_{t(f)}$ vanishes exactly when $f$ does. Let $e'$ and $d'$ be lists of the terms $g$
for $f$ in $e$ and in $d$. If $p\in\mathcal S_{\mathfrak r}$, the automorphisms $\sigma^{z_l}$ solve
$e'$ and $d'$. Conversely, if a finite field $L$ of characteristic $p$, automorphisms $\alpha_1,\dots,\alpha_k$ and $x$ solve $e'$ and $d'$, then each $\alpha_l$ is $\phi^{z_l}$ for the Frobenius $\phi$ of $L$ and some $z_l\in\N$, the automorphisms of a finite field being generated by Frobenius, so $\sigma=\phi$ and this $z$ give $p\in\mathcal S_{\mathfrak r}$. Thus
$\mathcal S_{\mathfrak r}=\Spec nk{e'}{d'}$.

(c) The set $\mathfrak R(M)$ is finite, so (a), (b) and \cref{lem:operations}(b) and~(d), starting from $\varnothing=\CN1$, give (c).
\end{proof}

\begin{proof}[Proof of \cref{thm:spectra}, (i)$\Rightarrow$(ii)$\Rightarrow$(iii)]
If $M$ is a matroid on $\nset n$ with full ground and $\Fch M=s$, then $s$ is an existential spectrum by
\cref{prop:forward}(c), which does not use the full ground. If $s=\Spec mked$, then
\cref{lem:operations}(g) gives a list $f$ of length $\card e+1$ with $s=\Spec{m+1}kf\varnothing$.
\end{proof}

\section{Addition and ordered multiplication}\label{sec:gates}

This section and the next three prove the converse direction of \cref{thm:spectra} and the
construction of \cref{thm:prescription}. One finite partial linear space defining a simple rank-three
matroid, independent of any characteristic, encodes a finite system of additions and ordered products
(\cref{lem:gates}), and a compatible family supported on it with $V_{a+\one}=\{\sigma\circ w:w\in V_a\}$ for a field
automorphism $\sigma$ yields integral weights and nonzero
coefficients satisfying twisted equations (\cref{prop:homogeneous}). Cartwright and Varghese \cite[Lemma~7, p.~4]{CartwrightVarghese2024}, attributing it
to Evans and Hrushovski, state that for a system of equations $x_i=x_j+x_k$ with $j,k\ne0$ and $x_i=x_jx_k$ with
$i,j,k\notin\{0,1\}$, always with $i\ne j,k$, in pairwise distinct variables with $x_0=0$ and $x_1=1$,
there is a matroid whose linear realizability over
each infinite field is equivalent to solvability there and whose algebraicity over a field is
equivalent to representability over the division ring generated by the endomorphisms of a
one-dimensional algebraic group over a field of the same characteristic.

A \emph{gate system} $\Gamma$ consists of sets $\Lambda$ of \emph{labels}, $\mathcal A$ of
\emph{additions} and $\mathcal P$ of \emph{products}, a label $\mathbf u$, and labels
$x_\gamma,y_\gamma,z_\gamma$ for every gate $\gamma\in\mathcal A\sqcup\mathcal P$; we write
$x_\gamma+y_\gamma=z_\gamma$ for an addition and $x_\gamma y_\gamma=z_\gamma$ for a product, the order
of the factors being part of the data. It is \emph{admissible} if $x_\gamma,y_\gamma\ne z_\gamma$
for every addition and $x_\gamma,y_\gamma\notin\{\mathbf u,z_\gamma\}$ for every product; equal
summands or equal factors are allowed. The point set $E_{\Gamma}$ consists of distinct points $U$
and $V$, one point for each label, denoted by the label, and the \emph{private points}
$m^\gamma_0,\dots,m^\gamma_3$ of each addition and $m^\gamma_0,\dots,m^\gamma_4$ of each product. The
\emph{lines} are the \emph{common line} $\{U,V\}\cup\Lambda$ and, for every gate $\gamma$ and every
column of \cref{tab:gates}, the set of the private points $m^\gamma_i$ with $i$ in its first row and
the point in its second row. A \emph{gate solution} of $\Gamma$ in a division ring $D$ is an
injective map $v\colon\Lambda\to D\setminus\{0\}$ with $v(\mathbf u)=1$,
$v(z_\gamma)=v(x_\gamma)+v(y_\gamma)$ for every addition and $v(z_\gamma)=v(x_\gamma)v(y_\gamma)$ for
every product. These definitions are used for arbitrary sets; whenever the matroid $M_\Gamma$ below is
formed, $\Lambda$, $\mathcal A$ and $\mathcal P$ are finite.

\begin{table}[ht]
\centering
\caption{The six lines of a gate}\label{tab:gates}
\begin{tabular}{lcccccc}
\toprule
addition $x+y=z$ & $01$ & $02$ & $12$ & $03$ & $13$ & $23$\\
 & $x$ & $z$ & $V$ & $V$ & $U$ & $y$\\
\midrule
product $xy=z$ & $012$ & $034$ & $13$ & $23$ & $14$ & $24$\\
 & $U$ & $V$ & $\mathbf u$ & $x$ & $y$ & $z$\\
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}\label{lem:gates}
Let $\Gamma$ be an admissible gate system.
\begin{enumerate}[label=(\roman*)]
\item Two distinct points of $E_{\Gamma}$ lie on at most one line. If $\Lambda$, $\mathcal A$ and $\mathcal P$ are finite, the sets of at most two points
and the three-element sets contained in no line are the independent sets of a matroid $M_{\Gamma}$
on $E_{\Gamma}$ with full ground. If $\Gamma$ has a private point, then $M_{\Gamma}$ is
simple of rank three and its bases are the three-element subsets of $E_{\Gamma}$ contained in no
line.
\item Let $\Lambda$, $\mathcal A$, $\mathcal P$ be finite, $D$ an infinite division ring and $v$ a gate solution of $\Gamma$ in $D$. Then there
is $\rho\colon E_{\Gamma}\to D^3$ such that for every $I\subseteq E_{\Gamma}$, $I$ is
independent in $M_{\Gamma}$ if and only if $(\rho(e))_{e\in I}$ is linearly independent for the
left action of $D$ on $D^3$.
\item Let $\Lambda$, $\mathcal A$, $\mathcal P$ be finite, $K$ a field, $W$ a vector space over $K$ and $f\colon E_{\Gamma}\to W$ such that for
every $I\subseteq E_{\Gamma}$, $I$ is independent in $M_{\Gamma}$ if and only if
$(f(e))_{e\in I}$ is linearly independent. Then there is an injective map
$c\colon\Lambda\to K\setminus\{0\}$ with $c(\mathbf u)=1$ and $c(z_\gamma)=c(x_\gamma)c(y_\gamma)$ for
every product $\gamma$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Within a gate every pair of private indices lies in exactly one column of its row of
\cref{tab:gates}, and by admissibility the points of the common line in the columns through one
private index are distinct, also when $x=y$; lines of different gates meet only in the common line,
which meets each gate line in one point. So two distinct points lie on at most one line. For such
lines on a finite set the stated sets form a matroid with full ground (an independent pair is
augmented from an independent triple $T$ by a point of $T$ off the line through the pair, or by any point of $T$ outside the pair if no line contains it), and if
some triple lies in no line, it is simple of rank three with the stated bases. A private point $o$
gives the triple $\{o,U,V\}$.

(ii) Let $D$ act from the left on $D^2\oplus D^{\mathcal A\sqcup\mathcal P}$. Put
$\rho'(U)=(1,0;0)$, $\rho'(V)=(0,1;0)$, $\rho'(s)=(1,v(s);0)$ for a label $s$, and
$\rho'(m^\gamma_i)=(q^\gamma_i;e_\gamma)$, where $e_\gamma$ is the unit vector of $\gamma$ and, with
$x=v(x_\gamma)$, $y=v(y_\gamma)$, $z=v(z_\gamma)$,
\[
(q^\gamma_0,\dots,q^\gamma_3)=\bigl((0,0),(1,x),(1,z),(0,x)\bigr),\qquad
(q^\gamma_0,\dots,q^\gamma_4)=\bigl((0,0),(1,0),(x^{-1},0),(0,-1),(0,-y)\bigr)
\]
for an addition and a product respectively. For every column of \cref{tab:gates} the differences of
the listed $q^\gamma_i$ are nonzero left multiples of the first two coordinates of the point of the
common line; for instance $q_2-q_1=(0,z-x)=y(0,1)$ for an addition, and for a product
$q_3-q_1=-(1,1)$ with $v(\mathbf u)=1$ and $q_4-q_2=-x^{-1}(1,xy)$, which fixes the order of the
factors. Hence the images of the points of a line are dependent, while every pair is independent, as
$v$ is injective and nowhere zero and each $q^\gamma$ is injective, since $0\ne x\ne z$ for an addition and $x,y\notin\{0,1\}$ for a
product. A triple containing a private point of $\gamma$ and no other point of $\gamma$ is
independent by its coordinate at $\gamma$, and it lies in no line. In a triple of two private points
$m^\gamma_i,m^\gamma_j$ and a point $c$ of the common line, a dependence has opposite coefficients on
the first two, so it exists exactly when $q^\gamma_j-q^\gamma_i$ is proportional to the direction of
$c$, that is when $c$ is the point of the column containing $i$ and $j$; with $c$ private of another
gate the triple is independent. Three private points of one gate are dependent exactly when their
$q^\gamma_i$ are affinely collinear, which among the listed vectors happens only for $012$ and $034$ of
a product. Three points of the common line are dependent. Thus for $\card I\le3$, $I$ is independent
in $M_{\Gamma}$ if and only if $\rho'|_I$ is.

While the dimension of the space exceeds three, the quotient by a vector outside the finitely many
spans of at most three images keeps the independence of every set of at most three images; such a
vector exists because a vector space over an infinite division ring is no finite union of proper
subspaces. Composing these quotients with an embedding gives a linear map to $D^3$ that keeps
independence of sets of at most three images and, being linear, dependence; sets of four or more
points are dependent on both sides.

(iii) For a label $s$ the triple $\{s,U,V\}$ is dependent and its pairs are independent, so there are
$\mu_s,\lambda_s\in K\setminus\{0\}$ with $\mu_sf(s)=f(U)+\lambda_sf(V)$; if $\lambda_r=\lambda_s$ then
$f(r),f(s)$ are proportional and $r=s$. Let $\gamma$ be a product and $o=m^\gamma_0$. As
$\{o,U,V\}$ is independent and $m^\gamma_1,m^\gamma_2$ lie on the line $012$, for $i\in\{1,2\}$ the
vector $f(m^\gamma_i)$ is a nonzero multiple of $f(o)+A_if(U)$ with $A_i\ne0$; likewise
$f(m^\gamma_j)$ is a nonzero multiple of $f(o)+B_jf(V)$ with $B_j\ne0$ for $j\in\{3,4\}$. If $P$ is the
point of the column containing $i$ and $j$, then $f(P)$ lies in the span of $f(m^\gamma_i)$ and
$f(m^\gamma_j)$, and comparing coefficients in
$f(U)+\lambda_Pf(V)=\alpha(f(o)+A_if(U))+\beta(f(o)+B_jf(V))$ gives $\alpha=-\beta$, $\alpha A_i=1$
and $\beta B_j=\lambda_P$, so $\lambda_PA_i=-B_j$. The columns $13,23,14,24$ give
$\lambda_{\mathbf u}A_1=-B_3$, $\lambda_xA_2=-B_3$, $\lambda_yA_1=-B_4$ and $\lambda_zA_2=-B_4$, hence
$\lambda_z\lambda_{\mathbf u}=\lambda_x\lambda_y$, and $c(s)=\lambda_s/\lambda_{\mathbf u}$ has the
stated properties.
\end{proof}

For a map $\nu$ from the finite subsets of $E_{\Gamma}$ to an additive group write
$\nu(abc)=\nu(\{a,b,c\})$. For a private point $o$ and a label $x$ put
\[
d_x(o)=\nu(xoU)-\nu(xoV),\qquad f_x(o)=\nu(xoV)-\nu(oUV),
\]
and for a product $\gamma$, with $o=m^\gamma_0$, put $s_i=\nu(m^\gamma_ioV)-\nu(m^\gamma_iUV)$ for
$i\in\{1,2\}$ and $t_j=\nu(m^\gamma_joU)-\nu(m^\gamma_jUV)$ for $j\in\{3,4\}$.

\begin{lemma}\label{lem:line-weights}
\begin{enumerate}[label=(\alph*)]
\item Let $\Gamma$ be admissible, $R$ an additive commutative group with a linear order and $\nu$
an $R$-valued matroid valuation of $M_{\Gamma}$. For private points $o,o'$ and every label $x$,
$d_x(o)=d_x(o')$ and $f_x(o)=f_x(o')$; we write $d_x$ and $f_x$. For every product $\gamma$, every
$i\in\{1,2\}$ and $j\in\{3,4\}$ and the point $P$ of the column of \cref{tab:gates} containing $i$ and
$j$, $d_P=t_j-s_i$, and
\[
d_{z_\gamma}-d_{\mathbf u}=(d_{x_\gamma}-d_{\mathbf u})+(d_{y_\gamma}-d_{\mathbf u}).
\]
\item Let $E$ be finite, $M$ a matroid on $E$, $K$ a field and $V$ compatible of dimension $r$ over
$K$ such that for every $B\subseteq E$, $B\in\bases M$ if and only if $B\sim a$ for some $a\in\Z^E$.
Let $u\ne v$ and $x$ be points of $E$ with $\{u,v,x\}$ not independent in $M$. If $\{o,u,v\}\sim a$,
$\{o',u,v\}\sim b$, $a$ and $b$ agree at $u,v,x$, and $s,t,s',t'\in K$ satisfy $w_x=sw_u+tw_v$ for
all $w\in V_a$ and $w_x=s'w_u+t'w_v$ for all $w\in V_b$, then $s=s'$ and $t=t'$.
\item If in (b) moreover $\sigma$ is an automorphism of $K$ with $w\in V_a\iff\sigma\circ w\in
V_{a+\one}$ for all $a$ and $w$, then for all $e,f\in\Z$ there is $c\in K\setminus\{0\}$ such that
$t/s=\sigma^{a_u}(c)$ whenever $\{o,u,v\}\sim a$, $a_u-a_v=e$, $a_x-a_u=f$, $s,t\in K\setminus\{0\}$
and $w_x=sw_u+tw_v$ for all $w\in V_a$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Two points of a line and a point off it form a basis by \cref{lem:gates}(i), as $\Gamma$ has a
private point. Let $X,Y,Z$ be distinct points of a line and $a,b$ points off it. Exchanging $X$ from
$XZa$ against $YZb$ cannot use $b$, which would leave $XYZ$, so it uses $Y$:
$\nu(YZa)+\nu(XZb)\le\nu(XZa)+\nu(YZb)$. With $a,b$ interchanged the reverse inequality holds, so
\[
\nu(XZa)-\nu(YZa)=\nu(XZb)-\nu(YZb).
\]
On the common line, $(X,Y,Z)=(U,V,x)$ and $(x,U,V)$ with $(a,b)=(o,o')$ give the first assertion.
Similarly, let $X,Y$ be distinct, $r,s,t$ distinct points outside $\{X,Y\}$ and $e\notin\{r,s,t\}$
with $rXY,sXY,est,ert$ bases and $tXY,rst$ not bases. Exchanging $r$ from $rXY$ against $est$ cannot
use $e$ or $t$, so it uses $s$; with $r,s$ interchanged,
\[
\nu(rXY)+\nu(est)=\nu(sXY)+\nu(ert).
\]
Let $o=m^\gamma_0$, $a=m^\gamma_i$ and $b=m^\gamma_j$; the column line through $a,b,P$ misses $o$, $a$
lies on the line $012$ through $o,U$ and $b$ on the line $034$ through $o,V$. The identity for
$(X,Y;r,s,t;e)$ equal to $(U,V;a,b,P;o)$, $(o,V;a,P,b;o)$ and $(o,U;b,P,a;o)$ gives
\begin{gather*}
\nu(aUV)+\nu(obP)=\nu(bUV)+\nu(oaP),\qquad
\nu(aoV)+\nu(oPb)=\nu(PoV)+\nu(oab),\\
\nu(boU)+\nu(oPa)=\nu(PoU)+\nu(oba).
\end{gather*}
Subtracting the second from the third and using the first,
$d_P=\nu(PoU)-\nu(PoV)=\nu(boU)-\nu(bUV)-\nu(aoV)+\nu(aUV)=t_j-s_i$. The columns $13,23,14,24$ give
$d_{\mathbf u}=t_3-s_1$, $d_x=t_3-s_2$, $d_y=t_4-s_1$ and $d_z=t_4-s_2$, whence the product rule.

(b) Let $J=\{u,v,x\}$ and $r_c(J)=\dim\pr J(V_c)$. For every $c$ choose, by \ref{fact:rows} of \cref{sec:defs}, $B\sim c+\one_J$. Since $r=r_c(J)+r_{c+\one_J}(E\setminus J)$ and $\pr{B\setminus J}$ is onto on
$V_{c+\one_J}$, we get $r_c(J)\le\card{B\cap J}\le2$, as $J$ is not independent. If $\{o,u,v\}\sim a$,
then $\pr{\{u,v\}}$ is onto on $V_a$, so $r_a(J)=2$, and likewise $r_b(J)=2$. For $i\notin J$,
$\zr i(V_{c+e_i})\subseteq V_c$ and $\zr i$ keeps the coordinates in $J$, so
$\pr J(V_{c+e_i})\subseteq\pr J(V_c)$. With $c$ the coordinatewise minimum of $a$ and $b$, which agrees
with both on $J$, the projections of $V_a$ and $V_b$ to $J$ lie in that of $V_c$, of dimension at most
two, hence coincide. Taking $w\in V_a$ with $(w_u,w_v)=(1,0)$ and $(0,1)$ gives $s=s'$ and $t=t'$.

(c) If $w_x=sw_u+tw_v$ on $V_a$, then $w_x=\sigma^m(s)w_u+\sigma^m(t)w_v$ on
$V_{a+m\one}=\{\sigma^m\circ w:w\in V_a\}$, and $\{o,u,v\}\sim a$ implies $\{o,u,v\}\sim a+m\one$. If
an occurrence $(a,o,s,t)$ as in the statement exists, put $c=\sigma^{-a_u}(t/s)$; otherwise $c=1$. For
a second occurrence $(b,o',s',t')$ let $m=b_u-a_u$; then $a+m\one$ agrees with $b$ at $u,v,x$, and (b)
gives $t'/s'=\sigma^m(t/s)=\sigma^{b_u}(c)$.
\end{proof}

In the rest of this section $\Gamma$ is admissible, $K$ is a field and $V$ is compatible of
dimension $r$ over $K$ with support $M_{\Gamma}$: for every $B\subseteq E_{\Gamma}$,
$B\in\bases{M_{\Gamma}}$ if and only if $B\sim a$ for some $a$. Then $\nu$ denotes the
$\Z$-valued matroid valuation of $M_{\Gamma}$ given by \cref{prop:integral-valuation}(b), so that
$B\sim a$ if and only if $B\in\init{M_{\Gamma}}\nu a$, and $d_x,f_x,s_i,t_j$ refer to this $\nu$.
Weights $a$ are prescribed on a frame by the following form of \cref{lem:translation}, proved in the
same way: for a matroid $M$ on a finite set $E$, a $\Z$-valued matroid valuation $\nu$ of $M$, a basis $B$ and $d\colon E\to\Z$ there is $a$ with
$B\in\init M\nu a$ and $a=d$ on $B$ such that, for every $j\notin B$ and $t\in\Z$ with
$\nu(B-i+j)+d_i=t$ for every $i\in B$ with $B-i+j\in\bases M$, if there is such an $i$, then all
these $B-i+j$ lie in $\init M\nu a$ and $a_j=t-\nu(B)$. We call $\nu(B-i+j)+d_i$ the \emph{cost} of the
replacement of $i$ by $j$.

\begin{lemma}\label{lem:addition}
Let $e\in\Z$.
\begin{enumerate}[label=(\alph*)]
\item Let $\gamma$ be an addition with $d_{x_\gamma}=d_{y_\gamma}=d_{z_\gamma}=e$. There are
$a\in\Z^{E_{\Gamma}}$ and, for every label $s$ with $d_s=e$, elements
$\alpha_s,\beta_s\in K\setminus\{0\}$, such that $\{m^\gamma_0,U,V\}\sim a$, $a_U=e$, $a_V=0$, and for
every label $s$ with $d_s=e$, $a_s=f_s+e$ and $w_s=\alpha_sw_U+\beta_sw_V$ for all $w\in V_a$;
moreover $\beta_{z_\gamma}/\alpha_{z_\gamma}=\beta_{x_\gamma}/\alpha_{x_\gamma}
+\beta_{y_\gamma}/\alpha_{y_\gamma}$.
\item If there is an addition and $d_{x_\gamma}=d_{y_\gamma}=d_{z_\gamma}=e$ for every addition
$\gamma$, then there is $c\colon\Lambda\to K$ with $c(s)\ne0$ whenever $d_s=e$ and
$c(z_\gamma)=c(x_\gamma)+c(y_\gamma)$ for every addition $\gamma$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $o=m^\gamma_0$, $m_i=m^\gamma_i$, $x,y,z$ for the labels of $\gamma$, and
$H_i=\nu(m_ioU)-\nu(m_iUV)$, $J_i=\nu(m_ioV)-\nu(m_iUV)$. The line identity of the proof of
\cref{lem:line-weights}(a) on the columns $01$, $02$, $12$ and $13$ gives $H_1-J_1=d_x=e$,
$H_2-J_2=d_z=e$, $J_2=J_1$ and $H_3=H_1$. Prescribe $(a_o,a_U,a_V)=(J_1+e,e,0)$ on the basis $oUV$.
For a label $s$ with $d_s=e$, the triple $sUV$ is no basis and the costs of $soV$ and $soU$ are
$\nu(soV)+e$ and $\nu(soU)$, equal as $d_s=e$; so $soV,soU\sim a$ and $a_s=f_s+e$. For
$i\in\{1,2,3\}$ the costs of the replacements of $o$, $U$ and $V$ by $m_i$, minus $\nu(m_iUV)$, are
\[
\begin{array}{c|ccc}
 & m_iUV & m_ioV & m_ioU\\\hline
i=1 & J_1+e & J_1+e & H_1\\
i=2 & J_1+e & J_2+e & H_2\\
i=3 & J_1+e & & H_3
\end{array}
\]
with the forbidden replacement left blank. For $i=1,2$, the three allowed costs are equal because
$J_i=J_1$ and $H_i=J_1+e$. For $i=3$ the replacement giving $m_3oV$ is forbidden. The two remaining
costs are equal because $H_3=H_1=J_1+e$. Thus $m_iUV\sim a$ for all three indices and $m_1oV\sim a$.

By \ref{fact:rows} and the bijectivity of $\pr{\{o,U,V\}}$ on $V_a$, there is
$\varphi\colon E_{\Gamma}\to K^3$ with $V_a=W(\varphi)$ and $\varphi(o),\varphi(U),\varphi(V)$ the
unit vectors, and a triple $T$ satisfies $T\sim a$ if and only if $\det\varphi(T)\ne0$; triples on a line
are no bases, so their determinants vanish. For a label $s$ with $d_s=e$, $\varphi(s)=(0,\alpha_s,
\beta_s)$, so $w_s=\alpha_sw_U+\beta_sw_V$ on $V_a$, and $soV,soU\sim a$ give $\alpha_s,\beta_s\ne0$;
put $r_s=\beta_s/\alpha_s$. As $m_iUV\sim a$, $\varphi(m_i)$ is a nonzero multiple of some
$(1,p_i,q_i)$, and $m_1oV\sim a$ gives $p_1\ne0$. The columns give, in order: $q_1=p_1r_x$ (line
$01$ through $o$), $q_2=p_2r_z$ ($02$), $p_2=p_1$ ($12$ through $V$), $p_3=0$ ($03$), $q_3=q_1$ ($13$
through $U$), and finally $\varphi(y)$ is proportional to
$(1,p_2,q_2)-(1,p_3,q_3)=p_1(0,1,r_z-r_x)$ ($23$), so $r_y=r_z-r_x$.

(b) Fix an addition $\gamma_0$ and put $c(s)=\beta_s/\alpha_s$ with the data of (a) for $\gamma_0$, and
$c(s)=1$ if $d_s\ne e$. For another addition $\gamma$, the indices of (a) for $\gamma$ and $\gamma_0$
agree at $U$, at $V$ and at every label $s$ with $d_s=e$, and $\{U,V,s\}$ is not independent, so
\cref{lem:line-weights}(b) shows that both give the same $\alpha_s$ and $\beta_s$. Hence (a) for
$\gamma$ gives $c(z_\gamma)=c(x_\gamma)+c(y_\gamma)$.
\end{proof}

For a field $L$, an automorphism $\sigma$ of $L$, $w\colon\Lambda\to\Z$ and $c\colon\Lambda\to L$
consider the conditions
\begin{equation}\label{eq:homogeneous}
\begin{gathered}
c(s)\ne0\ (s\in\Lambda),\qquad w(\mathbf u)=0,\qquad c(\mathbf u)=1,\\
w(z_\gamma)=w(x_\gamma)+w(y_\gamma),\quad
c(z_\gamma)=c(x_\gamma)\,\sigma^{w(x_\gamma)}\bigl(c(y_\gamma)\bigr)\qquad(\gamma\in\mathcal P),\\
c(z_\gamma)=c(x_\gamma)+c(y_\gamma)\qquad(\gamma\in\mathcal A,\ w(x_\gamma)=w(y_\gamma)=w(z_\gamma)).
\end{gathered}
\end{equation}
In a product the power of $\sigma$ is the weight of the first factor and acts on the coefficient of the
second; an addition is required only at equal weights, and $c$ need not be injective.

\begin{proposition}\label{prop:homogeneous}
Let $\Gamma$ be an admissible gate system with a private point.
\begin{enumerate}[label=(\alph*)]
\item Let $K$ and $V$ be as above and $\sigma$ an automorphism of $K$ with $w\in V_a\iff\sigma\circ
w\in V_{a+\one}$ for all $a$ and $w$. Then there are $w$ and $c$ satisfying \eqref{eq:homogeneous} over
$K$ with $\sigma$.
\item Let $\epsilon$ be a bijection of $E_{\Gamma}$ onto a finite set and $p\in\Fch{\epsilon(M_{\Gamma})}$. Then there are a finite field $L$ of characteristic $p$, an automorphism $\sigma$ of $L$, $w$
and $c$ satisfying \eqref{eq:homogeneous}.
\item For every $p\in\Lch{M_{\Gamma}}$ there are a field $L$ of characteristic $p$, $w$ and $c$
satisfying \eqref{eq:homogeneous} with $\sigma$ the identity.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Fix a private point. Apply \cref{lem:line-weights}(c) to $(u,v,x)=(U,V,x)$ for every label $x$,
with $(e,f)=(d_x,f_x)$, to obtain $b_x\ne0$, and put $w(x)=d_{\mathbf u}-d_x$ and
$c(x)=b_x/b_{\mathbf u}$. Then $c(x)\ne0$, $c(\mathbf u)=1$, $w(\mathbf u)=0$, and the product rule of
\cref{lem:line-weights}(a) is $w(z_\gamma)=w(x_\gamma)+w(y_\gamma)$.

Let $\gamma$ be an addition with $w(x_\gamma)=w(y_\gamma)=w(z_\gamma)$, that is
$d_{x_\gamma}=d_{y_\gamma}=d_{z_\gamma}=e$. The index $a$ of \cref{lem:addition}(a) has
$\{m^\gamma_0,U,V\}\sim a$, $a_U-a_V=e=d_s$ and $a_s-a_U=f_s$ for $s\in\{x_\gamma,y_\gamma,z_\gamma\}$,
so $\beta_s/\alpha_s=\sigma^e(b_s)$ by the choice of $b_s$. As $\sigma^e$ is additive and injective,
$b_{z_\gamma}=b_{x_\gamma}+b_{y_\gamma}$; divide by $b_{\mathbf u}$.

Let $\gamma$ be a product, $o=m^\gamma_0$, $m_i=m^\gamma_i$ and $x,y,z$ its labels. For $i\in\{1,2\}$
let $A_i\ne0$ be given by \cref{lem:line-weights}(c) for $(u,v,x)=(o,U,m_i)$, a triple on the line
$012$, with $(e,f)=(s_i,\nu(m_iUV)-\nu(oUV))$; for $j\in\{3,4\}$ let $B_j\ne0$ be given for
$(o,V,m_j)$, on the line $034$, with $(e,f)=(t_j,\nu(m_jUV)-\nu(oUV))$. We show that for the point $P$
of the column containing $i$ and $j$,
\[
\sigma^{-s_i}(b_P)\,A_i=-B_j .
\]
Prescribe $(a_o,a_U,a_V)=(t_j,t_j-s_i,0)$ on the basis $oUV$. The allowed replacements and their costs
are $m_iUV$ and $m_ioV$, both of cost $\nu(m_iUV)+t_j$ by the definition of $s_i$ ($m_ioU$ lies on
$012$); $m_jUV$ and $m_joU$, both of cost $\nu(m_jUV)+t_j$ ($m_joV$ lies on $034$); and $PoV$ and
$PoU$, both of cost $\nu(PoV)+t_j-s_i$ because $d_P=t_j-s_i$ by \cref{lem:line-weights}(a). So all of
them are $\sim a$, with $a_{m_i}-a_o=\nu(m_iUV)-\nu(oUV)$, $a_{m_j}-a_o=\nu(m_jUV)-\nu(oUV)$ and
$a_P-a_U=f_P$. Take $\varphi$ as in the proof of \cref{lem:addition} with $\varphi(o),\varphi(U),
\varphi(V)$ the unit vectors. Then
\[
\varphi(m_i)=(\kappa_0,\kappa_1,0),\qquad\varphi(m_j)=(\lambda_0,0,\lambda_2),\qquad
\varphi(P)=(0,\eta_1,\eta_2)
\]
with $\kappa_0,\kappa_1,\lambda_0,\lambda_2,\eta_1,\eta_2$ nonzero, by the six memberships above and the lines $012$, $034$ and the common
line. Since $a_o-a_U=s_i$, $a_o-a_V=t_j$ and $a_U-a_V=d_P$, the choice of $A_i$, $B_j$ and $b_P$ gives
$\kappa_1/\kappa_0=\sigma^{t_j}(A_i)$, $\lambda_2/\lambda_0=\sigma^{t_j}(B_j)$ and
$\eta_2/\eta_1=\sigma^{t_j-s_i}(b_P)$. The three points lie on a line, so
$0=\det\bigl(\varphi(m_i),\varphi(m_j),\varphi(P)\bigr)=-\kappa_0\lambda_2\eta_1-\kappa_1\lambda_0\eta_2$;
divide by $\kappa_0\lambda_0\eta_1$ and apply $\sigma^{-t_j}$.

The columns $13,23,14,24$ give $\sigma^{-s_1}(b_{\mathbf u})A_1=-B_3$, $\sigma^{-s_2}(b_x)A_2=-B_3$,
$\sigma^{-s_1}(b_y)A_1=-B_4$ and $\sigma^{-s_2}(b_z)A_2=-B_4$. Hence
$\sigma^{-s_2}(b_z/b_x)=B_4/B_3=\sigma^{-s_1}(b_y/b_{\mathbf u})$, so
$b_z/b_x=\sigma^{s_2-s_1}(b_y/b_{\mathbf u})$, and $s_2-s_1=d_{\mathbf u}-d_x=w(x)$ by
\cref{lem:line-weights}(a). Dividing by $b_{\mathbf u}$ gives $c(z)=c(x)\,\sigma^{w(x)}(c(y))$.

(b) By \cref{lem:finite-field}(a) and \cref{prop:matrix} there are a finite field $L$ of
characteristic $p$, an automorphism $\sigma$ of $L$ and a compatible family $V$ over $L$ with
$V_{a+\one}=\{\sigma\circ w:w\in V_a\}$ and support $\epsilon(M_{\Gamma})$; at $a\in\Z^{E_\Gamma}$,
the vectors $v\circ\epsilon$ with $v\in V_{a\circ\epsilon^{-1}}$ form such a family with support
$M_{\Gamma}$, and (a) applies.

(c) Let $v\colon E_{\Gamma}\to L^k$ over a field $L$ of characteristic $p$ represent $M_{\Gamma}$ and
$W=W(v)$; by \ref{fact:rows}, $B$ is a basis if and only if $\pr B|_W$ is bijective. For a basis $B$
and $i\in B$ let $R_{Bi}\in W$ be $1$ at $i$ and $0$ on $B\setminus\{i\}$; then $B-i+j$ is a basis if
and only if $R_{Bi}(j)\ne0$. Put $c_{Bij}=R_{Bi}(j)$ if $B-i+j$ is a basis and $c_{Bij}=1$
otherwise. For bases $B,C$ and $i\in B\setminus C$, the $i$-coordinate of the expansion
$R_{Bi}=\sum_{j\in C}R_{Bi}(j)R_{Cj}$ is $1=\sum_{j\in C}R_{Bi}(j)R_{Cj}(i)$. Some summand is nonzero,
necessarily with $j\in C\setminus B$, and both exchanged sets are bases. So $0$ is a matroid valuation
of $M_{\Gamma}$, and the expansions, with $\sigma$ the identity, are \eqref{eq:exchange} on the family
of all bases. For the valuation $0$, a basis $B\in\init{M_{\Gamma}}0a$ has $a_j\le a_i$ whenever
$B-i+j$ is a basis, with equality exactly when $B-i+j\in\init{M_{\Gamma}}0a$, so
\cref{lem:restriction} with $h=a$ passes \eqref{eq:exchange} to every initial family.
\Cref{prop:matrix} gives a compatible family over $L$ with identity shift and support $M_{\Gamma}$,
and (a) applies.
\end{proof}

\section{Additive polynomials and algebraic duals}\label{sec:skew}


The relations of a gate system are solved in this section by additive operators. A solution in the
division ring of fractions of the operators $t\mapsto\sum_ia_it^{p^i}$ gives left rows for the
configuration of \cref{lem:gates}; evaluating the rows at independent transcendentals realises its
matroid algebraically, and an anti-isomorphism of the division ring realises the dual in the same way.
Bollen, Cartwright and Draisma show that the matroid of a closed connected subgroup of $G^n$, for a
connected one-dimensional algebraic group $G$ over an algebraically closed field, is linear over the
fraction division ring of $\operatorname{End}G$, and that this class of matroids is closed under
duality; in the additive case in characteristic $p$ their proof uses an anti-automorphism of that
division ring fixing the scalars and sending Frobenius to its inverse
\cite[Theorems~1.1--1.2 and p.~9]{BollenCartwrightDraisma2022}.

For $p$, $k$ and $\Omega$ as in \cref{lem:ore} below write $\Phi(t)=t^p$, and for $a\in k$ let $a\Phi^i$ be the map $t\mapsto at^{p^i}$
of $\Omega$ to itself. For $Q=\sum_{i\le N}a_iX^i\in k[X]$ put $P_Q=\sum_{i\le N}a_iX^{p^i}\in k[X]$; its
coefficient at $X^{p^i}$ is $a_i$, so $P_Q\ne0$, and $P_Q-c\ne0$ for every constant $c$, when $Q\ne0$. For a
ring $D$, $D^{\mathrm{op}}$ is the opposite ring, with elements $a^{\mathrm{op}}$ ($a\in D$) and
$a^{\mathrm{op}}b^{\mathrm{op}}=(ba)^{\mathrm{op}}$.

\begin{lemma}\label{lem:ore}
Let $p$ be a prime, $k$ a field with $\chr k=p$ and $\Omega$ an infinite field with a $k$-algebra
structure.
\begin{enumerate}[label=(\alph*)]
\item The maps $t\mapsto P_Q(t)$ $(Q\in k[X])$ of $\Omega$ to itself form a subring $R$ of the ring of
additive maps $\Omega\to\Omega$, with pointwise addition and composition as product. The map
$Q\mapsto P_Q(\cdot)$ is injective, the fibres of every nonzero element of $R$ are finite, and
$(a\Phi^i)(b\Phi^j)=ab^{p^i}\Phi^{i+j}$ for $a,b\in k$ and $i,j\in\N$.
\item $R$ has no zero divisors, and for $r,s\in R$ with $s\ne0$ there are $u,w\in R$ with $u\ne0$ and
$ur=ws$. Hence $R$ has a division ring of left fractions $\Dr$; $R\to\Dr$ is injective and every element
of $\Dr$ is $s^{-1}r$ with $r,s\in R$, $s\ne0$.
\item There is a ring isomorphism $\iota\colon\Dr\to\Dr^{\mathrm{op}}$ with
$\iota(a\Phi^i)=(\Phi^{-i}a)^{\mathrm{op}}$ for all $a\in k$ and $i\in\N$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) As $\chr\Omega=p$, each $P_Q(\cdot)$ is additive; for $Q\ne0$ the polynomial $P_Q$ has finitely
many roots, so $P_Q(\cdot)\ne0$ on the infinite field $\Omega$ and its fibres are translates of the
set of roots. The product formula is $a(bt^{p^j})^{p^i}=ab^{p^i}t^{p^{i+j}}$, and by additivity
composites of elements of $R$ lie in $R$.

(b) If $rs=0$ with $s\ne0$, the infinite image of $s$ consists of roots of $P_r$, so $r=0$. Let
$s\ne0$. If $r=0$, take $u=1$, $w=0$. Otherwise let $n,m$ be the degrees of $r,s$ in $\Phi$. The
$k$-linear map $(u,w)\mapsto ur-ws$ from pairs of degrees at most $m$ and $n$, a space of dimension
$m+n+2$, to the elements of degree at most $m+n$, of dimension $m+n+1$, has a nonzero kernel element,
and $u\ne0$ there since $u=0$ gives $ws=0$ and $w=0$. Ore's construction, as in Mathlib's Ore
localisation, gives $\Dr$.

(c) Put $\iota(\sum_ia_i\Phi^i)=(\sum_i\Phi^{-i}a_i)^{\mathrm{op}}$ on $R$. In $\Dr$,
$b\Phi^{-i}=\Phi^{-i}b^{p^i}$ by (a), so $\Phi^{-j}b\,\Phi^{-i}a=\Phi^{-i-j}ab^{p^i}$ and $\iota$ is a
ring homomorphism $R\to\Dr^{\mathrm{op}}$. If $a_N\ne0$ is the leading coefficient of $r$, then
$\Phi^N\sum_i\Phi^{-i}a_i\in R$ has constant coefficient $a_N$, so $\iota(r)$ is a unit. Hence
$\iota$ extends to $\Dr$; it is injective as $\Dr$ is a division ring, and onto as its image is a
division subring containing $a^{\mathrm{op}}$ ($a\in k$) and $\Phi^{\mathrm{op}}=\iota(\Phi^{-1})$, which generate
$\Dr^{\mathrm{op}}$ as a division ring.
\end{proof}

Elements of $\Dr^d$ are rows, and linear independence over $\Dr$ refers to left multiplication; over
$\Dr^{\mathrm{op}}$ it refers to left multiplication in $\Dr^{\mathrm{op}}$, that is, to right
multiplication in $\Dr$. For $t\in\Omega^d$ and $w\in R^d$ the \emph{value} of $w$ at $t$ is
$w(t)=\sum_{j<d}w_j(t_j)\in\Omega$; it is additive in $w$, and $(hw)(t)=h(w(t))$ for $h\in R$.

Let $\Gamma$ be a gate system with label set $\Lambda$ and unit $\mathbf u$, as in \cref{lem:gates}, and
$K$ a field. A \emph{monomial solution} of $\Gamma$ over $K$ with exponent $p\in\N$ is a pair of maps
$n\colon\Lambda\to\N$ and $c\colon\Lambda\to K\setminus\{0\}$ such that $x\mapsto(n_x,c_x)$ is injective,
$(n_{\mathbf u},c_{\mathbf u})=(0,1)$, $n_x=n_y=n_z$ and $c_z=c_x+c_y$ for every addition $x+y=z$, and
$n_z=n_x+n_y$ and $c_z=c_xc_y^{p^{n_x}}$ for every product $xy=z$.

\begin{proposition}\label{prop:skew-rows}
Let $p$ be a prime and $k$ a field with $\chr k=p$.
\begin{enumerate}[label=(\alph*)]
\item Let $\Omega$ be an infinite field with a $k$-algebra structure such that for every $m\in\N$ some
$m$ elements of $\Omega$ are algebraically independent over $k$, and let $\Dr$ be as in \cref{lem:ore}.
Let $E$ be finite, $M$ a matroid on $E$ with full ground, $d\in\N$ and $v\colon E\to\Dr^d$ such that
for every $I\subseteq E$, $I$ is independent in $M$ if and only if $(v_e)_{e\in I}$ is linearly
independent over $\Dr$. Then $M$ and $\dual M$ are algebraic over $k$, and
$p\in\Ach M\cap\Ach{\dual M}\cap\Fch M$.
\item Let $\Gamma$ be a gate system with a monomial
solution $(n,c)$ over $k$ with exponent $p$. If no factor of a product of $\Gamma$ is $\mathbf u$, then
$\Gamma$ is admissible.
\item Let $\Gamma$ be as in (b), with finitely many labels, additions and products, and admissible, $\beta\colon E_\Gamma\to\nset m$ a bijection for some
$m\in\N$, and $M$ the image under $\beta$ of the matroid $M_\Gamma$ of \cref{lem:gates}. Then
$p\in\Ach M\cap\Ach{\dual M}\cap\Fch M$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $t\in\Omega^d$ be algebraically independent over $k$ and $w^{(i)}\in R^d$ for $i$ in a
finite set. If $\sum_ih_iw^{(i)}=0$ with $h_i=P_{Q_i}(\cdot)\in R$ and some $h_{i_0}\ne0$, the
polynomial $\sum_iP_{Q_i}(X_i)$, nonzero as $X_i\mapsto0$ for $i\ne i_0$ turns it into
$P_{Q_{i_0}}(X_{i_0})$, vanishes at the values $w^{(i)}(t)$. If the $w^{(i)}$ are linearly
independent over $\Dr$, extend them by standard rows $e_j$ to a basis $b$ of $\Dr^d$; by
\cref{lem:ore}(b), for each $j$ some $s=P_S(\cdot)\ne0$ in $R$ has $se_j=\sum_{x\in b}c_xx$ with
$c_x\in R$, so $P_S(t_j)$ lies in the $k$-algebra generated by $Y=\{x(t):x\in b\}$, and as
$P_S-c\ne0$ for constants $c$, $t_j$ is algebraic over $k(Y)$. So the transcendence degree of $k(Y)$
over $k$ is at least $d\ge\card b\ge\card Y$, and the values $x(t)$, $x\in b$, are distinct and
algebraically independent.
Multiplying rows over $\Dr$ on the left by nonzero elements of $R$ (\cref{lem:ore}(b)) gives rows
$r_e$ over $R$ with the same independent sets, and a relation over $\Dr$ among them becomes one with coefficients in $R$ after a further left multiplication (\cref{lem:ore}(b)); hence a matroid represented by rows over $\Dr$ is
algebraic over $k$, through the values $r_e(t)$. This applies to $M$.

For $\dual M$ let $\kappa_1,\dots,\kappa_m$ be a basis of the left space of
$\lambda\in\Dr^E$ with $\sum_e\lambda_ev_e=0$, and
$w_e=(\kappa_1(e)^{\mathrm{op}},\dots,\kappa_m(e)^{\mathrm{op}})\in(\Dr^{\mathrm{op}})^m$. Let $I\subseteq
E$ and $S_I$ the span of the $v_e$, $e\notin I$. A relation $\sum_{e\in I}g_e^{\mathrm{op}}w_e=0$ says
$\sum_e\lambda_eG_e=0$ for every such $\lambda$, where $G$ extends $g$ by $0$. If $S_I$ contains
$v_{e_0}$ for every $e_0\in I$, say $v_{e_0}=\sum_{e\notin I}c_ev_e$, then $\lambda=\delta_{e_0}-c$, with
$\delta_{e_0}$ the unit vector at $e_0$, gives $g_{e_0}=0$; otherwise a
left linear form $f$ vanishing on $S_I$ with $f(v_{e_0})=1$ for some $e_0\in I$ gives the nonzero
relation $g_e=f(v_e)$. As $M$ has full ground, $(w_e)_{e\in I}$ is therefore independent if and only
if $E\setminus I$ contains a basis of $M$, that is, if and only if $I$ is independent in $\dual M$.
Applying $\iota^{-1}$ of \cref{lem:ore}(c) entrywise gives rows over $\Dr$, and $\dual M$ is algebraic
over $k$. As $\chr k=p$, $p\in\Ach M\cap\Ach{\dual M}$, and $p\in\Fch M$ by \cref{prop:twisted}.

(b) If $x+y=z$ is an addition with $x=z$, then $c_y=0$; likewise for $y=z$. If a product $xy=z$ has
$x=z$, then $n_y=0$ and $c_y^{p^{n_z}}=1$, so $c_y=1$ and $y=\mathbf u$ by injectivity of $(n,c)$; if
$y=z$, then $n_x=0$, $c_x=1$ and $x=\mathbf u$.

(c) Take $\Omega=k(T_0,T_1,\dots)$, which satisfies the hypotheses of (a), and $v_x=c_x\Phi^{n_x}\in\Dr$. By \cref{lem:ore}(a),
$v_xv_y=c_xc_y^{p^{n_x}}\Phi^{n_x+n_y}$, $c\Phi^n+c'\Phi^n=(c+c')\Phi^n$, and $c\Phi^n=c'\Phi^{n'}$
with $c\ne0$ only if $(n,c)=(n',c')$; so $v$ is a gate solution of $\Gamma$ in the infinite division
ring $\Dr$. \Cref{lem:gates}(ii) gives rows of length three over $\Dr$ representing $M_\Gamma$, which
has full ground; composed with $\beta^{-1}$ they represent $M$, and (a) applies.
\end{proof}

\section{Encoding a difference system}\label{sec:encoding}

This section turns a finite list of difference equations into one gate system
(\cref{lem:gates}): solutions of the list lift to it, and they come back from its solutions of
\eqref{eq:homogeneous} in which every scalar label has weight zero.
Kühne, Pendavingh and Yashfe \cite[Theorem~3.5]{KuhnePendavinghYashfe2023} attach to an atomic
system of equations a family of von Staudt matroids and prove that the system has a solution in a
division ring $D$ if and only if some member of the family is representable over $D$. Here one
configuration, independent of the tested prime, has to control all flocks and all linear
representations at once.

In this section we use the same definitions of gate data and their equations for arbitrary indexing
sets. Whenever the associated matroid is formed, all indexing sets are finite.
A \emph{split system} $S$ consists of a gate system with label set $\Lambda$, unit $\mathbf u$,
additions $x+y=z$ and ordered products $xy=z$, a set $J$ of \emph{operator symbols} and a set
$\mathcal T$ of \emph{tests}; a test $t$ has an operator $j(t)\in J$ and three \emph{operands}
in $\Lambda$, the argument $a_t$, the value $b_t$ and the complement $d_t$. Let $K$ be a field and
$\tau=(\tau_j)_{j\in J}$ automorphisms of $K$. A map $c\colon\Lambda\to K$ is a \emph{solution} of
$S$ for $\tau$ if $c(\mathbf u)=1$, $c(z)=c(x)+c(y)$ for every addition, $c(z)=c(x)c(y)$ for
every product and
\begin{equation}\label{eq:split}
\tau_{j(t)}\bigl(c(a_t)\bigr)=c(b_t)+c(d_t)\qquad(t\in\mathcal T).
\end{equation}
It is an \emph{injective solution} if moreover $c$ is injective and nowhere zero and
$\tau_{j(t)}(c(a_t))\notin\{c(b_s),c(d_s)\}$ for all tests $s,t$ with $j(s)=j(t)$. The system
$S$ is \emph{admissible} if no factor of a product and no operand of a test is $\mathbf u$ and
the pairs $(j(t),a_t)$, $(j(t),b_t)$, $(j(t),d_t)$ are pairwise distinct as $t$ ranges over
$\mathcal T$ and the operand over its three positions. A \emph{signed list} is a finite list
$\ell$ of pairs $(\varepsilon,\lambda)$ with $\varepsilon\in\{1,-1\}$ and $\lambda\in\Lambda$;
for $c\colon\Lambda\to K$ we put $c(\ell)=\sum_{(\varepsilon,\lambda)\in\ell}\varepsilon
c(\lambda)$.

\begin{lemma}\label{lem:signed}
Let $S$ be a split system with label set $\Lambda$, let $n\ge1$ and let
$\ell=((\varepsilon_i,\lambda_i))_{i\in\nset n}$ be a signed list. Let $S_\ell$ be the split system
on $\Lambda\sqcup\{P_i,I_i,H_i,T_i:i\in\nset n\}$ with the products, operators and tests of $S$,
and with the additions of $S$ together with the following ones for $i\in\nset n$, where
$I_n$ stands for $T_0$ and $T_n$ for $I_0$:
\[
H_i=I_i+\lambda_i\ \text{if }\varepsilon_i=1,\qquad I_i=H_i+\lambda_i\ \text{if }\varepsilon_i=-1,
\qquad I_{i+1}=H_i+P_i,\qquad T_i=T_{i+1}+P_i .
\]
\begin{enumerate}[label=(\alph*)]
\item If $S$ is admissible, so is $S_\ell$.
\item For every field $K$, all automorphisms $\tau$ of $K$ indexed by the operator symbols and
every solution $c$ of $S_\ell$ for $\tau$, the restriction $c|_\Lambda$ is a solution of $S$ for
$\tau$ and $c(\ell)=0$.
\item Let $\Lambda$ be finite, $K$ an infinite field, $\tau$ automorphisms of $K$ indexed by the
operator symbols and $c$ an injective solution of $S$ for $\tau$ with $c(\ell)=0$. Then $c$ extends
to an injective solution of $S_\ell$ for $\tau$.
\end{enumerate}
\end{lemma}

\begin{proof}
The extension changes no product, test or operand map, and preserves the unit and the injections of
old labels. Hence it preserves admissibility, which is (a). For (b) put
$f_i=c(I_i)+c(T_i)$ for $0\le i\le n$, read with the conventions, so that $f_n=c(T_0)+c(I_0)=f_0$.
The first new addition says $c(H_i)-c(I_i)=\varepsilon_ic(\lambda_i)$ for either sign, and the
other two give
\[
f_{i+1}-f_i=\bigl(c(H_i)+c(P_i)\bigr)+c(T_{i+1})-c(I_i)-\bigl(c(T_{i+1})+c(P_i)\bigr)
=\varepsilon_ic(\lambda_i).
\]
Summing over $i\in\nset n$ gives $c(\ell)=f_n-f_0=0$, and the old gates and tests are unchanged.

For (c) let $x_i=\varepsilon_ic(\lambda_i)\ne0$, choose parameters $y_\ast,y_0,\dots,y_{n-1}$ in
$K$ and give a new label $\mu$ the value $\sum_{j\in\operatorname{supp}\mu}y_j+o_\mu$ from the
table
\[
\begin{array}{c|cccc}
\mu & P_i & I_i & H_i & T_i\\\hline
\operatorname{supp}\mu & \{i\} & \{\ast\}\cup\{j:j<i\} & \{\ast\}\cup\{j:j<i\} &
\{\ast\}\cup\{j:i\le j<n\}\\
o_\mu & 0 & \sum_{j<i}x_j & \sum_{j\le i}x_j & 0
\end{array}
\]
All new additions hold, the one with $I_n=T_0$ because $\sum_jx_j=c(\ell)=0$. Distinct new labels
differ in support or offset: only $P_i$ lacks $\ast$, among the others only $T_{i'}$ contains
$n-1$, and $o_{H_i}-o_{I_i}=x_i\ne0$. Let $D$ consist of $0$, the values of $c$ and the offsets.
Choosing the parameters one at a time in the infinite field $K$, we ensure that
$\sum_{j\in U}y_j+a=\sum_{j\in U'}y_j+b$ with $a,b\in D$ forces $U=U'$ and $a=b$: if the newest
parameter occurs on one side only, the equation excludes finitely many values for it, and
otherwise it cancels. Hence the new values are distinct, nonzero and not old values (take
$U'=\varnothing$), and the tests are unchanged.
\end{proof}

In the proof of \cref{prop:simultaneous} the lemma is applied to the lists of a finite family one after the
other.

The separation into two lists of summands, with separate left and right roles in every ordered
product, follows the construction of Ganz \cite[\S\S4.1 and 5.1]{Ganz2026}. In \cref{lem:triples}
every term receives a first and a second triple of labels, each summing to its value: a product of
two terms is the sum of the nine products of an entry of the first triple of the left factor with an
entry of the second triple of the right factor, and the image of an entry of a first triple under an
operator is split by a test into two summands.

Fix $m,k\in\N$, a finite list $E$ of difference polynomials in $m$ variables and $k$ symbols, a
finite set $\mathcal I$ and a map $\iota$ from difference polynomials to $\mathcal I$. The
\emph{subterms} of a difference polynomial are the polynomial itself and, recursively, the subterms
of its arguments. For $i\in\mathcal I$ and $h\in\{0,1,2\}$ take symbols $A^{(e)}_{ih}$
($e\in\{\ast\}\cup\nset k$) and $B_{ih}$; the $A^{(\ast)}_{ih}$ and the $B_{ih}$ are the entries of the
\emph{first} and the \emph{second triple} of $i$. The \emph{array} is the set of
pairs $(\alpha,\beta)$ with $\alpha\in\{1\}\cup\{A^{(e)}_{ih}:e\in\{\ast\}\cup\nset k\}$ and
$\beta\in\{1\}\cup\{B_{ih}\}$. We write $A_{ih}$ for $(A^{(\ast)}_{ih},1)$, $B_{ih}$ for
$(1,B_{ih})$, $A_{ih}B_{i'h'}$ for $(A^{(\ast)}_{ih},B_{i'h'})$ and call $A^{(j)}_{ih}=
(A^{(j)}_{ih},1)$ the \emph{image slot} of $A_{ih}$ under $s_j$; the image slots and the pairs
$(A^{(j)}_{ih},B_{i'h'})$ are labels that enter no gate. The split system $\Sigma_{\mathcal I}$ has as labels the array and
two labels $Z_t,Z'_t$ for every $t=(i,h,j)\in\mathcal I\times\{0,1,2\}\times\nset k$, unit
$(1,1)$, no additions, the products $A_{ih}B_{i'h'}=A_{ih}\cdot B_{i'h'}$ for all $(i,h)$ and
$(i',h')$, operator symbols $\nset k$, and for every $t=(i,h,j)$ the test with operator $j$,
argument $A_{ih}$, value $Z_t$ and complement $Z'_t$, that is \eqref{eq:split} in the form
$\tau_j(c(A_{ih}))=c(Z_t)+c(Z'_t)$.

Let $L_i$ and $R_i$ be the signed lists $(A_{i0},A_{i1},A_{i2})$ and $(B_{i0},B_{i1},B_{i2})$ with
all signs $1$, let $-\ell$ denote $\ell$ with all signs reversed and let $\ell\ell'$ denote
concatenation. To a term $g$ we assign the \emph{right side} $\rho(g)$, a signed list with all signs
$1$ unless shown:
{\renewcommand{\arraystretch}{1.3}
\[
\begin{array}{l|l}
g & \rho(g)\\\hline
X_r & L_{\iota(X_r)}\\
z\in\Z & \card z\text{ copies of }(\operatorname{sgn}z,\mathbf u)\\
g_1+g_2 & L_{\iota(g_1)}L_{\iota(g_2)}\\
-g_1 & -L_{\iota(g_1)}\\
g_1g_2 & \text{the nine products }A_{\iota(g_1)h}B_{\iota(g_2)h'}\ (h,h'\in\{0,1,2\})\\
s_j(g_1) & \text{the three image slots }A^{(j)}_{\iota(g_1)h}\ (h\in\{0,1,2\})
\end{array}
\]}
The list of \emph{relations} $\mathcal R(\iota,E)$ consists of $L_i(-R_i)$ for every
$i\in\mathcal I$, of $L_{\iota(g)}(-\rho(g))$ for every subterm $g$ of a member of $E$, and of
$L_{\iota(f)}$ for every $f$ in $E$, in each of which every entry $(\varepsilon,A^{(j)}_{ih})$ is
replaced by the two entries $(\varepsilon,Z_t)$ and $(\varepsilon,Z'_t)$ with $t=(i,h,j)$. 

\begin{lemma}\label{lem:triples}
In this setting the following hold.
\begin{enumerate}[label=(\alph*)]
\item $\Sigma_{\mathcal I}$ is admissible.
\item Let $K$ be a field, $\tau\in\Aut(K)^k$ and $c$ a solution of $\Sigma_{\mathcal I}$ for $\tau$
with $c(r)=0$ for every relation $r$ in $\mathcal R(\iota,E)$. Then there is $x\in K^m$ with
$f^\tau(x)=0$ for every $f$ in $E$.
\item Let $K$ be an infinite field of prime characteristic $p$, let $\tau\in\Aut(K)^k$ and let
$x\in K^m$ satisfy $f^\tau(x)=0$ for every $f$ in $E$. Suppose there is a map $u$ from
$\mathcal I$ to difference polynomials with $u(\iota(g))=g$ for every subterm $g$ of a member of
$E$. Then $\Sigma_{\mathcal I}$ has an injective solution $c$ for $\tau$ with $c(r)=0$ for every
relation $r$ in $\mathcal R(\iota,E)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Factors are first or second triple entries and operands are $A_{ih}$, $Z_t$ and $Z'_t$, none of
them the unit; the pair $(j,A_{ih})$ determines $t=(i,h,j)$, and $Z_t,Z'_t$ are distinct for
distinct $t$.

(b) Define $\hat c$ on the array by $\hat c(A^{(j)}_{ih})=c(Z_t)+c(Z'_t)$ for $t=(i,h,j)$ and
$\hat c=c$ elsewhere. Every relation in $\mathcal R(\iota,E)$ takes under $c$ the value that the
relation before the replacement takes under $\hat c$, the test gives
$\hat c(A^{(j)}_{ih})=\tau_j(\hat c(A_{ih}))$, and the products give
$\hat c(A_{ih}B_{i'h'})=\hat c(A_{ih})\hat c(B_{i'h'})$. Write $\hat L_i$ and $\hat R_i$ for the
values of $L_i$ and $R_i$ under $\hat c$; the first relations give $\hat L_i=\hat R_i$. Put
$x_r=\hat L_{\iota(X_r)}$. By induction over the subterms $g$ of a member of $E$, every subterm of
$g$ being one, $\hat L_{\iota(g)}=g^\tau(x)$: for a product $g=g_1g_2$ the nine products sum to
$\hat L_{\iota(g_1)}\hat R_{\iota(g_2)}=\hat L_{\iota(g_1)}\hat L_{\iota(g_2)}$, for $g=s_j(g_1)$ the
three slots sum to $\tau_j(\hat L_{\iota(g_1)})$ by additivity of $\tau_j$, and the other cases are
immediate, constants using $c(\mathbf u)=1$. The last relations give $f^\tau(x)=\hat L_{\iota(f)}=0$.
Nothing here uses that $\iota$ or $c$ is injective; distinct terms may share an index and distinct
labels a value.

(c) Put $y_i=u(i)^\tau(x)$. First we fill the array. Fix distinct positive integers $n_j$
($j\in\nset k$), used only to give the image slots separate values, take indeterminates
$\xi_{i0},\xi_{i1},\eta_{i0},\eta_{i1}$, the entries $a_{i0}=\xi_{i0}$, $a_{i1}=\xi_{i1}$,
$a_{i2}=y_i-\xi_{i0}-\xi_{i1}$ and likewise $b_{ih}$ in the $\eta$, and assign to $(\alpha,\beta)$ the
polynomial $\hat\alpha\hat\beta$ with $\hat1=1$, $\widehat{A^{(\ast)}_{ih}}=a_{ih}$,
$\widehat{A^{(j)}_{ih}}=a_{ih}^{p^{n_j}}$ and $\widehat{B_{ih}}=b_{ih}$. With three entries per
triple, any two entries, in one triple or in two, take arbitrary values under some substitution,
which a pair $\xi,y_i-\xi$ would not allow. Hence the polynomials are nonzero and distinct: if
$\hat\alpha\hat\beta=\hat\alpha'\hat\beta'$, a substitution making $\hat\beta=\hat\beta'=1$ gives
$\hat\alpha=\hat\alpha'$; the values $0$ and $1$ on the entries involved separate $1$ from a power
of an entry and powers of different entries; and $z^e=z^{e'}$ for all $z$ in the infinite $K$
forces $e=e'$ among the exponents $1,p^{n_j}$, which are distinct as $p>1$. So $\alpha=\alpha'$,
and $\beta=\beta'$ likewise. As $K$ is infinite, the product of these polynomials and of their
pairwise differences is nonzero at some point, and the values there form an injective nowhere
zero map $v$ on the array with $v(\mathbf u)=1$, $v(A_{ih}B_{i'h'})=v(A_{ih})v(B_{i'h'})$ and
sums $y_i$ on both triples of $i$. With one triple instead of two, the product labels
$A_{ia}A_{ib}$ and $A_{ib}A_{ia}$ would share their value.

In the second step we split the images. For $t=(i,h,j)$ the actual image $y_t=\tau_j(v(A_{ih}))$
is nonzero. Assign to $Z_t$ an indeterminate $\zeta_t$ and to $Z'_t$ the polynomial $y_t-\zeta_t$. These
polynomials are pairwise distinct and not constant; $\zeta_t\ne y_t-\zeta_t$ because $y_t\ne0$, which
also covers characteristic two. Specialising as before so that the values avoid $0$, the values of
$v$ and every $y_s$, we obtain an injective nowhere zero extension $c$ of $v$ with
$\tau_j(c(A_{ih}))=c(Z_t)+c(Z'_t)$ and $y_s\notin\{c(Z_t),c(Z'_t)\}$ for all $s,t$, so $c$ is an
injective solution of $\Sigma_{\mathcal I}$ for $\tau$. Each image enters through two summands
because the actual image is forced by the arbitrary $\tau_j$: $\tau_j$ may be the identity, two
symbols may act alike, and an image may equal another value, so a label carrying it could break
injectivity. The summands are free and separated from everything, and the image stays distinct from
every summand, as \cref{lem:operators}(c) requires; the image slots keep their inert values.

Finally, with $\hat c$ as in (b), $\hat c(A^{(j)}_{ih})=y_t=\tau_j(\hat c(A_{ih}))$ and
$\hat L_i=\hat R_i=y_i$. For a subterm $g$ of a member of $E$ we have $\hat L_{\iota(g)}=
u(\iota(g))^\tau(x)=g^\tau(x)$, and the evaluation of $\rho(g)$ is $g^\tau(x)$ by the
computation in (b). So every relation vanishes under $c$, the last ones because
$f^\tau(x)=0$.
\end{proof}

Let $S$ be a split system with label set $\Lambda$, operator symbols $J$ and tests $\mathcal T$.
The gate system $S^\circ$ has the labels $\Lambda\sqcup\{J_j:j\in J\}\sqcup\{U_t,V_t,W_t:
t\in\mathcal T\}$, the unit, additions and products of $S$, and for every test $t$ with $j=j(t)$
three products and one addition
\[
U_t=J_j\,a_t,\qquad V_t=b_t\,J_j,\qquad W_t=d_t\,J_j,\qquad U_t=V_t+W_t .
\]
One label $J_j$ serves all tests with operator $j$. In \eqref{eq:homogeneous} the weight of the
first factor acts on the coefficient of the second, so $J_j$ stands on the left in $U_t$, where
$\sigma^{w(J_j)}$ acts on the coefficient of $a_t$, and on the right in $V_t$ and $W_t$, where
the first factor has weight zero once the weights on $\Lambda$ vanish.

\begin{lemma}\label{lem:operators}
Let $S$ be a split system with label set $\Lambda$, unit $\mathbf u$, operator symbols $J$ and
tests $\mathcal T$.
\begin{enumerate}[label=(\alph*)]
\item If $S$ is admissible, no factor of a product of $S^\circ$ is $\mathbf u$.
\item Let $K$ be a field, $\sigma$ an automorphism of $K$ and $w$, $c$ maps on the labels of
$S^\circ$ that satisfy \eqref{eq:homogeneous} for $S^\circ$. If $w(x)=0$
for every $x\in\Lambda\setminus\{\mathbf u\}$, then $c|_\Lambda$ is a solution of $S$ for
$(\sigma^{w(J_j)})_{j\in J}$.
\item Let $S$ be admissible, $K$ a field, $\tau=(\tau_j)_{j\in J}$ automorphisms of $K$ and $c$ an
injective solution of $S$ for $\tau$. Let $p\in\N$ and let $n\colon J\to\N$ be injective with
positive values such that $\tau_j(z)=z^{p^{n_j}}$ for all $j\in J$ and $z\in K$. Give the labels
of $S^\circ$ the degrees $\delta$ and coefficients $\gamma$
\[
\begin{array}{c|ccccc}
 & x\in\Lambda & J_j & U_t & V_t & W_t\\\hline
\delta & 0 & n_j & n_{j(t)} & n_{j(t)} & n_{j(t)}\\
\gamma & c(x) & 1 & \tau_{j(t)}(c(a_t)) & c(b_t) & c(d_t)
\end{array}
\]
Then distinct labels have
distinct pairs, every coefficient is nonzero, $(\delta_{\mathbf u},\gamma_{\mathbf u})=(0,1)$, every
addition $x+y=z$ has $\delta_x=\delta_y=\delta_z$ and $\gamma_z=\gamma_x+\gamma_y$, and every product
$xy=z$ has $\delta_z=\delta_x+\delta_y$ and $\gamma_z=\gamma_x\gamma_y^{p^{\delta_x}}$. These are
the conditions on degrees and coefficients of a monomial solution (\cref{sec:skew}), for the gate
system $S^\circ$.
\item Let $\Lambda$, $J$ and $\mathcal T$ be finite, $K$ an infinite field, $S$ admissible and $c$
an injective solution of $S$ for the identities of $K$. Then there is an injective nowhere zero
map $v$ from the labels of $S^\circ$ to $K$ with $v(\mathbf u)=1$, $v(z)=v(x)+v(y)$ for every
addition and $v(z)=v(x)v(y)$ for every product of $S^\circ$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The new factors are $J_j$, which is not a label of $S$, and operands of tests, which are not
$\mathbf u$ by admissibility; the old factors are not $\mathbf u$ either.

(b) The weight of $\mathbf u$ is $0$ by \eqref{eq:homogeneous}, so $w$ vanishes on $\Lambda$. The
old gates then have weights $0$ and give $c(z)=c(x)+c(y)$ and
$c(z)=c(x)\sigma^0(c(y))=c(x)c(y)$, and $c(\mathbf u)=1$. For a test $t$ with $j=j(t)$ the three
products have weight $w(J_j)$, so the addition $U_t=V_t+W_t$ is at equal weights and
\[
c(J_j)\,\sigma^{w(J_j)}\bigl(c(a_t)\bigr)=c(U_t)=c(V_t)+c(W_t)=\bigl(c(b_t)+c(d_t)\bigr)c(J_j).
\]
Cancelling $c(J_j)\ne0$ gives \eqref{eq:split} for $\tau_j=\sigma^{w(J_j)}$.

(c) The gate conditions are direct: $U_t$ has degree $n_j$ and coefficient
$1\cdot c(a_t)^{p^{n_j}}=\tau_j(c(a_t))$, $V_t$ and $W_t$ have degree $n_j$ and coefficients
$c(b_t)\cdot1$ and $c(d_t)\cdot1$, the new addition is \eqref{eq:split}, and old gates have degree
$0$. As $n$ is injective with positive values, the degree tells whether a label lies in $\Lambda$
and otherwise its operator $j$. In degree $0$ the coefficients are values of the injective $c$. In
degree $n_j$ they are $1$, the images $\tau_j(c(a_t))$ and the summands $c(b_t),c(d_t)$ for
$j(t)=j$. None of the latter is $1=\tau_j(1)$, since operands are not $\mathbf u$; images are
distinct by injectivity of $\tau_j$ and admissibility; an image differs from every summand by the
definition of an injective solution; summands are distinct by injectivity of $c$ and admissibility.

(d) Use the coefficients of (c) for the identities, so that $U_t$ has coefficient $c(a_t)$, and
replace the degree $n_j$ by an indeterminate $Y_j$: a label in $\Lambda$ receives the constant
$c(x)$, $J_j$ receives $Y_j$, and $U_t,V_t,W_t$ receive $c(a_t)Y_j$, $c(b_t)Y_j$, $c(d_t)Y_j$ with
$j=j(t)$. These monomials are nonzero, and distinct labels receive distinct monomials, by the
argument of (c), which used only injectivity of $\tau_j$ and not the form of $\tau_j$. Since $K$ is
infinite, the finitely many monomials and their pairwise differences are nonzero at some point
$(Y_j)$, which gives an injective nowhere zero $v$ with $v(\mathbf u)=1$. The products hold by
commutativity, and $v(U_t)=c(a_t)Y_j=(c(b_t)+c(d_t))Y_j=v(V_t)+v(W_t)$ by \eqref{eq:split} for the
identity.
\end{proof}

Thus one gate system $S^\circ$ carries both lifts: degrees and coefficients for Frobenius powers
with distinct positive exponents, input to \cref{prop:skew-rows}(c), and field values for identity
operators, input to \cref{lem:gates}; part (b) returns from \eqref{eq:homogeneous} to $S$.
The proof of \cref{prop:simultaneous} combines \cref{lem:triples}, \cref{lem:signed} and \cref{lem:operators}.

\section{Prescribing the linear characteristic set}\label{sec:prescription}


This section turns a finite list of difference equations into one matroid. The configuration is
built from the list alone, before any prime is chosen; a prime enters only through the fields over
which the configuration is tested. Two devices are added to the encoding of \cref{sec:encoding}:
products that force the weight of every scalar label to vanish (\cref{lem:exponent}), and one
translation equation that separates the linear characteristic set from the other three
(\cref{prop:simultaneous}).

Throughout, $\Gamma$ is a gate system as in \cref{lem:gates}, with label set $\Lambda$ and unit
$\mathbf u$; admissibility and gate solutions are those defined there, and a gate solution over a
field $K$ is one in $K$. Monomial solutions are those defined before \cref{prop:skew-rows}, and the
system \eqref{eq:homogeneous} for $\Gamma$, a field $K$ and $\sigma\in\Aut(K)$ is that of
\cref{prop:homogeneous}.

For each member $r_\rho$ of a family of labels the power extension below adds two chains of
products, one multiplying by $u_\rho=t_\rho r_\rho$ and one by $t_\rho$, whose ends give one label
$Z_\rho$ in both orders. The weight equations of the two products with output $Z_\rho$, together with
those along the chains, give $h\,w(r_\rho)=0$, so the
weight of $r_\rho$ vanishes when $h>0$; the coefficient equation of these products is used in
constructing the lifts.

Let $R$ be a finite set, $r\colon R\to\Lambda$ and $h\in\N$. The \emph{power extension}
$\Gamma^h_r$ has the label set $\Lambda$ together with fresh labels $t_\rho$, $u_\rho$, $A_{\rho,i}$,
$B_{\rho,i}$ $(0\le i\le h)$ and $Z_\rho$ for each $\rho\in R$, the unit and the additions of $\Gamma$, the
products of $\Gamma$ and, for each $\rho\in R$, the products
\[
t_\rho\,r_\rho=u_\rho,\qquad A_{\rho,i}\,u_\rho=A_{\rho,i+1},\qquad B_{\rho,i}\,t_\rho=B_{\rho,i+1}\quad(0\le i<h),
\qquad A_{\rho,h}\,B_{\rho,0}=Z_\rho=B_{\rho,h}\,A_{\rho,0}.
\]

\begin{lemma}\label{lem:exponent}
Let $\Gamma$ be a gate system with label set $\Lambda$, $R$ a finite set, $r\colon R\to\Lambda$ and
$h\in\N$.
\begin{enumerate}[label=(\alph*)]
\item If $\Gamma$ is admissible and $r_\rho\ne\mathbf u$ for every $\rho\in R$, then $\Gamma^h_r$ is
admissible.
\item Let $h>0$, $K$ a field, $\sigma\in\Aut(K)$, and let $w$ and $c$ satisfy \eqref{eq:homogeneous}
for $\Gamma^h_r$, $K$ and $\sigma$. Then their restrictions to $\Lambda$ satisfy
\eqref{eq:homogeneous} for $\Gamma$, $K$ and $\sigma$, and $w(r_\rho)=0$ for every $\rho\in R$.
\item Let $l$ be a finite set of primes $p$ for each of which $\Gamma$ has a gate solution over
$\Fbar p$. Then there is an $h'\in\N$ with $h'>0$ such that for every $p\in l$ there are an infinite
field $L$ of characteristic $p$ and a gate solution $v$ of $\Gamma$ over $L$ with $v(x)^{h'}=1$
for every $x\in\Lambda$.
\item Let $r_\rho\ne\mathbf u$ for every $\rho\in R$. If $K$ is an infinite field and $\Gamma$ has a gate
solution $c$ over $K$ with $c(r_\rho)^h=1$ for every $\rho\in R$, then $\Gamma^h_r$ has a gate
solution over $K$.
\item Let $r_\rho\ne\mathbf u$ for every $\rho\in R$. If $p$ is prime, $K$ is an algebraically closed
field of characteristic $p$ and $\Gamma$ has a monomial solution $(n,c)$ over $K$ with $n(r_\rho)=0$
for every $\rho\in R$, then $\Gamma^h_r$ has a monomial solution over $K$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) No new factor is $\mathbf u$, as $r_\rho\ne\mathbf u$ and the other factors are fresh, and every
new output is a fresh label different from both of its factors.

(b) Every equation of \eqref{eq:homogeneous} for $\Gamma$ is one for $\Gamma^h_r$, which gives the
first claim. Fix $\rho$ and write $w$ for the weights of its labels. The weight rule of the products
gives $w(u_\rho)=w(t_\rho)+w(r_\rho)$, $w(A_{\rho,i})=w(A_{\rho,0})+i\,w(u_\rho)$ and
$w(B_{\rho,i})=w(B_{\rho,0})+i\,w(t_\rho)$ for $i\le h$, by induction on $i$. The two products with output
$Z_\rho$ give $w(A_{\rho,h})+w(B_{\rho,0})=w(Z_\rho)=w(B_{\rho,h})+w(A_{\rho,0})$, hence $h\,w(u_\rho)=h\,w(t_\rho)$, that
is $h\,w(r_\rho)=0$, and $w(r_\rho)=0$ as $h>0$.

(c) For each $p\in l$ choose a gate solution $v_p$ over $\Fbar p$. Its finitely many values
generate a finite subfield $F_p$ of $\Fbar p$, and as the values are nonzero,
$v_p(x)^{\card{F_p^\times}}=1$ for every $x\in\Lambda$. Put
$h'=\prod_{p\in l}\card{F_p^\times}$, the empty product being $1$. Then $h'>0$, each
$\card{F_p^\times}$ divides $h'$, so $v_p(x)^{h'}=1$, and $L=\Fbar p$ is infinite of characteristic
$p$.

(d) Put $x_\rho=c(r_\rho)$; then $x_\rho\ne0$, and $x_\rho\ne1$ since $c$ is injective, $c(\mathbf u)=1$ and
$r_\rho\ne\mathbf u$. For parameters $y_{\rho,0},y_{\rho,1},y_{\rho,2}\in K$ extend $c$ by
\[
t_\rho\mapsto y_{\rho,0},\quad u_\rho\mapsto y_{\rho,0}x_\rho,\quad A_{\rho,i}\mapsto y_{\rho,1}(y_{\rho,0}x_\rho)^i,\quad
B_{\rho,i}\mapsto y_{\rho,2}\,y_{\rho,0}^i,\quad Z_\rho\mapsto y_{\rho,1}y_{\rho,2}\,y_{\rho,0}^h.
\]
Every product of the display above holds for all parameters, the first of the two products with
output $Z_\rho$ because $x_\rho^h=1$. As polynomials in the variables $y_{\rho,j}$ the new values are
monomials with nonzero coefficients and exponent vectors $(1,0,0)$, $(1,0,0)$, $(i,1,0)$, $(i,0,1)$
and $(h,1,1)$ in the variables of $\rho$; two of them coincide only if they belong to the same $\rho$ and
are $t_\rho,u_\rho$, whose coefficients $1\ne x_\rho$ differ. So the new values are pairwise distinct
nonzero polynomials, none constant. Since $K$ is infinite, some choice of the parameters avoids the
zeros of the product of these polynomials, of their pairwise differences and of their differences
with the finitely many values of $c$; the extension is then a gate solution of $\Gamma^h_r$.

(e) Put $x_\rho=c(r_\rho)$; again $x_\rho\ne0,1$, by injectivity of $(n,c)$ on pairs, since $n(r_\rho)=0=n(\mathbf u)$
and $c(\mathbf u)=1$. Apply the polynomial separation argument in the proof of (d), which uses only
$x_\rho\ne0,1$. We do not require the two final products of (d) to agree at this stage. As $K$ is
infinite, this gives $y$ for which the values listed in (d) are pairwise distinct, nonzero and
different from every value of $c$; put $t_\rho=y_{\rho,0}$ and
$u_\rho=y_{\rho,0}x_\rho$, now as elements of $K$. Let $b\in\N$ bound the values of $n$, let
$j\colon R\to\N$ be injective with $j\ge b$, and put $\alpha_\rho=3j(\rho)+1$, $\beta_\rho=3j(\rho)+2$. Since
$\alpha_\rho>0$ and $K$ is algebraically closed, there is $z_\rho\ne0$ with
$z_\rho^{p^{\alpha_\rho}-1}=(t_\rho^{p^{\beta_\rho}})^h/(u_\rho^{p^{\alpha_\rho}})^h$, that is
$(u_\rho^{p^{\alpha_\rho}})^h z_\rho^{p^{\alpha_\rho}}=z_\rho(t_\rho^{p^{\beta_\rho}})^h$. Give the new labels the
degrees and coefficients
\[
t_\rho\colon(0,t_\rho),\quad u_\rho\colon(0,u_\rho),\quad A_{\rho,i}\colon\bigl(\alpha_\rho,(u_\rho^{p^{\alpha_\rho}})^i\bigr),\quad
B_{\rho,i}\colon\bigl(\beta_\rho,z_\rho(t_\rho^{p^{\beta_\rho}})^i\bigr),\quad
Z_\rho\colon\bigl(\alpha_\rho+\beta_\rho,z_\rho(t_\rho^{p^{\beta_\rho}})^h\bigr).
\]
The product rule of a monomial solution holds for $t_\rho r_\rho$ as $n(r_\rho)=0$, along both chains
directly, for $B_{\rho,h}A_{\rho,0}$ as $A_{\rho,0}$ has coefficient $1$, and for $A_{\rho,h}B_{\rho,0}$ by
the choice of $z_\rho$. The pairs are distinct: the degrees $\alpha_\rho=3j(\rho)+1$,
$\beta_\rho=3j(\rho)+2$ and $\alpha_\rho+\beta_\rho=6j(\rho)+3$ exceed $b$ and determine $\rho$ and the kind of
label; within a chain, equal coefficients give $u_\rho^i=u_\rho^{i'}$, or $t_\rho^i=t_\rho^{i'}$ after
cancelling $z_\rho$, by injectivity of Frobenius, hence equal values in (d) and $i=i'$; labels of
degree $0$ are separated by the choice of $y$. The unit and the additions are those of $\Gamma$.
\end{proof}

For a family $\tau$ of automorphisms and a difference polynomial $f$ we keep the notation $f^\tau(x)$
of \cref{sec:intro}; $\mathrm{id}$ denotes the family of identity automorphisms. The translation
equation in the proof below lets an arbitrary finite subset of an existential spectrum be the linear
characteristic set, while the other three sets stay the spectrum.

\begin{proposition}\label{prop:simultaneous}
For every existential spectrum $s$ and every finite $l\subseteq s$, $\Rl ls$.
\end{proposition}

\begin{proof}
Let $m,k\in\N$, let $E$ be a finite list of difference polynomials in $m$ variables and $k$
automorphism symbols, and let $l\subseteq s\subseteq\N$, where $l$ is a finite set of primes. We say
that $E$ \emph{realises} $(l,s)$ if the following four conditions hold.
\begin{enumerate}[label=(T\arabic*)]
\item For every $p\in l$ there is $x\in\Fbar p^m$ with $f^{\mathrm{id}}(x)=0$ for every $f\in E$.
\item For every $p\in s$, $p$ is prime and there exist an algebraically closed field $L$ of
characteristic $p$, an injective map $n\colon\nset k\to\N_{>0}$, and $x\in L^m$ satisfying
$f^\tau(x)=0$ for every $f\in E$, where $\tau_j(z)=z^{p^{n_j}}$ for $j\in\nset k$ and $z\in L$.
\item For every field $L$ and every $x\in L^m$ with $f^{\mathrm{id}}(x)=0$ for every $f\in E$, $\chr
L\in l$.
\item For every prime $p$, every finite field $L$ of characteristic $p$, every
$\tau\in\Aut(L)^k$ and every $x\in L^m$ with $f^\tau(x)=0$ for every $f\in E$, $p\in s$.
\end{enumerate}
Conditions (T1) and (T2) will supply the lower inclusions $l\subseteq\Lch M$ and
$s\subseteq\Ach M\cap\Ach{\dual M}\cap\Fch M$, conditions (T3) and (T4) the upper ones.

\emph{Step 1: if $E$ realises $(l,s)$, then $\Rl ls$.} If $s=\varnothing$, then $l=\varnothing$, and
the matroid on $\nset{102}$ of \cref{thm:construction}(b), which is proved in \cref{sec:joint}
independently of this section, is a witness for $\Rl\varnothing\varnothing$. Let $s\ne\varnothing$.
Index the subterms of the members of $E$, together with the constant $0$, by a finite nonempty set,
extend the indexing map to the remaining terms by the index of the constant zero, and let $\Sigma$ be
the split system of \cref{lem:triples}. Drop its empty relations, which every map satisfies, replace
the others by additions as in \cref{lem:signed}, one relation at a time, and replace its split tests
by the operator gates of \cref{lem:operators}. The labels of the resulting split system are the
\emph{scalar labels}; the labels $J_j,U_t,V_t,W_t$ added by \cref{lem:operators} are not scalar. This
gives a gate system $\Gamma$ with label set $\Lambda$ in which no factor of a product is the unit
(\cref{lem:operators}(a)), and in which the scalar labels other than $\mathbf u$ form a nonempty
family $r\colon R\to\Lambda$; these are the marked labels. The four conditions pass to $\Gamma$ as
follows.
\begin{enumerate}[label=(\arabic*)]
\item For $p\in l$, (T1) and the lifting of \cref{lem:triples}, completed by \cref{lem:signed} and
\cref{lem:operators}(d), give a gate solution of $\Gamma$ over $\Fbar p$.
\item For $p\in s$, (T2), the same lifting and \cref{lem:operators}(c) give a monomial solution of
$\Gamma$ over the algebraically closed field of (T2) in which every scalar label, in particular
every marked label, has degree $0$.
\item If $w,c$ satisfy \eqref{eq:homogeneous} for $\Gamma$ over a field $L$ with $\sigma=1$ and
$w(r_\rho)=0$ for every $\rho$, then all scalar weights vanish, the recovery of \cref{lem:operators}
gives a solution of the split system with every operator $1^{w}=\mathrm{id}$, \cref{lem:signed} gives
the signed relations, and the extraction of \cref{lem:triples} a solution of $E$ over $L$ with
identity operators; no injectivity of the extracted solution is used. By (T3), $\chr L\in l$.
\item In the same way, a solution of \eqref{eq:homogeneous} for $\Gamma$ over a finite field $L$ of
characteristic $p$ with some $\sigma$ and vanishing marked weights gives a solution of $E$ over $L$
with the operators $\sigma^{w(J_j)}$, and (T4) gives $p\in s$.
\end{enumerate}
Fix $p_0\in s$. The monomial solution of item~(2) at $p_0$ makes $\Gamma$ admissible, by
\cref{prop:skew-rows}(b), since no factor is the unit. By (1) and \cref{lem:exponent}(c) there is one
$h>0$ such that every $p\in l$ has an infinite field $L_p$ of characteristic $p$ and a gate solution
$v_p$ of $\Gamma$ over $L_p$ with $v_p(x)^h=1$ for every $x\in\Lambda$. Put $\Gamma'=\Gamma^h_r$, which
is admissible by \cref{lem:exponent}(a), and let $M$ be the matroid of \cref{lem:gates} for $\Gamma'$,
relabelled by a bijection of its points onto some $\nset n$. It has full ground, and since
$R\ne\varnothing$ the gate $t_\rho r_\rho=u_\rho$ supplies a private point, so $M$ is simple of rank
three by \cref{lem:gates}. The conditions now give the four sets.
\begin{itemize}
\item $\Lch M\subseteq l$: a linear representation of $M$, composed with the relabelling, gives by
\cref{prop:homogeneous}(c) a solution of
\eqref{eq:homogeneous} for $\Gamma'$ with $\sigma=1$ over a field of the same characteristic;
\cref{lem:exponent}(b) restricts it to $\Gamma$ with vanishing marked weights, and (3) applies.
\item $l\subseteq\Lch M$: for $p\in l$, \cref{lem:exponent}(d) extends $v_p$ to a gate solution of
$\Gamma'$ over the infinite field $L_p$, and \cref{lem:gates}(ii) turns it into rows of length three
over $L_p$ representing $M$.
\item $\Fch M\subseteq s$: for $p\in\Fch M$, \cref{prop:homogeneous}(b) gives a solution of
\eqref{eq:homogeneous} for $\Gamma'$ over a finite field of characteristic $p$; restrict it by
\cref{lem:exponent}(b) and apply (4).
\item $s\subseteq\Ach M\cap\Ach{\dual M}\cap\Fch M$: for $p\in s$, \cref{lem:exponent}(e) extends
the monomial solution of item~(2) to $\Gamma'$, and \cref{prop:skew-rows}(c) applies.
\item $\Ach M,\Ach{\dual M}\subseteq s$: as $\Lch M=l\subseteq\PP$, $0\notin\Ach M$ and
$0\notin\Ach{\dual M}$ by \ref{fact:zero} of \cref{sec:defs}; so $\Ach M\subseteq\Fch M$ by
\cref{prop:twisted} and $\Ach{\dual M}\subseteq\Fch M$ by \cref{lem:finite-field}(b), and
$\Fch M\subseteq s$.
\end{itemize}
Hence $\Hch M=(l,s,s,s)$, and $\Rl ls$.

\emph{Step 2: a list realising $(l,s)$.} By \cref{lem:operations}(a), $s\subseteq\PP$, so $l$ is a finite
set of primes, and there is $N\in\N$ with $N\ne0$ whose prime divisors are exactly the members of
$l$, for instance $N=\prod_{p\in l}p$, with $N=1$ if $l=\varnothing$. By \cref{lem:operations}(g),
$s=\Spec mkE\varnothing$ for some $m,k$ and a finite list $E$, the inequations having been
eliminated. For $f\in E$ let $f^+$ be $f$ with every $X_i$ replaced by $X_{i+1}$ and every $s_j$ by
$s_{j+1}$, and let $E'$ be the list, in $m+1$ variables and $k+1$ symbols, consisting of
\[
s_0(X_0)-X_0-N\qquad\text{and}\qquad N\,f^+\quad(f\in E).
\]
For a field $L$, $\tau\in\Aut(L)^{k+1}$ and $x\in L^{m+1}$, all members of $E'$ vanish if and only if
$\tau_0(x_0)-x_0=N$ and $N\,f^{\tau'}(x')=0$ for every $f\in E$, where $\tau'$ and $x'$ omit the
entries of index $0$. We check that $E'$ realises $(l,s)$.

(T1) For $p\in l$, $N=0$ in $\Fbar p$, and $x=0$ is a solution with identity operators.

(T2) Let $p\in s$, with a finite field $K$ of characteristic $p$, $\sigma\in\Aut(K)^k$ and
$x\in K^m$ solving $E$. Every automorphism of $K$ is a power of the Frobenius map $F$, say
$\sigma_j=F^{d_j}$ with $d_j\in\N$. Let $b\in\N$ bound the $d_j$ and $t=\ord(F)(b+1)$, so that
$t>b$ and $F^t=1$, and put $n_j=d_j+t(j+1)$. These are positive and strictly increasing in $j$, and
$\sigma_j=F^{n_j}$. On an algebraic closure $L$ of $K$, which is perfect, let $\tau_j(z)=z^{p^{n_j}}$;
it is an automorphism of $L$ extending $\sigma_j$, so by induction on terms $x$ solves $E$ in $L$
with $\tau$. Now let $n_0'$ be a positive integer exceeding all $n_j$ and solve $z^{p^{n_0'}}-z=N$
in $L$, which is possible as this polynomial has positive degree $p^{n_0'}$. With the operator
$z\mapsto z^{p^{n_0'}}$ in front, the exponents are injective and positive and $(z,x)$ solves $E'$.

(T3) If $E'$ vanishes with identity operators over $L$, then $N=0$ in $L$. As $N\ne0$, $\chr L$ is a
prime dividing $N$, that is $\chr L\in l$.

(T4) Let $L$ be finite of characteristic $p$ with a solution of $E'$. If $p\mid N$, then
$p\in l\subseteq s$. Otherwise $N$ is invertible in $L$, so $f^{\tau'}(x')=0$ for every $f\in E$,
and $p\in\Spec mkE\varnothing=s$.

By Step 1, $\Rl ls$.
\end{proof}

This proves (iii)$\Rightarrow$(ii) of \cref{thm:prescription} and, with $l=\varnothing$,
(ii)$\Rightarrow$(iv) of \cref{thm:spectra}.

\section{Direct sums and common fields}\label{sec:sums}


This section proves the necessity half of \cref{thm:prescription} and \cref{cor:common-field}. For
matroids
$M$ on $E$ and $N$ on $E'$, the \emph{direct sum} $M\oplus N$ is the matroid on the disjoint union
$E\sqcup E'$ with ground set $E(M)\sqcup E(N)$ whose bases are the sets $B$ with $B\cap E\in\bases M$
and $B\cap E'\in\bases N$; a set $I$ is independent in it if and only if $I\cap E$ is independent in
$M$ and $I\cap E'$ in $N$. For a bijection $\beta$ from $E$ onto a set $E''$, $\beta(M)$ is the
matroid on $E''$ with ground set $\beta(E(M))$ and bases $\beta(B)$, $B\in\bases M$.

\begin{lemma}\label{lem:extensions}
\begin{enumerate}[label=(\alph*)]
\item Let $K$, $H$ and $L$ be fields with $K$-algebra structures on $H$ and $L$. There are a field
$\Omega$ and algebra structures of $K$, $H$ and $L$ on $\Omega$, compatible with those of $H$ and $L$
over $K$, such that for every set $I$ and every $x\colon I\to H$, the family $x$ is algebraically
independent over $K$ if and only if its image in $\Omega$ is algebraically independent over $L$.
\item Let $M$ be a matroid on a set $E$ and $K$ a field. If $M$ is algebraic over $K$, then $M$ is
algebraic over every field with a $K$-algebra structure.
\item Let $M$ and $N$ be matroids on sets $E$ and $E'$ and $K$ a field. If $M$ and $N$ are algebraic
over $K$, then so is $M\oplus N$. Moreover $\Ach{M\oplus N}=\Ach M\cap\Ach N$, and
$\Ach{\beta(M)}=\Ach M$ for every bijection $\beta$ from $E$ onto a set.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $(t_j)_{j\in J}$ be a transcendence basis of $L$ over $K$, and let $\Omega$ be an algebraic
closure of the field of fractions of the polynomial ring $H[Y_j:j\in J]$; the $Y_j$ are algebraically
independent over $H$, hence over $K$. So $t_j\mapsto Y_j$ is a $K$-isomorphism of $K[t]$ onto $K[Y]$,
and it extends to $K(t)\to K(Y)$. Since $L/K(t)$ is algebraic, this extends to an embedding into
$\Omega$, which gives the $L$-structure. If $x$ is algebraically independent over $K$, then so is the
joint family $(x,Y)$, because $Y$ is independent over $H$. Joint independence of $x,Y$ over $K$ gives
independence of $x$ over $K(Y)$, which persists over the algebraic extension given by the image of
$L$. Conversely independence over $L$ implies independence over $K$, and $H\to\Omega$ is an
injective $K$-algebra map.

(b) Let $H$ and $x\colon E\to H$ represent $M$ over $K$, and let $L$ be a field with a $K$-algebra
structure. With $\Omega$ from (a), the image of $x$ in $\Omega$ represents $M$ over $L$: for
$I\subseteq E$, $x_I$ is independent over $K$ if and only if its image is independent over $L$.

(c) Let $H,x$ and $F,y$ represent $M$ and $N$ over $K$, and take $\Omega$ from (a) for $K$, $H$ and
$F$. Let $v$ on $E\sqcup E'$ be $x$ on $E$ and $y$ on $E'$, mapped to $\Omega$. For $I\subseteq
E\sqcup E'$ with $S=I\cap E$ and $T=I\cap E'$: if $S$ is independent in $M$ and $T$ in $N$, then $x_S$
is independent over $F$ by (a) and $y_T$ over $K$, so $v_I$ is independent over $K$; conversely
subfamilies of independent families are independent, and $H\to\Omega$, $F\to\Omega$ are injective over
$K$. Restricting a representation of $M\oplus N$ to $E$ and to $E'$ gives
$\Ach{M\oplus N}\subseteq\Ach M\cap\Ach N$. If $c\in\Ach M\cap\Ach N$ via fields $F$ and $H$ of
characteristic $c$, both are algebras over the prime field $k$ of characteristic $c$ ($\Q$ or
$\F_c$); (a) for $k$, $F$, $H$ gives a field $\Omega$ of characteristic $c$ with $k$-algebra maps from
$F$ and $H$, by (b) both $M$ and $N$ are algebraic over $\Omega$, and so is $M\oplus N$. Finally $x$
represents $M$ if and only if $x\circ\beta^{-1}$ represents $\beta(M)$.
\end{proof}

Let $E$ be finite and $M$ a matroid on $E$. If $p\in\Fch M$, then over every algebraically closed
field $K$ of characteristic $p$ there are $r\in\N$ and a Frobenius flock $V$ over $K$ of dimension $r$
and exponent $p$ with $B\in\bases M$ if and only if $B\sim a$ for some $a\in\Z^E$. Indeed, the finite
field $L$ of \cref{lem:finite-field}(a) embeds in $K$ over $\F_p$, since $L$ is algebraic over $\F_p$
and $K$ is algebraically closed; its automorphism $\sigma$ becomes $\tau^q$ on the image for the
inverse Frobenius $\tau$ of $K$ and some $q>0$, because every automorphism of a finite field of
characteristic $p$ is a positive power of the inverse Frobenius; the dilation $q\nu$ of the proof of
\cref{lem:finite-field} turns \eqref{eq:exchange} for $\tau^q$ into \eqref{eq:exchange} for $\tau$;
and \cref{prop:matrix} over $K$ with $\tau$ gives a compatible family $V$ with support $M$ and
$V_{a+\one}=\tau(V_a)$, that is, $w\in V_{a+\one}$ if and only if $(w_j^p)_{j\in E}\in V_a$.

Cartwright and Varghese \cite[p.~10]{CartwrightVarghese2024} use that each characteristic set of a
direct sum is the intersection of those of the summands, citing Bollen \cite[Theorems~4.11, 4.13 and
4.18]{Bollen2018} for flocks. For linear flocks, Bollen \cite[Theorems~4.18 and 4.19, p.~51]{Bollen2018}
states that direct sums of flocks are flocks and that a flock decomposes along every separator of its
support matroid.

\begin{proposition}\label{prop:sums}
Let $E$ and $E'$ be finite sets and $M$ and $N$ matroids on $E$ and $E'$.
\begin{enumerate}[label=(\alph*)]
\item $\Fch{M\oplus N}=\Fch M\cap\Fch N$, and $\Fch{\beta(M)}=\Fch M$ for every bijection $\beta$ from
$E$ onto a finite set.
\item Let $M$ and $N$ have full ground. Then $M\oplus N$ has full ground,
$\dual{(M\oplus N)}=\dual M\oplus\dual N$ and $\Lch{M\oplus N}=\Lch M\cap\Lch N$. If
$\Hch M=(l,s,t,f)$ and $\Hch N=(l',s',t',f')$, then
$\Hch{M\oplus N}=(l\cap l',s\cap s',t\cap t',f\cap f')$.
\item Let $M$ have full ground and $\beta$ be a bijection from $E$ onto a finite set. For all
$l,s,t,f\subseteq\N$, $\Hch{\beta(M)}=(l,s,t,f)$ if and only if $\Hch M=(l,s,t,f)$.
\end{enumerate}
\end{proposition}

\begin{proof}
For a field $K$ and subspaces $X\le K^E$, $Y\le K^{E'}$ let $X\oplus Y\le K^{E\sqcup E'}$ consist of
the vectors whose restrictions to $E$ and $E'$ lie in $X$ and $Y$. Then $\pr B|_{X\oplus Y}$ is
bijective if and only if $\pr{B\cap E}|_X$ and $\pr{B\cap E'}|_Y$ are, and for $i\in E$ one has
$(X\oplus Y)\cap\ker\pr i=\zr i(X'\oplus Y')$ if and only if $X\cap\ker\pr i=\zr i(X')$ and $Y=Y'$,
and symmetrically for $i\in E'$. A family $U=(U_a)_{a\in\Z^E}$ of subspaces of $K^E$ such that
$B\in\bases M$ if and only if $\pr B|_{U_a}$ is bijective for some $a$ has $\dim U_a$ equal to the
rank of $M$ for every $a$, with no step condition: by \ref{fact:rows} of \cref{sec:defs} some $\pr B|_{U_a}$ is
bijective, so $\dim U_a=\card B$ and $B\in\bases M$.

(a) Let $p\in\Fch M\cap\Fch N$. By the observation preceding \cref{prop:sums}, applied with
$K=\Fbar p$, there are Frobenius flocks $X$ over $K$ for $M$ and $Y$ for $N$, of exponent $p$. Put
$V_a=X_{a|E}\oplus Y_{a|E'}$. The bases of $M\oplus N$ are the $B$ for which some $a$ makes both
blocks bijective, the step condition holds blockwise, $w\in V_{a+\one}$ if and only if
$(w_j^p)_j\in V_a$ blockwise, and the dimension is constant by the remark above. So $p\in\Fch{M\oplus
N}$.

Conversely let $V$ be a Frobenius flock over an algebraically closed $K$ of characteristic $p$ with
support $M\oplus N$. Fix $a$, a basis $B\sim a$, which exists by \ref{fact:rows}, and for $i\in B$
the normalised row $R_i\in V_a$, equal to $1$ at $i$ and $0$ on $B\setminus\{i\}$, so that every
$w\in V_a$ is $\sum_{i\in B}w_iR_i$. For $i\in B\cap E$ and $j\in E'\setminus B$, $(R_i)_j\ne0$ would
make $\pr{B-i+j}$ injective on $V_a$ (a vector vanishing on $B-i+j$ is $w_iR_i$ with $w_i(R_i)_j=0$, hence $0$), hence bijective, and $B-i+j$ a basis of $M\oplus N$ whose part
in $E'$ strictly contains the basis $B\cap E'$ of $N$; so $R_i$ vanishes on $E'$, and symmetrically
$R_i$ vanishes on $E$ for $i\in B\cap E'$. Hence $V_a=X_a\oplus Y_a$ with $X_a$, $Y_a$ the
restrictions of $V_a$ to $E$ and $E'$. By the step criterion above, $X_a$ depends only on $a|E$, and
$U_z=X_{(z,0)}$ ($z\in\Z^E$) satisfies the step condition and, testing $(w,0)$, has $w\in U_{z+\one}$
if and only if $(w_j^p)_j\in U_z$. If $B\in\bases M$ and $C\in\bases N$, then $B\sqcup C\sim a$ for
some $a$, and $\pr B|_{U_{a|E}}$ is bijective; if $\pr B|_{U_z}$ is bijective, a basis $D\sim(z,0)$
gives $C=D\cap E'$ with $\pr C|_{Y_{(z,0)}}$ bijective, so $B\sqcup C\sim(z,0)$ and $B\in\bases M$. With the constant dimension, $U$ is a
Frobenius flock with support $M$, so $p\in\Fch M$, and likewise $p\in\Fch N$. Reindexing
coordinates, weights and vectors along $\beta$ transports Frobenius flocks in both directions, so
$\Fch{\beta(M)}=\Fch M$.

(b) The ground set of $M\oplus N$ is $E\sqcup E'$, and its bases have complements $(E\setminus
B)\sqcup(E'\setminus C)$, which are the bases of $\dual M\oplus\dual N$. If $c\in\Lch M\cap\Lch N$ via
fields of characteristic $c$, \cref{lem:extensions}(a) over the prime field gives one field containing
both; linear independence is kept under field extension, and the vectors $(v_e,0)$ for $e\in E$ and
$(0,v'_e)$ for $e\in E'$ represent $M\oplus N$: a linear relation among the vectors indexed by
$I\subseteq E\sqcup E'$ splits into its two coordinate-block relations, so independence is equivalent
to independence of $I\cap E$ in $M$ and $I\cap E'$ in $N$. Restriction to $E$ and $E'$ gives the other inclusion.
Then the entries of $\Hch{M\oplus N}$ follow from this, (a) and \cref{lem:extensions}(c), applied to
$M\oplus N$ and to $\dual M\oplus\dual N$.

(c) $\dual{\beta(M)}=\beta(\dual M)$ by complements; apply (a), \cref{lem:extensions}(c) and the
transport of vectors along $\beta$ for the linear characteristic set.
\end{proof}

\begin{proof}[Proof of \cref{thm:prescription}]
(ii) implies (i) by the definition of $\Rl ls$, and (iii) implies (ii) by \cref{prop:simultaneous}.
Let (i) hold. Then $s=\Fch M$ is an existential spectrum by \cref{prop:forward}(c), so $s\subseteq\PP$
by \cref{lem:operations}(a). By \ref{fact:lin}, $l\subseteq\Ach M\cap\Ach{\dual M}=s$; as $0\notin s$,
\ref{fact:zero} gives $0\notin l$, and $l$ is finite by \ref{fact:finite}. So (iii) holds. The last
assertion is proved after the statement.
\end{proof}

The finiteness of $l$ rests on \ref{fact:finite}, the form for full ground of the statements of
V\'amos and Rado reported in \cite[Propositions~6.8.3 and 6.8.2, p.~221]{Oxley2011}: an infinite
linear characteristic set contains $0$, and one containing $0$ contains all sufficiently large
primes. This also completes the proof of \cref{thm:spectra}: (iii) implies (ii) by definition, and
(iv) implies (i) since a witness of $\Rl\varnothing s$ has $\Fch M=s$.

\begin{corollary}\label{cor:equal-sets}
\begin{enumerate}[label=(\alph*)]
\item For $c\subseteq\N$ the following are equivalent: (i) there are $n\in\N$ and a matroid $M$ on
$\nset n$ with full ground and $\Hch M=(c,c,c,c)$; (ii) $\Rl{c}{c}$; (iii) $c$ is finite and
$c\subseteq\PP$.
\item Let $n\in\N$ and $M$ be a matroid on $\nset n$ with full ground. If $\Lch M=\Fch M$, then
$\Hch M=(\Fch M,\Fch M,\Fch M,\Fch M)$ and $\Fch M$ is finite.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) (iii) implies (ii) by \cref{thm:main}, (ii) implies (i) by definition, and (i) implies (iii) by
\cref{thm:prescription} with $l=s=c$ and \cref{lem:operations}(a).

(b) Put $F=\Fch M=\Lch M\subseteq\PP$. Then $F$ is finite by \ref{fact:finite}, $0$ lies in neither
$\Ach M$ nor $\Ach{\dual M}$ by \ref{fact:zero}, and $F\subseteq\Ach M\cap\Ach{\dual M}$ by
\ref{fact:lin}; conversely $\Ach M\subseteq F$ by \cref{prop:twisted} and $\Ach{\dual M}\subseteq F$ by
\cref{lem:finite-field}(b).
\end{proof}

\begin{corollary}\label{cor:common-field}
Let $n\in\N$, $M$ a matroid on $\nset n$ and $p\in\N$. There is a field $K$ with $\chr K=p$ over
which $M$ and $\dual M$ are both algebraic if and only if $p\in\Ach M\cap\Ach{\dual M}$. In
particular, if $\Hch M=(l,s,s,s)$ for some $l,s\subseteq\N$, then for every $p\in s$ there is a field
$K$ with $\chr K=p$ such that $M$ and $\dual M$ are both algebraic over $K$.
\end{corollary}

\begin{proof}
Necessity is the definition. Let $p\in\Ach M\cap\Ach{\dual M}$, with fields $F$ and $H$ of
characteristic $p$ over which $M$ and $\dual M$ are algebraic. Both are algebras over the prime field
$k$ of characteristic $p$ ($\F_p$, or $\Q$ if $p=0$); \cref{lem:extensions}(a) for $k$, $F$ and $H$
gives a field $K$ with $k$-algebra maps from $F$ and $H$, so $\chr K=p$, and by
\cref{lem:extensions}(b) both $M$ and $\dual M$ are algebraic over $K$. If $\Hch M=(l,s,s,s)$, then
$s=\Ach M=\Ach{\dual M}$.
\end{proof}

Larson and Le \cite[p.~3]{LarsonLe2026} ask for a matroid $M$ such that $M$ and $\dual M$ are both
algebraic but no field is a base field for both. By \cref{cor:common-field}, such a matroid has
$\Ach M\cap\Ach{\dual M}=\varnothing$.

\section{Orders and Frobenius subgroups}\label{sec:arithmetic}

This section proves \cref{thm:arithmetic}. For a group $\Gamma$ and $g\in\Gamma$ let $\ord(g)\in\N$ be
the order of $g$, with $\ord(g)=0$ if $g$ has infinite order, and for an integer $a$ and a prime
$p\nmid a$ let $\ord_p(a)$ be the multiplicative order of $a$ modulo $p$.
$\F_p=\Z/p\Z$ is identified with the prime field of every field of
characteristic $p$.

\begin{lemma}\label{lem:multipliers}
\begin{enumerate}[label=(\alph*)]
\item Let $p$ be a prime, $I$ a finite set, $J$ a set and $(a_j)_{j\in J}$ a family in
$(\F_p^\times)^I$. There are a finite field $L$ with $\chr L=p$, automorphisms $\sigma_j$ of $L$ for
$j\in J$ and $x\in L^I$ with $x_i\ne0$ and $\sigma_j(x_i)=a_{ji}x_i$ for all $j\in J$ and $i\in I$ if
and only if the subgroup of $(\F_p^\times)^I$ generated by $\{a_j:j\in J\}$ is cyclic.
\item Let $\Gamma$ be a group and $g,h\in\Gamma$. The subgroup of $\Gamma^2$ generated by $(g,1)$ and
$(1,h)$ is cyclic if and only if $\ord(g)$ and $\ord(h)$ are coprime.
\item For $a,b\in\Z$ let $e_{a,b}$ be the list $s_0X_0-aX_0$, $s_0X_1-X_1$, $s_1X_0-X_0$,
$s_1X_1-bX_1$ and $d_{a,b}$ the list $a,b,X_0,X_1$. Then
$\Spec22{e_{a,b}}{d_{a,b}}=\{p\in\PP:p\nmid a,\ p\nmid b,\ \ord_p(a)\text{ and }\ord_p(b)\text{ are
coprime}\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Suppose $L$, $\sigma$ and $x$ are given. Let $H$ be the set of pairs $(\tau,c)$ with
$\tau\in\Aut L$, $c\in(\F_p^\times)^I$ and $\tau(x_i)=c_ix_i$ for every $i$. Since automorphisms fix
$\F_p$, $H$ is a subgroup of $\Aut L\times(\F_p^\times)^I$, and the first projection is injective on
$H$ because $c_i=\tau(x_i)x_i^{-1}$. Every automorphism of the finite field $L$ is a power of
$z\mapsto z^p$, so $\Aut L$ and hence $H$ are cyclic. The second projection of $H$ is therefore
cyclic; it contains every $a_j$, as $(\sigma_j,a_j)\in H$, and so does the subgroup they generate,
which is cyclic as a subgroup of a cyclic group.

Conversely let $b$ generate that subgroup. As $(\F_p^\times)^I$ is finite, $a_j=b^{e_j}$ with
$e_j\in\N$ for every $j$. Choose $z_i$ in an algebraic closure of $\F_p$ with $z_i^{p-1}=b_i$; then
$z_i\ne0$, and the field $L$ generated over $\F_p$ by the finitely many algebraic elements $z_i$ is
finite of characteristic $p$. Its automorphism $\varphi(z)=z^p$ satisfies $\varphi(z_i)=b_iz_i$, and as
$\varphi$ fixes $b_i\in\F_p$, induction gives $\varphi^e(z_i)=b_i^ez_i$ for $e\in\N$. Hence
$\sigma_j=\varphi^{e_j}$ and $x=z$ satisfy $\sigma_j(x_i)=b_i^{e_j}x_i=a_{ji}x_i$.

(b) The subgroup is $\spn g\times\spn h$, a product of cyclic groups of orders $m=\ord(g)$ and
$n=\ord(h)$, order $0$ meaning $\Z$. If $\gcd(m,n)=1$, it is isomorphic to $\Z$ when $m=0$ or $n=0$
(the other order being $1$) and cyclic by the Chinese remainder theorem when $m,n>0$; otherwise some
prime $c$ divides $m$ and $n$, and the product maps onto $(\Z/c\Z)^2$, which is not cyclic.

(c) A field of characteristic $p$ has $a\ne0$ if and only if $p\nmid a$, and similarly for $b$. So a
prime $p$ lies in the spectrum if and only if $p\nmid a$, $p\nmid b$ and there are a finite field $L$
of characteristic $p$, $\sigma_0,\sigma_1\in\Aut L$ and nonzero $x_0,x_1\in L$ with
$\sigma_0(x_0)=ax_0$, $\sigma_0(x_1)=x_1$, $\sigma_1(x_0)=x_0$ and $\sigma_1(x_1)=bx_1$. For the
residues $u,v\in\F_p^\times$ of $a$ and $b$ these are the conditions of (a) for $I=J=\{0,1\}$ and the
rows $a_0=(u,1)$, $a_1=(1,v)$. By (a) and (b) they hold if and only if $\ord(u)$ and $\ord(v)$ are
coprime, and $\ord(u)=\ord_p(a)$, $\ord(v)=\ord_p(b)$.
\end{proof}

Let $K$ be a number field with ring of integers $\Ok K$ and let $G=\Aut_{\Q}K$. For $D\subseteq G$ let
$\Fcyc KD$ be the set of primes $p$ for which there are $\sigma\in G$, a maximal ideal $Q$ of $\Ok K$
with $p\in Q$ and $\sigma(x)-x^p\in Q$ for all $x\in\Ok K$, $n\in\N$ and $h\in G$ with
$h\sigma^nh^{-1}\in D$. Let $\Eqv KD$ be the set of primes $p$ for which there are $g\in D$, a finite
field $L$ with $\chr L=p$, a ring homomorphism $\varphi\colon\Ok K\to L$ and $\tau\in\Aut L$ with
$\varphi(g(z))=\tau(\varphi(z))$ for all $z\in\Ok K$. In $\Fcyc KD$ the same $\sigma$ enters both
conditions, $n=0$ is allowed and $p$ may ramify; ring homomorphisms preserve $1$.

\begin{theorem}\label{thm:arithmetic}
\begin{enumerate}[label=(\alph*)]
\item For every $a\in\Z$, $\Cf s$ holds for $s=\{p\in\PP:p\ne2,\ p\nmid a,\ \ord_p(a)\text{ is odd}\}$.
For all $b,c\in\Z$, $\Cf s$ holds for $s=\{p\in\PP:p\nmid b,\ p\nmid c,\ \ord_p(b)\text{ and }
\ord_p(c)\text{ are coprime}\}$.
\item Let $K$ be a number field and $D\subseteq\Aut_{\Q}K$.
\begin{enumerate}[label=(\roman*)]
\item If $K$ is Galois over $\Q$, then $\Cf{\Fcyc KD}$ holds.
\item $\Cf{\Eqv KD}$ holds.
\end{enumerate}
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of \cref{thm:arithmetic}(a)]
For $b,c\in\Z$ the second set is $\Spec22{e_{b,c}}{d_{b,c}}$ by \cref{lem:multipliers}(c), an
existential spectrum, so $\Cf s$ holds by the last assertion of \cref{thm:prescription}.

For $a\in\Z$ put $s'=\Spec22{e_{a,-1}}{d_{a,-1}}\setminus\{2\}$, an existential spectrum by
\cref{lem:multipliers}(c) and \cref{lem:operations}(e). No prime divides $-1$, and for a prime $p\ne2$
the residue of $-1$ is not $1$, so $\ord_p(-1)=2$, which is coprime to $\ord_p(a)$ if and only if
$\ord_p(a)$ is odd. Hence $s'$ is the first set of (a), and the argument of the first paragraph applies
to $s'$.
\end{proof}

\begin{proof}[Proof of \cref{thm:arithmetic}(b)]
Write $O=\Ok K$ and $G=\Aut_{\Q}K$. Every nonzero ideal $I$ of $O$ has finite index: choose $0\ne a\in I$;
multiplication by $a$ is an injective endomorphism of the finite-rank free abelian group $O$, with
nonzero determinant, hence $aO$, and therefore $I$, has finite index in $O$. By the argument of the
proof of (a), it suffices to show that $\Eqv KD$ is an existential spectrum and, if $K$ is Galois over
$\Q$, that $\Fcyc KD$ is one.

Step 1. Let $A$ be a commutative ring with a basis $(b_i)_{i\in\nset m}$ as a $\Z$-module and let $u$
be a ring endomorphism of $A$. We show that the set of primes $p$ for which there are a finite field $L$
with $\chr L=p$, a ring homomorphism $\varphi\colon A\to L$ and $\tau\in\Aut L$ with
$\varphi(u(z))=\tau(\varphi(z))$ for all $z\in A$ is an existential spectrum. Use $m$ variables and one
symbol $s_0$. For $z=\sum_in_ib_i$ with $n_i\in\Z$ let $P_z$ be the difference polynomial
$\sum_in_iX_i$, and let $e$ consist of
\[
P_1-1,\qquad P_{b_ib_j}-X_iX_j\quad(i,j\in\nset m),\qquad P_{u(b_i)}-s_0X_i\quad(i\in\nset m).
\]
For a field $L$, $\sigma_0\in\Aut L$ and $x\in L^m$ let $c_x\colon A\to L$ be the additive map with
$c_x(b_i)=x_i$; then $P_z^\sigma(x)=c_x(z)$ for every $z$. Thus $e$ vanishes at $x$ if and only if
$c_x(1)=1$, $c_x(b_ib_j)=x_ix_j$ for all $i,j$ and $c_x(u(b_i))=\sigma_0(x_i)$ for all $i$. In that case
$c_x(zw)=c_x(z)c_x(w)$ for all $z,w\in A$, because both sides are biadditive and agree on pairs of
basis elements, so $\varphi=c_x$ is a ring homomorphism; and $\varphi\circ u$ and
$\sigma_0\circ\varphi$ are additive and agree on the basis, so $\varphi(u(z))=\sigma_0(\varphi(z))$ for
all $z$. Conversely, given $\varphi$ and $\tau$, the point $x_i=\varphi(b_i)$ has $c_x=\varphi$ and
satisfies $e$ with $\sigma_0=\tau$, in the same field. Hence $\Spec m1e\varnothing$ is the set in
question.

Step 2. The ring $O$ has an integral basis, and each $g\in G$ restricts to a ring endomorphism of $O$.
By definition $\Eqv KD$ is the union over $g\in D$ of the sets of Step 1 for $A=O$ and $u=g|_O$. The
group $G$ is finite, so this is a finite union of existential spectra, which is one by
\cref{lem:operations}(b), (d) and induction.

Step 3. We show $\Fcyc KD\subseteq\Eqv KD$. Let $p\in\Fcyc KD$ with $\sigma$, $Q$, $n$ and $h$ as in the
definition, and put $g=h\sigma^nh^{-1}\in D$. As $p\ne0$ in $O$ and $p\in Q$, the maximal ideal $Q$ is
nonzero, so $L=O/Q$ is a finite field, and $\chr L=p$. For the quotient map $\pi$ we have
$\pi(\sigma(z))=\pi(z)^p$, hence $\pi(\sigma^n(z))=\pi(z)^{p^n}$ by induction. Let
$\varphi=\pi\circ h^{-1}$ and let $\tau$ be the $n$-th power of $y\mapsto y^p$ on $L$. Then
$\varphi(g(z))=\pi(\sigma^n(h^{-1}(z)))=\pi(h^{-1}(z))^{p^n}=\tau(\varphi(z))$ for all $z\in O$, so
$p\in\Eqv KD$ through $g$.

Step 4. Let $K$ be Galois over $\Q$; we show that $\Fcyc KD$ is an existential spectrum. Let $X$ be the
set of $p\in\N$ for which there are a field $F$ with $\chr F=p$, a ring homomorphism $\psi\colon O\to F$
and $g\ne h$ in $G$ with $\psi(g(z))=\psi(h(z))$ for all $z\in O$. We first show that $X$ is finite. As
$G$ is finite it suffices to fix $g\ne h$. An automorphism of $K$ is determined by its values on $O$,
since $K$ consists of quotients of elements of $O$; so there is $z\in O$ with $a=g(z)-h(z)\ne0$. Every
$\psi$ as above has $\psi(a)=0$ and so factors through the finite ring $O/aO$, whose number $c>0$ of
elements is $0$ in it; hence $c=0$ in $F$, so $p\mid c$ and $p\le c$.

Now let $p\in\Eqv KD\setminus\Fcyc KD$, with $g\in D$, $L$, $\varphi$ and $\tau$ as in the definition of
$\Eqv KD$. Then $\tau(y)=y^{p^n}$ for some $n\in\N$, as $\tau$ is a power of $y\mapsto y^p$. The kernel
$Q$ of $\varphi$ is a prime ideal containing $p$, so it is nonzero, $O/Q$ is a finite domain and $Q$ is
maximal; its intersection with $\Z$ is $p\Z$, the kernel of $\Z\to L$. Since $K$ is Galois over $\Q$,
the group $G$ acts on $O$ with ring of invariants $\Z$. For such an action the decomposition group of
$Q$, its stabiliser in $G$, surjects onto the automorphism group of the residue field $O/Q$ over
$\F_p$; a lift of the arithmetic Frobenius $y\mapsto y^p$ of $O/Q$ is $\sigma\in G$ with
$\sigma(z)-z^p\in Q$ for all $z\in O$. Thus $\sigma$ satisfies the first condition in the definition
of $\Fcyc KD$ at $p$, through $Q$, and $\varphi(\sigma(z))=\varphi(z)^p$, so
$\varphi(\sigma^n(z))=\varphi(z)^{p^n}=\tau(\varphi(z))=\varphi(g(z))$ for all $z$. If $g=\sigma^n$,
then $h=1$ would give $p\in\Fcyc KD$; hence $g\ne\sigma^n$, and $p\in X$ with $F=L$ and $\psi=\varphi$.

So $\Eqv KD\setminus\Fcyc KD\subseteq X$ is finite, $\Fcyc KD\setminus\Eqv KD$ is empty by Step 3, and
$\Fcyc KD\subseteq\PP$. As $\Eqv KD$ is an existential spectrum by Step 2, \cref{lem:operations}(f)
shows that $\Fcyc KD$ is one.
\end{proof}

Two values of $\Fcyc KD$ follow directly from the definition. Let $K$ be a number field and
$G=\Aut_{\Q}K$. For $D=\{g\in G:g\ne1\}$ the set $\Fcyc KD$ consists of the primes $p$ for which some
$\sigma\in G$ with $\sigma\ne1$ satisfies the first condition in the definition of $\Fcyc KD$ at $p$:
if $h\sigma^nh^{-1}\ne1$ then $\sigma\ne1$, and conversely $n=1$ and $h=1$ serve.
If $K$ is Galois over $\Q$ and $1\in D$, then $\Fcyc KD=\PP$. Indeed, for a prime $p$ the ring $\Ok K$
is integral over $\Z$, so it has a maximal ideal $Q$ with $Q\cap\Z=p\Z$; the quotient map
$\Ok K\to\Ok K/Q$ is a ring homomorphism to a field of characteristic $p$, and the argument of Step 4
of the proof of \cref{thm:arithmetic}(b) gives $\sigma\in G$ satisfying the first condition at $p$;
then $n=0$ and $h=1$ give $h\sigma^nh^{-1}=1\in D$.

Cartwright \cite[slide~18]{CartwrightSlides2021} asks which further algebraic characteristic sets
occur up to finite difference, after listing the empty set, the set of all primes and the set of
primes $p$ at which a fixed polynomial in $\Z[X]$ does not split into linear factors over $\F_p$.
Cartwright and Varghese prove that for every $\alpha\in[0,1]$ and $\varepsilon>0$ there is a matroid
whose set of primes in the algebraic characteristic set has natural density within $\varepsilon$ of
$\alpha$ \cite[Theorem~2, p.~2]{CartwrightVarghese2024}, and they state that for every positive integer
$n$ there is a matroid $M_n$ with $\Ach{M_n}=\{p\in\PP:p\not\equiv1\bmod n\}$
\cite[Proposition~14, p.~11]{CartwrightVarghese2024}, a statement on the algebraic characteristic set
alone. \Cref{thm:arithmetic} prescribes the four characteristic sets together, for every finite
change of the given set and every finite linear characteristic set inside it.

\section{A cofinite example with a prescribed size}\label{sec:reciprocal}

\begin{proposition}\label{prop:reciprocal}
Let $N\in\N$ with $N>0$, put $d=116(N-1)+47$ and $S_N=\{p\in\PP:p\nmid N\}$. There is a matroid $M$
on $\nset d$ with full ground that is simple of rank three such that
\begin{enumerate}[label=(\alph*)]
\item $\Hch M=(\varnothing,S_N,S_N,S_N)$, and
\item for $Q\in\{M,\dual M\}$, every $p\in\N$, every field $K$ with $\chr K=p$ and every family
$(V_a)_{a\in\Z^{\nset d}}$ of subspaces of $K^{\nset d}$ such that $V_a\cap\ker\pr i=\zr i(V_{a+e_i})$
for all $a\in\Z^{\nset d}$ and $i\in\nset d$, and such that for every $B\subseteq\nset d$, $B\in\bases Q$
if and only if $\pr B|_{V_a}$ is bijective for some $a$, the number $p$ does not divide $N$.
\end{enumerate}
\end{proposition}

Part (b) assumes neither the Frobenius condition of \cref{def:flock}(b) nor a constant dimension, and
applies to $M$ and to $\dual M$ alike. For $N=1$ the matroid has $47$ points and
$\Hch M=(\varnothing,\PP,\PP,\PP)$; this differs from the $102$-point case $C=\varnothing$ of
\cref{thm:main}, where the last three entries are empty.

The matroid $M$ is the image of the matroid of a gate system in the sense of \cref{lem:gates}. Its
additions force $N(Y_0-X_0)$ to equal the unit, and for every name other than the unit three ordered
products with fresh labels make commuting coordinates impossible; so the linear characteristic set is
empty, every valuation gives all ordinary names the same line difference, and \cref{lem:addition}
applies at that single weight.

Let $n\in\N$ and $N=n+1$. The \emph{ordinary names} are $u$, $X_i$ and $Y_i$ $(0\le i\le n)$, $S_i$ and
$P_i$ $(1\le i\le n)$ and $T_i$ $(0\le i<n)$; we put $P_0=Y_0$ and $T_n=X_n$. For every ordinary name
$x\ne u$ there are four further labels $A_x,B_x,C_x,D_x$. The gate system $G_N$ has unit $u$, the
$4n+1$ additions consisting of the star, prefix and suffix equations and one final equation,
\[
Y_i+X_0=S_i,\quad Y_0+X_i=S_i,\quad P_{i-1}+Y_i=P_i\quad(1\le i\le n),\qquad
T_{i+1}+X_i=T_i\quad(0\le i<n),\qquad u+T_0=P_n,
\]
and, for every ordinary name $x\ne u$, the three ordered products
\begin{equation}\label{eq:commutator}
A_xB_x=C_x,\qquad B_xA_x=D_x,\qquad xD_x=C_x .
\end{equation}

\begin{proof}[Proof of \cref{prop:reciprocal}]
Let $n=N-1$, so that $d=116n+47$.

Step 1 (the configuration). The symbols $u$, $X_i$, $Y_i$, $S_i$, $P_i$ $(i\ge1)$ and $T_i$ $(i<n)$ are
distinct, so each addition has a sum different from both summands; for $n=0$ the only addition is
$u+X_0=Y_0$. In \eqref{eq:commutator} the four labels are fresh and $x\ne u$, so no factor of a product
is $u$ or the product, and $G_N$ is admissible. By \cref{lem:gates} the points are $U$, $V$, one point
for each label, four private points for each addition and five for each product. There are $5n+2$
ordinary names other than $u$, each with four further labels and three products, so the number of
points is
\[
3+5(5n+2)+4(4n+1)+15(5n+2)=116n+47 .
\]
Fix a bijection $e_N$ of this set onto $\nset d$ and let $M$ be the image of the matroid of $G_N$.
There is a private point, as $4n+1\ge1$, so by \cref{lem:gates} the matroid of $G_N$ has full ground and
is simple of rank three, and so has $M$. Suppose that vectors over a field $K$ of any characteristic
realise $M$, hence, after composing with $e_N$, the matroid of $G_N$. By \cref{lem:gates} there is an
injective map $c$ from the labels to $K\setminus\{0\}$ with $c(u)=1$ and $c(z)=c(x)c(y)$ for every
product $xy=z$. For $x=X_0$, \eqref{eq:commutator} gives $c(C_x)=c(A_x)c(B_x)=c(B_x)c(A_x)=c(D_x)$, so
$C_x=D_x$, which is false. Hence $\Lch M=\varnothing$.

Step 2 (the additions). Let $G$ be an additive commutative group and $v$ a map from the ordinary names
to $G$ with $v(z)=v(x)+v(y)$ for every addition $x+y=z$; we show $N\bigl(v(Y_0)-v(X_0)\bigr)=v(u)$. Put
$\delta=v(Y_0)-v(X_0)$. The two star equations give $v(Y_i)-v(X_i)=\delta$ for $1\le i\le n$, hence for
$0\le i\le n$. We show $v(P_i)+v(T_i)-v(X_i)=v(T_0)+(i+1)\delta$ for $0\le i\le n$. For $i=0$ the left side
is $v(Y_0)+v(T_0)-v(X_0)$. If it holds for $i<n$, the prefix equation $v(P_{i+1})=v(P_i)+v(Y_{i+1})$ and the
suffix equation $v(T_i)=v(T_{i+1})+v(X_i)$ give
\[
v(P_{i+1})+v(T_{i+1})-v(X_{i+1})=v(P_i)+v(T_i)-v(X_i)+v(Y_{i+1})-v(X_{i+1})=v(T_0)+(i+2)\delta .
\]
At $i=n$, where $T_n=X_n$, this reads $v(P_n)=v(T_0)+N\delta$, and the final equation
$v(P_n)=v(u)+v(T_0)$ gives $N\delta=v(u)$.

Step 3 (the line differences). Let $R$ be an additive commutative group with a linear order, $\nu$ an
$R$-valued matroid valuation of the matroid of $G_N$ and $o$ a private point; we show $d_x(o)=d_u(o)$
for every ordinary name $x$, with the line differences of \cref{lem:line-weights}. Put
$w(x)=d_x(o)-d_u(o)$ for every label $x$. By the product rule of \cref{lem:line-weights},
$w(z)=w(x)+w(y)$ for every product $xy=z$. For an ordinary name $x\ne u$, \eqref{eq:commutator} gives
$w(C_x)=w(A_x)+w(B_x)=w(D_x)$ and $w(C_x)=w(x)+w(D_x)$, so $w(x)=0$; and $w(u)=0$.

Weak exclusion, part (b). Let $Q$, $p$, $K$ and $V$ be as in (b). For every $a$ there is
$B\subseteq\nset d$ with $\pr B|_{V_a}$ bijective by \ref{fact:rows} of \cref{sec:defs}; by hypothesis
$B\in\bases Q$, so $\dim V_a=\card B$ is the rank of $Q$. So the support hypothesis supplies the
constant dimension, and with the step condition assumed in (b) the family $V$ is compatible of
dimension the rank of $Q$ in the sense of \cref{def:flock}(a). If $Q=\dual M$, then $\dual M$ has full
ground and its dual is $M$, so by \cref{lem:dual-flock}(a) and (c), applied to $\dual M$, the family
$W_a=\orth{(V_{-a})}$ is compatible of dimension $3$ and $B\in\bases M$ if and only if $\pr B|_{W_a}$ is
bijective for some $a$. It therefore suffices to treat a family $V$ over $K$, compatible of dimension
$3$, with support $M$. Composing with $e_N$, regard $V$ as indexed by the points of $G_N$; it is then
compatible with support the matroid of $G_N$. Let $\nu$ be its flock valuation (\cref{sec:exchange}),
a matroid valuation of that matroid by \cref{prop:integral-valuation}(b), let $o$ be a private point
and $e=d_u(o)$. By Step 3 the three names of every addition have line difference $e$, so
\cref{lem:addition} gives a map $c$ from the ordinary names to $K$ with $c(x)\ne0$ whenever
$d_x(o)=e$, in particular $c(u)\ne0$, and $c(z)=c(x)+c(y)$ for every addition $x+y=z$. By Step 2 with
$G=K$, $N\bigl(c(Y_0)-c(X_0)\bigr)=c(u)\ne0$, so $N\cdot1_K\ne0$ and $p\nmid N$.

Upper inclusions. As $0\notin\Lch M$, \ref{fact:zero} gives $0\notin\Ach M$ and, by full ground,
$0\notin\Ach{\dual M}$; so all three sets consist of primes. A prime $p\in\Fch M$ has a Frobenius flock
with support $M$ over a field of characteristic $p$, which is compatible, so $p\nmid N$ by (b). A prime
$p\in\Ach M$ lies in $\Fch M$ by \cref{prop:twisted}. For a prime $p\in\Ach{\dual M}$,
\cref{lem:dual-flock}(d) gives a compatible family over a field of characteristic $p$ with support $M$,
and (b) gives $p\nmid N$. Hence $\Ach M$, $\Ach{\dual M}$ and $\Fch M$ are contained in $S_N$.

Lower inclusions. Let $p\in S_N$, let $t_0,t_1,\dots$ be independent indeterminates and let $k$ be an
algebraic closure of $\F_p(t_0,t_1,\dots)$; $N$ is invertible in $\F_p$. To each ordinary name $x$
attach a support $\Sigma_x\subseteq\{0,\dots,n\}$ and an offset $m_x\in\N$:
\[
\begin{array}{c|cccccc}
x & u & X_i & Y_i & S_i & P_i & T_i\\\hline
\Sigma_x & \varnothing & \{i\} & \{i\} & \{0,i\} & \{0,\dots,i\} & \{i,\dots,n\}\\
m_x & N & 0 & 1 & 1 & i+1 & 0
\end{array}
\]
which agrees with $P_0=Y_0$ and $T_n=X_n$, and put $c_x=\sum_{i\in\Sigma_x}t_i+m_xN^{-1}\in k$. In every
addition $x+y=z$ the supports of $x$ and $y$ are disjoint with union $\Sigma_z$ and $m_x+m_y=m_z$; for the
final equation $N+0=n+1$. So $c_z=c_x+c_y$, and $c_u=1$. As the $t_i$ are algebraically independent,
$c_x=c_y$ holds if and only if $\Sigma_x=\Sigma_y$ and $p\mid m_x-m_y$. Distinct names with equal supports
are $X_i,Y_i$ (offsets $0,1$); $S_1,P_1$ (offsets $1,2$); $P_n,T_0$ for $n\ge1$ (offsets $N,0$); and for $n=1$ also
$S_1,T_0$ (offsets $1,0$). The differences are $\pm1$ or $\pm N$, prime to $p$, so $x\mapsto c_x$ is
injective. Moreover $c_x\ne0$, since $u$ is the only name with empty support and $p\nmid N$; and
$c_x\ne1=c_u$ for $x\ne u$.

Now assign to each label a pair in $\N\times(k\setminus\{0\})$. An ordinary name $x$ receives $(0,c_x)$.
Enumerate the ordinary names other than $u$ as $x_0,\dots,x_{5n+1}$. For $x=x_j$ put $q=p^{3j+1}$, choose
$\beta_x\in k$ with $\beta_x^{q-1}=c_x$, possible as $k$ is algebraically closed and $q>1$, so that
$\beta_x\ne0$ and $\beta_x^q=c_x\beta_x$, and assign
\[
A_x\mapsto(3j+1,1),\qquad B_x\mapsto(3j+2,\beta_x),\qquad C_x\mapsto(6j+3,\beta_x^q),\qquad
D_x\mapsto(6j+3,\beta_x).
\]
With the product $(n_x,c)\cdot(n_y,c')=(n_x+n_y,\,c\,c'^{p^{n_x}})$ of a monomial solution
(\cref{sec:skew}), the three ordered products \eqref{eq:commutator} hold:
\[
A_xB_x=(6j+3,\beta_x^{q})=C_x,\qquad B_xA_x=(6j+3,\beta_x)=D_x,\qquad
xD_x=(6j+3,c_x\beta_x)=C_x .
\]
Every addition has three names of degree $0$ whose coefficients add, and $u$ receives $(0,1)$. The
pairs are distinct: ordinary names have degree $0$ and distinct coefficients; the degrees $3j+1$,
$3j+2$ and $6j+3$ are positive, lie in different classes modulo $3$ and determine $j$; and
$\beta_x^q=c_x\beta_x\ne\beta_x$ as $c_x\ne1$ and $\beta_x\ne0$. As $G_N$ is admissible by Step 1,
\cref{prop:skew-rows}(c) with $\beta=e_N$ applies over $k$ and gives $p\in\Ach M\cap\Ach{\dual M}\cap\Fch M$.

Together with $\Lch M=\varnothing$ this is $\Hch M=(\varnothing,S_N,S_N,S_N)$, which is (a); (b) was
shown first.
\end{proof}

\section{Two cycles and divisibility}\label{sec:prism}

\subsection{The prism}\label{sec:prism-def}

Fix $N,\ell\in\N$, put $m=4N+8$, read indices $i\in\nset m$ modulo $m$, write $\sigma_i=(-1)^i$
and let $D_N=\{4,8,\dots,4N\}$ be the set of \emph{missing} positions. The \emph{word} $s_\ell$ in
the letters $\mathsf d$ (doubling) and $\mathsf a$ (successor) is empty for $\ell\le1$, and for
$\ell\ge2$ it is $s_{\fl{\ell/2}}$ followed by $\mathsf d$ and then, if $\ell$ is odd, by
$\mathsf a$. Write $s_\ell=\lambda_0\cdots\lambda_{h-1}$ with letters
$\lambda_k\in\{\mathsf d,\mathsf a\}$ and $h=\card{s_\ell}$. The \emph{exponent} of a word is the
result of applying to $1$, in the order of its letters, $e\mapsto2e$ for each $\mathsf d$ and
$e\mapsto e+1$ for each $\mathsf a$.

The point set $\Pts N\ell$ consists of distinct points $P,A,B,O,U$; the \emph{rungs} $r_i$ for
$i\in\nset m\setminus D_N$; the \emph{edges} $e_{ci}$ for $c\in\{0,1\}$, $i\in\nset m$; the
\emph{bases} $b_0,b_1$; and, for each \emph{parameter} $q$ in
$\Par N=\{r_i:i\notin D_N,\ i\ne1\}\cup\{b_0,b_1\}$, the $\tsub h1$ \emph{power points}
$\omega_{qk}$, $0\le k<h-1$, and the \emph{gate points} $g^{qk}_0,\dots,g^{qk}_4$, $k\in\nset h$.
Put $x_{ci}=r_i$ for $i\notin D_N$, and $x_{0i}=U$, $x_{1i}=A$ for $i\in D_N$. If $h=0$, a chain
has no steps. If $h>0$, the \emph{chain} of $q$ has at the step $k\in\nset h$ the first input
$u_k$, the second input $v_k$ and the output $w_k$, where $u_0=q$ and $u_k=w_{k-1}$ for $k\ge1$,
$v_k=u_k$ if $\lambda_k=\mathsf d$ and $v_k=q$ if $\lambda_k=\mathsf a$, $w_k=\omega_{qk}$ for
$k<h-1$, and the final output is $w_{h-1}=U$. The \emph{listed lines} are
\begin{itemize}
\item the \emph{pencils} $X=\{P,A,U\}\cup\{r_i\}\cup\{b_0,b_1\}\cup\{\omega_{qk}\}$,
$Y=\{P,B\}\cup\{e_{ci}:i\text{ even}\}$ and $Z=\{P,O\}\cup\{e_{ci}:i\text{ odd}\}$;
\item $\{A,B,O\}$, the \emph{vertex lines} $\{x_{ci},e_{c,i-1},e_{ci}\}$ for all $c,i$, and the
\emph{transfer lines} $\{b_c,e_{c0},O\}$ for $c\in\{0,1\}$;
\item for each $q\in\Par N$ and $k\in\nset h$, with $g_j=g^{qk}_j$, $u=u_k$, $v=v_k$, $w=w_k$, the
six \emph{gate lines}
\[
\{g_0,g_1,g_2,A\},\quad\{g_0,g_3,g_4,P\},\quad\{g_1,g_3,U\},\quad\{g_2,g_3,u\},\quad\{g_1,g_4,v\},
\quad\{g_2,g_4,w\}.
\]
\end{itemize}
The six gate lines of a step are the lines of a product gate of \cref{tab:gates}, with
$g_0,\dots,g_4$ as its private points and $A,P,U,u,v,w$ as the ends of the lines on the private
index sets $012,034,13,23,14,24$; the pencil $X$ is the common line, $A$ and $P$ take the places of
its points $U$ and $V$, the point $U$ of the prism is the unit $\mathbf u$, and the step is the ordered product $uv=w$.

The matroid $\prism N\ell$ on $\Pts N\ell$ has as independent sets the sets of at most two points
and the three-element sets contained in no listed line; it is a matroid by \cref{lem:prism}. A point
of a pencil other than $P$ lies on that \emph{punctured} pencil. A map $t$ from $\Pts N\ell$ to an
additive commutative group satisfies the \emph{cycle equations} if
\[
\sigma_it(x_{ci})=t(e_{c,i-1})-t(e_{ci})\qquad(c\in\{0,1\},\ i\in\nset m).
\]
Two diagrams summarise the construction for $N\ge2$: the labels of the two cycles, which differ
exactly at the missing positions, and the chain of a parameter $q$ for $h>0$,
\[
\begin{gathered}
\begin{array}{c|ccccccccc}
i&0&1&2&3&4&5&\cdots&4N&4N+1\ \cdots\ m-1\\\hline
x_{0i}&r_0&r_1&r_2&r_3&U&r_5&\cdots&U&r_{4N+1}\ \cdots\ r_{m-1}\\
x_{1i}&r_0&r_1&r_2&r_3&A&r_5&\cdots&A&r_{4N+1}\ \cdots\ r_{m-1}
\end{array}\\[1ex]
u_0=q,\qquad u_k\xrightarrow{\ \lambda_k\ }w_k,\qquad u_{k+1}=w_k\ (k+1<h),\qquad w_{h-1}=U,\qquad
v_k\in\{u_k,q\}.
\end{gathered}
\]
In the difference of the cycle equations of the two cycles the ordinary positions cancel and each
missing one leaves $t(U)-t(A)$, which gives the divisibility in \cref{prop:bases}.

Three concurrent lines carrying an additive relation on transversal triples, cycles of such
relations that telescope, copying an index before a doubling, and independent tags against extra
incidences occur in the Lean construction of K$\Lambda$RMA Research \cite[\S\S B, 6--7]{Karma2026}, whose
characteristic-set results concern linear representations. Alternating signed cycles in which repeated padding
labels cancel, with a short-arc argument separating heights, occur in the multilinear setting of
Ganz \cite[\S\S 4.2--4.3, pp.~11--12]{Ganz2026}.

\begin{lemma}\label{lem:prism}
Let $N,\ell\in\N$.
\begin{enumerate}[label=(\roman*)]
\item If $\ell\ge1$, the exponent of $s_\ell$ is $\ell$. If $\ell\ge2$, then $h\ge1$.
\item Two distinct points of $\Pts N\ell$ lie on at most one listed line. $\prism N\ell$ is a
matroid with full ground that is simple of rank three, and a set of three distinct points is a basis
if and only if no listed line contains it.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By strong induction on $\ell$: for $\ell=1$ the empty word has exponent one; for $\ell\ge2$ the
exponent of $s_{\fl{\ell/2}}$ is $\fl{\ell/2}\ge1$, and doubling, then adding one for odd $\ell$,
gives $\ell$; and $s_\ell$ contains $\mathsf d$.

(ii) The argument in the proof of \cref{lem:gates}(i) applies to any lines in a finite set meeting
pairwise in at most one point: the sets of at most two points and the triples in no line form a
matroid with full ground, and if some triple lies in no line, the matroid is simple of rank three
and its bases are the triples in no line. So it remains to recover a listed line from two of its
points and to give a triple in no listed line. Predecessor and successor are inverse
permutations of $\nset m$ changing parity, also across the seam as $m$ is even, with $i-1\ne i+1$;
missing positions are even with nonmissing neighbours. So the pencils meet only in $P$; $\{A,B,O\}$,
the vertex and the transfer lines meet each punctured pencil at most once; two successive edges of a
cycle determine their vertex; and the labels $x_{ci}\ne x_{c,i+1}$ of $e_{ci}$ differ, as at most
one of $i,i+1$ is missing. A gate line meets a nongate line, or a line of another gate, only at
its point on $X$. Within a gate the ten pairs of gate points are covered once: the three pairs in
$\{g_0,g_1,g_2\}$ by the line through $A$, the three in $\{g_0,g_3,g_4\}$ by the line through
$P$, and the four cross-pairs $\{g_1,g_3\},\{g_2,g_3\},\{g_1,g_4\},\{g_2,g_4\}$ by the lines
through $U,u,v,w$. A gate point and a point of $X$ lie on at most one common line, since the
points of $X$ on the lines through $g_0,g_1,g_2,g_3,g_4$ are $\{A,P\}$, $\{A,U,v\}$,
$\{A,u,w\}$, $\{P,U,u\}$ and $\{P,v,w\}$. In each of these five sets the listed points are pairwise
distinct, as the inputs are parameters or power points, so they avoid $P,A,U$, and the output avoids
$P,A$ and both inputs. Coincidences across different sets occur only on disjoint cross-pairs: $u=v$
on $\{g_2,g_3\},\{g_1,g_4\}$ and $w=U$ on $\{g_1,g_3\},\{g_2,g_4\}$. Finally the only line through $P,A$ is
$X\not\ni B$, so $\{P,A,B\}$ lies in no listed line.
\end{proof}

\subsection{The prescribed bases}

\begin{proposition}\label{prop:bases}
Let $N,\ell\in\N$ and let $\fD$ be the set of the triples
\[
\{P,B,A\},\ \{U,B,A\},\ \{P,B,U\},\ \{P,B,O\},\ \{P,A,O\},\ \{P,B,x_{ci}\},\ \{P,A,e_{ci}\},\
\{P,B,e_{cj}\}
\]
of points of $\Pts N\ell$, for $c\in\{0,1\}$, $i\in\nset m$ and odd $j\in\nset m$.
\begin{enumerate}[label=(\roman*)]
\item $\fD\subseteq\bases{\prism N\ell}$. If $S$ is a set of subsets of $\Pts N\ell$ with
$\fD\subseteq S\subseteq\bases{\prism N\ell}$, then every $p\in\Lb S$ divides $N$, and $p$ is prime
if $N\ne0$. In particular $\Lch{\prism N\ell}\subseteq\CN N$ if $N\ne0$.
\item If $\ell\ge2$, then for every linearly ordered abelian group $R$ and every $R$-valued matroid
valuation $\nu$ of $\prism N\ell$ there is $a\colon\Pts N\ell\to R$ with
$\fD\subseteq\init{\prism N\ell}\nu a$.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof of \cref{prop:bases}(i)]
Two points on different punctured pencils form a basis with $P$, since by \cref{lem:prism}(ii) the
only line through $P$ and one of them is its pencil, which misses the other. As $A,U,x_{ci}\in X$,
$B$ and the even edges lie in $Y$ and $O$ and the odd edges in $Z$, this covers every member of
$\fD$ except $\{U,B,A\}$, which is a basis because the only line through $U$ and $A$ is
$X\not\ni B$. (In Lean this inclusion is \texttt{hasPrismBases\_isBase} read through
\texttt{hasPrismBases\_iff}, the divisibility and primality in (i) and all of (ii) are
\texttt{cor\_prism\_bases}, and the last assertion of (i) is
\texttt{linearCharacteristicSet\_prismMatroid\_subset}.)

Let $p\in\Lb S$, given by a field $L$ with $\chr L=p$ and $u\colon\Pts N\ell\to L^k$, and let
$W=W(u)$. By \ref{fact:rows} of \cref{sec:defs} a set $T$ lies in $S$ if and only if $\pr T|_W$ is bijective. As
$\{P,A,B\}\in S$ there are $w_P,w_A,w_B\in W$ whose restrictions to $\{P,A,B\}$ are the indicator
functions of $P,A,B$; put $v_x=(w_P(x),w_A(x),w_B(x))\in L^3$. Every $w\in W$ equals
$w(P)w_P+w(A)w_A+w(B)w_B$, both lying in $W$ and agreeing on $\{P,A,B\}$, so $W=W(v)$, and
$v_P,v_A,v_B$ are the unit vectors. Three linearly independent vectors span $L^3$, so \ref{fact:rows} gives, for
distinct $a,b,c$,
\[
\{a,b,c\}\in S\iff\det(v_a,v_b,v_c)\ne0.
\]
Since $S\subseteq\bases{\prism N\ell}$, the determinant vanishes on every triple of distinct points
of a listed line (\cref{lem:prism}(ii)). Write $v_x=(x_0,x_1,x_2)$ for a point $x$, and likewise
$y_j$, $z_j$, $O_j$, $U_j$. Then $\det(v_P,v_B,v_x)=-x_1$ and $\det(v_P,v_A,v_x)=x_2$, so
$\{P,B,x\}\in S$ gives $x_1\ne0$ and $\{P,A,x\}\in S$ gives $x_2\ne0$. Put
$t(y)=(y_0/y_2)(O_2/O_1)$ for $y\in Y$ and $t(x)=x_0/x_1$ otherwise, with $c/0=0$. The
denominators used below are nonzero by the following members of $\fD$: $O_1$ by $\{P,B,O\}$, $U_1$
by $\{P,B,U\}$, $(x_{ci})_1$ by $\{P,B,x_{ci}\}$, the second coordinate of an odd edge by
$\{P,B,e_{cj}\}$ and the third coordinate of any edge by $\{P,A,e_{ci}\}$. As
$\det(v_U,v_B,v_A)=-U_0$ and $\{U,B,A\}\in\fD$, also $U_0\ne0$, so $t(U)=U_0/U_1\ne0=t(A)$.

Let $x,y,z$ be points of the punctured pencils $X,Y,Z$ on a common listed line, with $y\ne B$,
$z\ne O$ and $\{P,B,x\},\{P,A,y\},\{P,B,z\}\in S$. Then $x_1,y_2,z_1,O_1\ne0$. Further $x_2=0$,
trivially if $x=A$ and otherwise as $\{P,A,x\}\subseteq X$; $y_1=0$ as $\{P,B,y\}\subseteq Y$; and
$O_1z_2=O_2z_1$, since $\det(v_P,v_O,v_z)=O_1z_2-O_2z_1$ and $\{P,O,z\}\subseteq Z$. With
$x_2=y_1=0$,
\[
0=\det(v_x,v_y,v_z)=x_1y_2z_0-x_0y_2z_1-x_1y_0z_2,
\]
and substituting $z_2=O_2z_1/O_1$ and dividing by $x_1y_2z_1$ gives $t(x)+t(y)=t(z)$. On the vertex
line of $(c,i)$ take $x=x_{ci}$ and for $y,z$ the even and the odd one of $e_{c,i-1},e_{ci}$; the
memberships are in $\fD$, and by the parity of $i$ this is the cycle equation at $(c,i)$.

For any map $t$ satisfying the cycle equations in an additive commutative group, put
$f(i)=t(e_{0i})-t(e_{1i})$. Subtracting the equations for $c=1$ from those for $c=0$ gives
$f(i-1)-f(i)=\sigma_i\bigl(t(x_{0i})-t(x_{1i})\bigr)$, which is $0$ for $i\notin D_N$ and
$t(U)-t(A)$ for the even $i\in D_N$. Summing over $i\in\nset m$, the left side vanishes because
$i\mapsto i-1$ permutes $\nset m$, and $\card{D_N}=N$; hence $N(t(U)-t(A))=0$.

In $L$, as $t(U)\ne t(A)$, this gives $N=0$ in $L$, that is $p\mid N$. If $N\ne0$, then $p\ne0$, and
$p=\chr L\in\{0\}\cup\PP$ is prime. Finally, for $N\ne0$ take $S=\bases{\prism N\ell}$, which
contains $\fD$; as $\prism N\ell$ has full ground, $\Lb S=\Lch{\prism N\ell}$ by the remark after
\cref{def:valuation}, so $\Lch{\prism N\ell}\subseteq\CN N$.
\end{proof}

\subsection{Retaining prescribed bases}\label{sec:retain}

This subsection proves \cref{prop:bases}(ii). The weight comes from \cref{lem:translation} at the frame
$B_0=\{P,B,A\}$, with $d$ vanishing off $\{A,B\}$: the frame stays a minimiser, and a replacement
$B_0-i+j$ becomes a tie as soon as a prescribed value $t_j$ is at most $\nu(B_0-i'+j)+d_{i'}$ for every
allowed replacement $B_0-i'+j$ and equal to it at $i$. The work is to choose $t$ on the three lines
through $P$ so that these lower bounds hold for every valuation. The gates of the chains, read through
the exchange calculation shared with \cref{lem:line-weights}, force them at the parameters, and
the cycles carry them from the parameters to the edges.

\begin{proof}[Proof of \cref{prop:bases}(ii)]
Let $\ell\ge2$, $M=\prism N\ell$, let $\nu$ be an $R$-valued matroid valuation of $M$ and write
$\vb{xyz}=\nu(\{x,y,z\})$. Three points of one line of the prism do not form a basis; if $x\ne y$ lie
on a line $L$ and $z\notin L$, then $\{x,y,z\}$ is a basis, since by \cref{lem:prism} $L$ is the only
line through $x$ and $y$. Every triple below called a basis without comment is of this second kind.

Step 1 (two forced exchanges). Let $u,v,x$ be distinct with $\{u,v,x\}\notin\bases M$, and let
$d,d'\notin\{u,v,x\}$ with $\{d,u,x\},\{d,v,x\},\{d',u,x\},\{d',v,x\}\in\bases M$. Exchanging $u$ from
$\{d,u,x\}$ against $\{d',v,x\}$ cannot use $d'$, which would give $\{u,v,x\}$, so it uses $v$ and
$\vb{dvx}+\vb{d'ux}\le\vb{dux}+\vb{d'vx}$. With $d,d'$ interchanged,
\[
\vb{dux}-\vb{dvx}=\vb{d'ux}-\vb{d'vx}.\tag{E}
\]
Next let $r,s,t$ be distinct points outside $\{c,c'\}$ and $e\notin\{r,s,t\}$, with
$\{r,c,c'\},\{s,c,c'\},\{e,s,t\},\{e,r,t\}\in\bases M$ and $\{t,c,c'\},\{r,s,t\}\notin\bases M$. The
argument for the second identity in the proof of \cref{lem:line-weights}(a), which uses only these
conditions (exchanging $r$ from $\{r,c,c'\}$ against $\{e,s,t\}$ can use only $s$, and symmetrically),
gives
\[
\vb{rcc'}+\vb{est}=\vb{scc'}+\vb{ert}.\tag{T}
\]
Steps 1 to 3 use only the linear order of $R$; its compatibility with addition enters in Steps 4 to 6.

Step 2 (the differences). For $x\in X\setminus\{P,A\}$ put $D(x)=\vb{BAx}-\vb{BPx}$ and
$\Theta(x)=D(x)-D(U)$. If $o\notin X$, then (E) for $(d,d',u,v)=(o,B,A,P)$, with $\{A,P,x\}\subseteq X$,
gives
\[
\vb{xoA}-\vb{xoP}=D(x).\tag{D}
\]

Step 3 (one gate). Fix $q\in\Par N$ and a step of its chain, with gate points $g_0,\dots,g_4$, inputs
$u,v$ and output $w$. Put $o=g_0$, let $a\in\{g_1,g_2\}$ and $b\in\{g_3,g_4\}$, and let $x$ be the
third point of the line through $a$ and $b$; thus $x\in\{U,u,v,w\}\subseteq X\setminus\{P,A\}$, as the
inputs avoid $P,A,U$ and the output avoids $P,A$. We apply (T) with $e=B$ and $(c,c',r,s,t)$ equal to
$(A,P,a,b,x)$, $(o,P,a,x,b)$ and $(o,A,b,x,a)$. The triples outside $\bases M$ are $\{a,b,x\}$ and,
respectively, $\{x,A,P\}\subseteq X$, $\{b,o,P\}$ on the line $g_0g_3g_4P$ and $\{a,o,A\}$ on the line
$g_0g_1g_2A$; the four required bases in each application are bases, as $a,b,o\notin X$, these two
lines meet only in $g_0$, no listed line contains $o$ and $x$, and $B$, which lies only on $Y$ and
$\{A,B,O\}$, is on none of the lines through two of $a,b,o,x$. We obtain
\[
\vb{aAP}+\vb{Bbx}=\vb{bAP}+\vb{Bax},\quad
\vb{aoP}+\vb{Bbx}=\vb{xoP}+\vb{Bab},\quad
\vb{boA}+\vb{Bax}=\vb{xoA}+\vb{Bab}.
\]
Subtracting the second identity from the third, then using the first and (D),
\[
D(x)=\beta_b-\alpha_a,\qquad \beta_b=\vb{boA}-\vb{bAP},\quad \alpha_a=\vb{aoP}-\vb{aAP}.
\]
This is the cross-pair calculation of the proof of \cref{lem:line-weights}(a) for the product gate
described after the listed lines in \cref{sec:prism-def}. The pairs
$(g_1,g_3),(g_2,g_3),(g_1,g_4),(g_2,g_4)$ are joined to $U,u,v,w$ respectively, so
$D(U)=\beta_{g_3}-\alpha_{g_1}$, $D(u)=\beta_{g_3}-\alpha_{g_2}$, $D(v)=\beta_{g_4}-\alpha_{g_1}$ and
$D(w)=\beta_{g_4}-\alpha_{g_2}$. Hence $D(w)+D(U)=D(u)+D(v)$, that is $\Theta(w)=\Theta(u)+\Theta(v)$. This holds also when $u=v$ or $w=U$, since each
cross-pair is treated separately.

Step 4 (parameters). Let $h$ be the length of the word $s_\ell$ and $\eta_k$ the exponent of its
first $k$ letters, so $\eta_0=1$, and $\eta_{k+1}$ is $2\eta_k$ or $\eta_k+1$ according as the letter
of step $k$ is $\mathsf d$ or $\mathsf a$. By induction on $k$ the output $w_k$ of step $k$ of the chain of $q$
satisfies $\Theta(w_k)=\eta_{k+1}\Theta(q)$: the first input is $q$ for $k=0$ and $w_{k-1}$ otherwise, so it has
weight $\eta_k\Theta(q)$, and the second input equals the first for a doubling and is $q$ for a successor.
As $\ell\ge2$, $h\ge1$, the last output is $U$ and $\eta_h=\ell$ by \cref{lem:prism}, so
$\ell \Theta(q)=\Theta(U)=0$. Here the order enters: if $\Theta(q)>0$ then $\ell \Theta(q)\ge \Theta(q)>0$, and similarly
if $\Theta(q)<0$, so $R$ has no torsion and no division by $\ell$ is needed; hence
$\Theta(q)=0$, that is $D(q)=D(U)$, for every $q\in\Par N$.

Step 5 (bounds). Put $\delta=D(U)$ and $\epsilon=\vb{PBO}-\vb{PAO}+\delta$, and for $x\ne P$ let
$t_x=\vb{PAx}+\epsilon$ if $x\in Y$ and $t_x=\vb{PBx}+\delta$ otherwise. Call $x$ \emph{bounded} if
$t_x\le\vb{xBA}$ whenever $\{x,B,A\}\in\bases M$. Any two of the lines $X,Y,Z$ meet only in $P$. Let
$L_1,L_2,L_3$ be these three lines in some order, $x,x'\in L_1$, $y\in L_2$, $z\in L_3$, all
different from $P$. Then
\[
\vb{Pxz}-\vb{Pxy}=\vb{Px'z}-\vb{Px'y},
\]
trivially if $x=x'$, and otherwise by (E) for $(d,d',u,v)=(z,y,x,x')$ with third point $P$, as
$\{x,x',P\}\subseteq L_1$. For $z\in Z\setminus\{P\}$ this identity with $(x,x',y,z)=(z,O,A,B)$ gives
$\vb{PBz}-\vb{PAz}=\vb{PBO}-\vb{PAO}$, so $t_z=\vb{PAz}+\epsilon$ also on $Z$. For $x,y,z$ on
$X,Y,Z$ respectively, different from $P$, the identity on $Y$ with $y,B$ and on $X$ with $x,A$, together
with the formula for $t$ on $Z$, gives
\[
t_x+\vb{Pyz}=t_y+\vb{Pxz}=t_z+\vb{Pxy}.\tag{S}
\]
If moreover $x,y,z$ lie on a common line, two of them bounded imply the third bounded. Say $y,z$ are
bounded and $\{x,B,A\}\in\bases M$. Exchanging $x$ from $\{x,B,A\}$ against the basis $\{P,y,z\}$
cannot use $P$, since $\{x,y,z\}\notin\bases M$. If it uses $y$, then $\{y,B,A\}\in\bases M$ and by (S)
\[
t_x+\vb{Pyz}=t_y+\vb{Pxz}\le\vb{yBA}+\vb{Pxz}\le\vb{xBA}+\vb{Pyz},
\]
so $t_x\le\vb{xBA}$; the case of $z$ is the same, and so are the other two implications.

Now $A$ is bounded since $\{A,B\}$ has two elements, and $O$ since $O,B,A$ lie on the line $ABO$. For
$x\in X\setminus\{P,A\}$ we have $t_x=\vb{PBx}+D(U)=\vb{xBA}-\Theta(x)$, so $U$ and, by Step 4, every
parameter is bounded with $t_x=\vb{xBA}$. The line through $b_c\in X$, $e_{c0}\in Y$ and $O\in Z$
makes $e_{c0}$ bounded. Each line $x_{ci}e_{c,i-1}e_{ci}$ has $x_{ci}\in X$ and one edge on each of $Y$
and $Z$, by parity, so any two of its three points bounded give the third. For $i\ne1$ the label
$x_{ci}$ is bounded: it is $U$ or $A$ if $i\in D_N$, and otherwise the rung $r_i$, a parameter. In each
cycle, vertex $0$, whose label is the parameter $r_0$ as $0\notin D_N$, gives $e_{c,m-1}$, and then for $j=m-2,\dots,1$ vertex $j+1\ge2$ gives $e_{cj}$. So
all edges are bounded, and vertex $i$ of cycle $0$ then bounds every rung $r_i$, including $r_1$.

Step 6 (the weight). Apply \cref{lem:translation} to $M$, $B_0=\{P,B,A\}$, a basis as $A\notin Y$,
with $d_A=\delta$, $d_B=\epsilon$, $d_x=0$ for all other $x$, and the bounds $t$ above (any $t_P$). We check each allowed replacement. Let
$x\notin B_0$ be a bounded point of $X$, $Y$ or $Z$. Removing $P$ ($d_P=0$) gives $\{x,B,A\}$; if it is a
basis, then $t_x\le\vb{xBA}$ as $x$ is bounded, and otherwise this removal imposes no condition (for
instance at $x=O$, as $\{A,B,O\}$ is a listed line). Removing $B$ gives $\{P,A,x\}$, a basis only if $x\notin X$, and then
$t_x=\vb{PAx}+\epsilon$ by definition on $Y$ and by the formula on $Z$; removing $A$ gives $\{P,B,x\}$, a basis only if $x\notin Y$, and then
$t_x=\vb{PBx}+\delta$. So the hypothesis of the lemma holds at $x$, and its ties give
$\{P,B,x\}\in\init M\nu a$ for bounded $x\in(X\cup Z)\setminus\{P,A\}$, $\{P,A,x\}\in\init M\nu a$ for
bounded $x\in(Y\cup Z)\setminus\{P,B\}$, and $\{U,B,A\}\in\init M\nu a$ from $t_U=\vb{UBA}$. With
$B_0\in\init M\nu a$ this yields every member of $\fD$: $\{P,B,U\}$, $\{P,B,O\}$, $\{P,B,x_{ci}\}$ (equal
to $B_0$ if $x_{ci}=A$) and $\{P,B,e_{ci}\}$ for odd $i$ from the first family, and $\{P,A,O\}$ and
$\{P,A,e_{ci}\}$ from the second.
\end{proof}

\section{Choosing the parameters}\label{sec:roots}

We give the points of $\prism N\ell$ values satisfying the cycle equations of \cref{sec:prism-def} and the products of the gates, and choose the parameters among the $\ell$-th
roots of unity. With $m$, $\sigma_i$, $D_N$ and the chains as in \cref{sec:prism-def}, write
$u_{q,k},v_{q,k},w_{q,k}$ for $u_k,v_k,w_k$ in the chain of $q\in\Par N$, so $w_{q,h-1}=U$ if
$h>0$; let $\varepsilon_k$ be the exponent of the first $k$ letters of $s_\ell$.

\begin{lemma}\label{lem:flow}
Let $R$ be an additive commutative group, $t\colon\Par N\to R$ and $\theta\in R$. Put $\tau_i=\sigma_i
t_{r_i}$ for $i\notin D_N\cup\{1\}$ and $\tau_i=0$ otherwise, and for $c\in\{0,1\}$ and $i\in\nset m$
\[
d_{ci}=\tau_i-[i=1]\sum_{j\in\nset m}\tau_j+[c=0\text{ and }i\in D_N]\,\theta .
\]
Let $f=f_{t,\theta}\colon\Pts N\ell\to R$ be given by the table
\[
\begin{array}{c|ccccc}
x & U & r_i\ (i\notin D_N) & b_c & e_{ci} & \text{other points}\\\hline
f(x) & \theta & \sigma_id_{0i} & t_{b_c} & d_{c0}-t_{b_c}-\sum_{j\le i}d_{cj} & 0
\end{array}
\]
\begin{enumerate}[label=(\alph*)]
\item $f(q)=t_q$ for every $q\in\Par N$, and $f(b_c)+f(e_{c0})=0$ for $c=0,1$.
\item If $N\theta=0$, then $f$ satisfies the cycle equations.
\item Let $K$ be a field, $t\colon\Par N\to K$, and let $g_t\colon\Pts N\ell\to K$ agree with $f_{t,1}$
except that $g_t(w_{q,k})=t_q^{\varepsilon_{k+1}}$ for $q\in\Par N$ and $k<h-1$. Then $g_t(q)=t_q$ for
$q\in\Par N$; if $\chr K\mid N$, then $g_t$ satisfies the cycle equations; if $\ell\ge1$, then
$1<\varepsilon_{k+1}<\ell$ for $k<h-1$, and if moreover $t_q^\ell=1$, then
$g_t(w_{q,k})=g_t(u_{q,k})\,g_t(v_{q,k})$ for every $k<h$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $i\notin D_N\cup\{1\}$ we have $d_{0i}=\tau_i$, so $f(r_i)=\sigma_i^2t_{r_i}=t_{r_i}$; the
values at $b_c$ hold by definition, and $f(e_{c0})=d_{c0}-t_{b_c}-d_{c0}=-t_{b_c}$.

(b) Since $\card{D_N}=N$, $\sum_id_{ci}=\sum_i\tau_i-\sum_j\tau_j+[c=0]N\theta=0$. Put
$I_c(i)=\sum_{j\le i}d_{cj}$. Then $I_c(i)-I_c(i-1)=d_{ci}$ for $i\ge1$, and also for $i=0$, where
$I_c(m-1)=0$ and $I_c(0)=d_{c0}$. Hence $f(e_{c,i-1})-f(e_{ci})=d_{ci}$, and we show $f(x_{ci})=\sigma_id_{ci}$. For $i\notin D_N$, $x_{ci}=r_i$ and $d_{0i}=d_{1i}$. For $i\in D_N$, $i$ is
even and different from $1$, $\tau_i=0$, so $d_{0i}=\theta=f(U)=f(x_{0i})$ and $d_{1i}=0=f(A)=f(x_{1i})$.

(c) Off the power points $g_t=f_{t,1}$, so the first two claims are (a) and (b) with $\theta=1$, as $N\cdot1=0$ in $K$. Since $\varepsilon_{k+1}\in\{2\varepsilon_k,\varepsilon_k+1\}$ and $\varepsilon_0=1>0$, the sequence
$\varepsilon$ is strictly increasing, and $\varepsilon_h=\ell$ for $\ell\ge1$
(\cref{lem:prism}); this gives $1<\varepsilon_{k+1}<\ell$ for $k<h-1$. If $t_q^\ell=1$, then
$g_t(w_{q,k})=t_q^{\varepsilon_{k+1}}$ for all $k<h$, the case $k=h-1$ being $g_t(U)=1=t_q^\ell$.
The first input is $q$ for $k=0$ and $w_{q,k-1}$ otherwise, so $g_t(u_{q,k})=t_q^{\varepsilon_k}$. For a
doubling $v_{q,k}=u_{q,k}$ and $t_q^{\varepsilon_k}t_q^{\varepsilon_k}=t_q^{2\varepsilon_k}$; for a
successor $v_{q,k}=q$ and $t_q^{\varepsilon_k}t_q=t_q^{\varepsilon_k+1}$.
\end{proof}

The differences $g_t(x)-(g_t(z)-g_t(y))$ that \cref{sec:planes} needs to be nonzero are tested one
parameter at a time, the others being fixed. For a finite set $\iota$, $x\in K^\iota$, $i\in\iota$ and $u\in K$ let $x[i\mapsto u]$ be $x$ with coordinate $i$ replaced by $u$.
A map $F\colon K^\iota\to K$ has \emph{sparse zeros of order $\ell$} if there is $i\in\iota$ such that
for every $x\in K^\iota$, either $F(x[i\mapsto u])=0$ for at most one $u\in K$, or there are $a\in\N$
and $c,d\in K$ with $1<a<\ell$ and $u^a+cu+d=0$ for every $u\in K$ with $F(x[i\mapsto u])=0$.

\begin{lemma}\label{lem:avoidance}
Let $\ell$ be prime, $K$ a field containing a primitive $\ell$-th root of unity, and
$T=\{u\in K:u^\ell=1,\ u\ne1\}$.
\begin{enumerate}[label=(\alph*)]
\item Let $\iota$ be finite and $(Y_j)_{j\in J}$ a finite family of subsets of $K^\iota$ such that for
every $j$ the definition of sparse zeros holds with $F(x[i\mapsto u])=0$ read as $x[i\mapsto u]\in Y_j$. If $\card J\,(\fl{\sqrt{\ell-1}}+1)<\ell-1$, then some $x\in T^\iota$ lies in no
$Y_j$.
\item Let $\chr K\mid N$ and $H=\card{\Pts N\ell}$, and suppose
\begin{equation}\label{eq:avoid}
H^3\bigl(\fl{\sqrt{\ell-1}}+1\bigr)<\ell-1 .
\end{equation}
Then there is an \emph{admissible} $t$, that is, $t\in T^{\Par N}$ such that for all $x,y,z\in\Pts N\ell$ for which
$t'\mapsto g_{t'}(x)-(g_{t'}(z)-g_{t'}(y))$ on $K^{\Par N}$ has sparse zeros of order $\ell$, we have
$g_t(x)\ne g_t(z)-g_t(y)$.
\item If $\chr K\mid N$, $t\in T^{\Par N}$ is admissible and $t'\mapsto g_{t'}(x)-g_{t'}(y)$ has sparse zeros of order $\ell$, then
$g_t(x)\ne g_t(y)$.
\item For every field $F$, every $a\in\N$ with $1<a<\ell$, all $c,d\in F$ and every finite set $S$ of
$\ell$-th roots of unity in $F$ that are roots of $z^a+cz+d$, we have $\card S(\card S-1)\le\ell-1$ and
$\card S\le\fl{(1+\fl{\sqrt{4\ell-3}})/2}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(d) If $t,t'\in F$ satisfy $t^\ell=t'^\ell=1$ and $t^e=t'^e$ with $0<e<\ell$, then
$(t/t')^e=(t/t')^\ell=1$ and $\gcd(e,\ell)=1$ give $t=t'$. If $d=0$, every $t\in S$ is nonzero and
satisfies $t^{a-1}=-c$, so $\card S\le1$ by this with $e=a-1$. If $d\ne0$, let $t\ne t'$ in $S$ and
$u=t'/t$. Then $u^\ell=1$, $u\ne1$, and subtracting $u^a$ times the equation of $t$ from that of
$t'=ut$ gives
\[
c\,(u-u^a)\,t=d\,(u^a-1).
\]
Here $u^a\ne1$ by the first sentence with $e=a$, so the right side is nonzero; hence
$c(u-u^a)\ne0$ (in particular, the case $c=0$ cannot occur when there are two distinct roots), and
$u$ determines $t$ and $t'=ut$. So $(t,t')\mapsto t'/t$ is injective on the ordered pairs of distinct
elements of $S$, with values among the at most $\ell-1$ roots of $z^\ell-1$ other than $1$, and
$\card S(\card S-1)\le\ell-1$ in both cases. If $\card S=r+1$, then $(2r+1)^2=4r(r+1)+1\le4\ell-3$,
so $2r+1\le\fl{\sqrt{4\ell-3}}$, which is the second bound.

(a) The $\ell$-th roots of unity are the $\ell$ powers of a primitive one, so $\card T=\ell-1$. By (d)
with $F=K$, a finite set $S$ as there satisfies $(\card S-1)^2\le\ell-1$, so
$\card S\le\fl{\sqrt{\ell-1}}+1$.

For $j\in J$ and its coordinate $i$, each $x\in T^\iota$ has at most $\fl{\sqrt{\ell-1}}+1$ values
$u\in T$ with $x[i\mapsto u]\in Y_j$, by the bound on $S$. The bijection $(x,u)\mapsto(x[i\mapsto u],x_i)$ of $T^\iota\times T$ counts the pairs with
$x[i\mapsto u]\in Y_j$ in two ways, so $\card{Y_j\cap T^\iota}\,\card T\le
(\fl{\sqrt{\ell-1}}+1)\,\card{T^\iota}$. If the $Y_j$ covered $T^\iota$, summing over $j$ would give
$\card{T^\iota}\card T\le\card J(\fl{\sqrt{\ell-1}}+1)\card{T^\iota}<\card T\card{T^\iota}$, with
$\card{T^\iota}>0$.

(b) Apply (a) with $\iota=\Par N$, $J$ the set of triples $(x,y,z)$ whose map has sparse zeros, at most
$H^3$ of them, and $Y_{(x,y,z)}$ the zero set of that map; the hypothesis of (a) is the definition of
sparse zeros, and \eqref{eq:avoid} gives the inequality.

(c) Apply the admissibility of $t$ to the triple $(x,A,y)$: $g_{t'}(A)=0$ for every $t'$.
\end{proof}

The ratio count is that of the proof of Lemma~2.3 of Kelley and Owen \cite{KelleyOwen2017}, which
states that a trinomial $ax^\alpha+bx^\beta+1$ over $\F_q$, with $ab\ne0$, has at most
$\frac12+\sqrt{\card G}$ roots in a subgroup $G$ of $\F_q^\times$ with $\gcd(\alpha,\beta,\card G)=1$.
Here the count is made in a subgroup of prime order of an arbitrary field, and vanishing coefficients
are treated separately.

\begin{lemma}\label{lem:one-prime}
Let $N\in\N$.
\begin{enumerate}[label=(\alph*)]
\item For every $b\in\N$ there is a prime $\ell>b$ satisfying \eqref{eq:avoid}.
\item For every $\ell\in\N$, with $h=\card{s_\ell}$,
\[
\card{\Pts N\ell}=11N+31+(3N+9)\bigl(5h+\tsub h1\bigr),
\]
which equals $8N+22+(18N+54)h$ if $\ell\ge2$. Moreover
$\card{\Pts N\ell}\le(18N+54)(h+1)\le(18N+54)(2\fl{\log_2\ell}+1)$ and $h\le2\fl{\log_2\ell}$, where
$\fl{\log_20}=0$.
\item Let $N\ne0$, $L=\fl{\log_2N}$, and let $k=74(1+L)$ or $k=6L+6\fl{\log_2L}+106$, where $\fl{\log_20}=0$. There is a
prime $\ell$ with $2^k<\ell<2^{k+1}$ and $N<\ell$ satisfying \eqref{eq:avoid}, and for it, with
$h=\card{s_\ell}$,
\[
\card{\Pts N\ell}=8N+22+(18N+54)h\le8N+22+(36N+108)k .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(b) The missing positions are $4j$ for $1\le j\le N$, so there are $N$ of them and $3N+8$ rungs; as
$1\notin D_N$, $\card{\Par N}=3N+9$. The points are $P,A,B,O,U$, the rungs, $2m=8N+16$ edges, two bases
and, for each parameter, $\tsub h1$ power points and $5h$ gate points, which gives the count. For
$\ell\ge2$ the word is nonempty, so $\tsub h1=h-1$ and the second form follows. If $h=0$ the count is $11N+31\le18N+54$; if $h\ge1$ it is
$8N+22+(18N+54)h\le(18N+54)(h+1)$. The word of $\ell\ge2$ is that of $\fl{\ell/2}$ followed by one or
two letters, and $\fl{\log_2\ell}=\fl{\log_2\fl{\ell/2}}+1$, so $h\le2\fl{\log_2\ell}$ by induction.

We use: if $J,n\in\N$, $J>0$ and $9J^6\le n$, then $J^3(\fl{\sqrt n}+1)<n$. Indeed
$\fl{\sqrt n}\ge3J^3\ge3$, so $J^3(\fl{\sqrt n}+1)\le2J^3\fl{\sqrt n}<\fl{\sqrt n}^2\le n$.

(c) We have $2^L\le N<2^{L+1}$ and $1+L\le N$, as $L<2^L$. Let first $N=1$ and $k=74$. Then
$\ell=2^{74}+2^{73}+2^{72}+2^{27}+1$ is prime, which Lean checks by Lucas certificates with the
\texttt{primality} tactic of Mathlib; by the recursion in the proof of (b) its word has $h=78$ letters,
so $\card{\Pts1\ell}=30+72\cdot78=5646\le30+144\cdot74$, and $5646^3(\fl{\sqrt{\ell-1}}+1)<\ell-1$, as
$\fl{\sqrt{\ell-1}}<181814645670$. In the other cases $k\ge74$, and Bertrand's postulate gives a prime
$\ell$ with $2^k<\ell\le2^{k+1}$, and $\ell\ne2^{k+1}$, since the only prime that is a power of two is
$2\le2^k$. Hence $\fl{\log_2\ell}=k$, $N<2^{L+1}\le2^k<\ell$, and by (b) the count has the displayed
form with $h\le2k$, so it is at most $H'=8N+22+(36N+108)k$. It suffices to show $9H'^6<2^k$: then
$9\card{\Pts N\ell}^6\le\ell-1$, and the inequality above with $J=\card{\Pts N\ell}$, which is
positive, gives \eqref{eq:avoid}. If $k=74(1+L)$ and $N\ge2$, then $L\ge1$, so $12L+106\le k$, and
$k\le128N$ with $N\ge1$ gives $H'\le8N+22+4608N^2+13824N\le18462N^2<2^{15}N^2$, whence
\[
9H'^6<9\cdot2^{90}N^{12}<2^{94}\cdot2^{12(L+1)}=2^{12L+106}\le2^k .
\]
If $k=6L+6L'+106$ with $L'=\fl{\log_2L}$, put $P'=2^{L'+1}$; then $L'\le L<P'$, so $k\le118P'$, and
$N,k\ge1$ give $H'\le174Nk\le20532NP'<2^{15}\cdot2^{L+1}P'=2^{L+L'+17}$, whence
$9H'^6<2^4\cdot2^{6(L+L'+17)}=2^k$.

(a) Let $N'=\max(1,N,b)$ and let $\ell$ be the prime of (c) for $N'$ and $k=74(1+\fl{\log_2N'})$.
Then $\ell>N'\ge b$, and as the count in (b) does not decrease when $N$ grows,
$\card{\Pts N\ell}\le\card{\Pts{N'}\ell}$, so \eqref{eq:avoid} for $N'$ gives it for $N$.
\end{proof}

\section{Exact realisation}\label{sec:planes}

This section proves $\CN N\subseteq\Lch{\prism N\ell}$ for $N>0$ and primes $\ell>N$ satisfying
\eqref{eq:avoid}; \cref{sec:joint} assembles \cref{thm:construction}. For a field $K$ and $x\in\Pts N\ell$ let $f_x$
be the function $t\mapsto g_t(x)$ on $K^{\Par N}$ of \cref{lem:flow}(c); thus $f_A=0$, and $f_x=t_q^a$
with $1<a<\ell$ at a power point of $q$ of exponent $a$. A function $g$ on $K^{\Par N}$ has
\emph{slope} $c\in K$ in $q$ if $g(t')-g(t'')=c(t'_q-t''_q)$ whenever $t',t''$ agree off $q$. If $c\ne0$,
then $g$ has sparse zeros of order $\ell$ (at most one zero in $q$); for every $c$, so has
$t\mapsto t_q^a-g(t)$ for $1<a<\ell$ (each zero $u$ in $q$ solves $u^a-cu-g(t[q\mapsto0])=0$). Hence, if $\ell$ is prime,
$\chr K\mid N$ and $t$ is admissible in the sense of \cref{lem:avoidance}(b), then $f_x(t)\ne f_y(t)$
if $f_x-f_y$ has a nonzero slope in some $q$; $f_x(t)\ne f_z(t)-f_y(t)$ if $f_x$ and $f_z-f_y$ have
different slopes in one $q$; and the \emph{power test} $t_q^a\ne f_z(t)-f_y(t)$ holds at a power point
of $q$ of exponent $a$ if $f_y,f_z$ have slopes in $q$.

Write $\rho(0)=m$ and $\rho(i)=i$ for $0<i<m$; a \emph{rung parameter} is a position
$k\notin D_N\cup\{1\}$, so that $t_{r_k}$ is a coordinate of $t$.

\begin{lemma}\label{lem:separation}
Let $K$ be a field, $\ell$ a prime with $\chr K\mid N$, $t\in K^{\Par N}$ admissible in the sense of
\cref{lem:avoidance}(b), and $f_x=f_x(t)$.
\begin{enumerate}[label=(\alph*)]
\item If $x\ne y$ lie on $X\setminus\{P\}$, then $f_x\ne f_y$.
\item If $x\ne y$ both lie on $Y\setminus\{P\}$ or both on $Z\setminus\{P\}$, then $f_x\ne f_y$.
\item If $x\in X\setminus\{P\}$, $y\in Y\setminus\{P\}$, $z\in Z\setminus\{P\}$ and $f_x=f_z-f_y$, then
some line listed in \cref{sec:prism-def} contains $x$, $y$ and $z$.
\end{enumerate}
\end{lemma}

\begin{proof}
Slopes. Changing $t_{r_k}$ by $\delta$ changes the increment $d_{ci}$ of \cref{lem:flow} by
$\sigma_k\delta(\one_{i=k}-\one_{i=1})$; base parameters do not enter it. In
$f_{e_{ci}}=d_{c0}-t_{b_c}-\sum_{j\le i}d_{cj}$ the change of $d_{c0}$ cancels that of the term $j=0$,
so $f_{e_{ci}}$ changes by $\sigma_k\delta(\one_{i\ge1}-\one_{1\le k\le i})=\sigma_k\delta\,
\one_{\rho(i)<\rho(k)}$. With the other formulas of \cref{lem:flow} this gives the slopes
\[
\begin{array}{c|ccccc}
 & f_{e_{ci}} & f_{r_1} & f_{r_j}\ (j\ne1) & f_{b_c} & f_A,f_B,f_O,f_U\\\hline
\text{rung parameter }k & \sigma_k\one_{\rho(i)<\rho(k)} & \sigma_k & \one_{j=k} & 0 & 0\\
\text{base parameter }b_d & -\one_{c=d} & 0 & 0 & \one_{c=d} & 0
\end{array}
\]
and a power point of $q$ has slope $0$ in every other parameter. Every comparison below sets a slope
$0$ against a slope $\pm1$, so it holds in every characteristic, including $2$.

Positions. As $m$ is even, $\rho(i)\equiv i\pmod2$; $\rho$ is injective, and
$\rho(j)=\rho(i)+1$ only for successive indices. Each $r$ with $2\le r\le m$ and $4\nmid r$ is $\rho(k)$
for a rung parameter $k$, as $4\mid m$. Hence: (I1) if $\rho(i)+2\le\rho(j)$, some rung parameter has
$\rho(i)<\rho(k)\le\rho(j)$ (take $\rho(j)$ or $\rho(j)-1$); (I2) if $\rho(i)+3\le\rho(j)$, such a $k$
avoids any given position (take one of $\rho(j),\rho(j)-1,\rho(j)-2$); (I3) if $j$ does not precede
$i$, some rung parameter has $\rho(k)\le\rho(i)$ or $\rho(j)<\rho(k)$ ($k=0$ if $j\ne0$, and
$\rho(k)=2$ if $j=0$, where $i\ne1$).

(a) The points are $A$, $U$, rungs, bases and power points. A power point of $q$ differs by the power
test (with $y=A$) from every point with a slope in $q$, that is, from all but the other power points
of $q$. These have exponents $1<a<b<\ell$, as $\varepsilon$ increases strictly, and $t_q^a=t_q^b$
would give $t_q^{b-a}=1=t_q^\ell$, hence $t_q=1$ as $\ell$ is prime. Further $f_A=0\ne1=f_U$ and $t_{b_c}\notin\{0,1\}$. A rung $r_i$, $i\ne1$, has slope $1$
in $k=i$, and $r_1$ has slope $\sigma_k$ in every $k$; this separates rungs from $A,U$ and from each
other (use $k=i$ if $i,j\ne1$, and some $k\ne j$ if $i=1$). The slopes in $b_c$ separate bases from
each other and from rungs.

(b) As $f_B=f_O=f_A$ and an edge has slope $-1$ in its own base, edges differ from $B,O$, and edges
of different cycles differ. For $e_{ci}\ne e_{cj}$ of equal parity, say $\rho(i)+2\le\rho(j)$, the $k$ of
(I1) gives $f_{e_{ci}}-f_{e_{cj}}$ slope $\sigma_k$.

(c) Here $y\in\{B\}\cup\{e_{ci}:i\text{ even}\}$ and $z\in\{O\}\cup\{e_{ci}:i\text{ odd}\}$. If $y=B$,
$z=O$, then $f_x=f_A$, so $x=A$ by (a) and $ABO$ is listed. If $y=e_{c0}$, $z=O$, then
$f_x=-f_{e_{c0}}=f_{b_c}$ by \cref{lem:flow}(a), so $x=b_c$ and $b_ce_{c0}O$ is listed. If $y=B$,
$z=e_{ci}$, or $y=e_{ci}$ with $i\ne0$ and $z=O$, then $f_z-f_y$ has slope $\pm1$ both in $b_c$ and,
as $\rho(i)<m$, in the rung parameter $0$; $A$, $U$ and rungs have slope $0$ in $b_c$, bases slope $0$
in $0$, and power points fail the power test. If $y=e_{ci}$, $z=e_{dj}$, $c\ne d$, then $f_z-f_y$ has
slopes $1$ in $b_c$ and $-1$ in $b_d$, whereas each nonpower point of $X$ has slope $0$ in one of them, and power points fail the power test.

Let $y=e_{ci}$, $z=e_{cj}$. If $\{y,z\}=\{e_{c,a-1},e_{ca}\}$, \cref{lem:flow}(b),(c)
read $f_{x_{ca}}=f_z-f_y$, so $x=x_{ca}$ and $x_{ca}e_{c,a-1}e_{ca}$ is listed. Otherwise $\rho(i)$,
$\rho(j)$ have opposite parity and are not successive. Order the two positions by $\rho$: let
$\{i',j'\}=\{i,j\}$ with $\rho(i')<\rho(j')$, so $\rho(i')+3\le\rho(j')$. By the table, $f_z-f_y$ has
slope $\sigma_k$ or $-\sigma_k$ in a rung parameter $k$ with $\rho(i')<\rho(k)\le\rho(j')$, according to
the order of $y$ and $z$, and slope $0$ in every other rung parameter; only whether this slope vanishes
is used. Power points fail the power test. For the others we choose a rung parameter $k$ in which
exactly one of $f_x$ and $f_z-f_y$ has nonzero slope: for $x\in\{A,U,b_0,b_1\}$ by (I1), for $x=r_s$,
$s\ne1$, by (I2) with $\rho(k)\ne\rho(s)$, and for $x=r_1$ by (I3), each applied to $i',j'$.
\end{proof}

The points are placed in several affine planes sharing the points of $X$ at infinity.

\begin{proposition}\label{prop:realization}
Let $K$ be an infinite field, $\ell$ a prime with $\chr K\mid N$, and $t\in K^{\Par N}$ admissible in
the sense of \cref{lem:avoidance}(b). Then $\chr K\in\Lch{\prism N\ell}$.
\end{proposition}

\begin{proof}
Translation. Let a partial linear space on a finite set have each point either common or
private to one plane of a nonempty set $I$; a point lies in plane $i$ if it is common or private to
$i$. Let $v$ assign vectors of $K^3$ with third coordinate $0$ at common and $1$ at private points.
Suppose (F) each plane contains three points on no common line, (C) three distinct collinear points
lie in one plane and have $\det=0$, and (R) three distinct points of one plane with $\det=0$ are
collinear. For $d\in(K^3)^I$ let $v^d$ be $v$ with $d_i$ added at the points private to $i$. On
plane $i$ this is $v\mapsto v+v_3d_i$, which multiplies determinants by $1+(d_i)_3$, so (C) holds for
every $v^d$. As $K$ is infinite, some $d$ avoids the nonzero ones among the finitely many determinant
polynomials in $d$, so it suffices to show that a triple whose determinant vanishes for all $d$ is
collinear. For distinct $y,z$ there are $d$ and $w$ with $\det(w,v^d_y,v^d_z)\ne0$: if $y,z$ lie in
one plane, take $d=0$, as otherwise by (R) every point of that plane would lie on the line through
$y,z$, against (F); if they are private to different planes, take $d$ with $v^d_y=(0,1,0)$,
$v^d_z=(0,0,1)$ and $w=(1,0,0)$. If $x$ is private to a plane $i$ to which neither $y$ nor $z$ is
private, changing $d_i$ alone fixes $v^d_y,v^d_z$ and moves $v^d_x$ to $w$. Consequently every private
point of a triple whose determinant vanishes identically has another private point of the same plane
in the triple. With only three points, all private points must therefore belong to one plane, so the
triple lies in one plane and, at $d=0$, is collinear by (R). Let $M$ be the matroid of the lines, a
triple of (F) lying in no line. For the chosen $d$ the determinant of $v^d$ on distinct triples
vanishes exactly on the triples of a line; as nonzero determinants characterise independent triples,
every pair lies in such a triple and $K^3$ has no four independent vectors, independence in $M$ is
linear independence of $(v^d_e)_{e\in J}$ for every $J$, and $\chr K\in\Lch M$.

The planes of the prism. Take a main plane, private points $(Y\cup Z)\setminus\{P\}$, and one
gate plane with private points $g_0,\dots,g_4$ for each step, with inputs $u,v$ and output $w$. Put
\[
\begin{array}{c}
v_P=(1,0,0),\quad v_x=(f_x,1,0),\quad v_y=(f_y,0,1),\quad v_z=(f_z,1,1),\\
(v_{g_0},\dots,v_{g_4})=\bigl((0,0,1),(0,1,1),(0,f_u^{-1},1),(-1,0,1),(-f_v,0,1)\bigr)
\end{array}
\]
for $x,y,z$ on $X,Y,Z$ off $P$. As $u,v\in X\setminus\{P,A,U\}$, \cref{lem:separation}(a) gives
$f_u,f_v\notin\{0,1\}$, so the gate vectors are distinct, and $f_w=f_uf_v$ by \cref{lem:flow}(c). (F) holds
with $P$, $A$ and a private point, as $X$ is the only listed line through $P,A$. For (C), each listed line has a nonzero vector orthogonal to its
points: $(0,0,1),(0,1,0),(0,1,-1)$ for $X,Y,Z$; $(1,-f_x,-f_y)$ for a transversal $xyz$ ($ABO$, vertex
and transfer lines), as $f_x=f_z-f_y$ by \cref{lem:flow}; and $(1,0,0)$, $(0,1,0)$, $(1,-1,1)$,
$(1,-f_u,1)$, $(1,-f_v,f_v)$, $(1,-f_w,f_v)$ for $g_0g_1g_2A$, $g_0g_3g_4P$, $g_1g_3U$, $g_2g_3u$,
$g_1g_4v$, $g_2g_4w$. Reading $(a,b,1)$ as the affine point $(a,b)$ and $(a,b,0)$ as a direction, the
lines $g_1g_3,g_2g_3,g_1g_4,g_2g_4$ have directions $(1,1),(f_u,1),(f_v,1),(f_uf_v,1)$.

For (R), let $x,y,z$ be distinct in one plane with $\det=0$. Three common points lie on $X$. Two
common points and a private one never qualify, as $\det(v_P,v_x,(a,b,1))=1$ and $\det(v_x,v_{x'},(a,b,1))=f_x-f_{x'}\ne0$ by
\cref{lem:separation}(a). For $c$ common, $y\in Y$, $z\in Z$, $c\ne P$ as $\det(v_P,v_y,v_z)=-1$, and
the determinant $f_z-f_y-f_c$ vanishes only on a listed line by \cref{lem:separation}(c). For $c$ common
and $y,z$ two private points otherwise, $v_y\ne v_z$ by \cref{lem:separation}(b) or the gate vectors,
and a listed line through $y,z$ has a common point $c'$ ($P$, $A$, $U$, $u$, $v$ or $w$); $v_c$ and $v_{c'}$
lie in the span of $v_y,v_z$, so $\det(v_c,v_y,v_{c'})=0$ and $c=c'$ by the previous case. In the main
plane three private points not on one of $Y,Z$ include two on one, with $\det=\pm(f-f')\ne0$ by
\cref{lem:separation}(b). Three gate points: with $c'$ for $y,z$, $\det(v_x,v_y,v_{c'})=0$, so $c',x,y$ are
collinear, on the line through $c',y$, which contains $z$. The translation step applies.
\end{proof}

\subsection{The ordered-group conclusion}\label{sec:joint}

We assemble the construction and prove \cref{thm:main}. For $C\subseteq\N$, a \emph{witness
for $C$} is a matroid $M$ on some $\nset n$ with full ground, simple of rank three, with
$\Hch M=(C,C,C,C)$, such that for every linearly ordered abelian group $R$ and every $R$-valued
matroid valuation $\nu$ of $M$ some $a\colon\nset n\to R$ satisfies $\Lb{\init M\nu a}\subseteq C$.
For a bijection $e\colon E\to E'$ let $e(M)$ be the matroid on $E'$ whose ground set and independent
sets are the images of those of $M$.

\begin{theorem}\label{thm:construction}
\begin{enumerate}[label=(\alph*)]
\item For every $N\in\N$ there is a prime $\ell>N$ satisfying \eqref{eq:avoid}. If $N\ne0$ and
$\ell>N$ is a prime satisfying \eqref{eq:avoid}, then $\prism N\ell$ has full ground, is simple of
rank three, its four characteristic sets equal $\CN N$, and for every linearly ordered abelian group
$R$ and every $R$-valued matroid valuation $\nu$ of $\prism N\ell$ there is $a\colon\Pts N\ell\to R$
with $\Lb{\init{\prism N\ell}\nu a}\subseteq\CN N$.
\item $\card{\Pts12}=102$, and there is a witness $M$ for $\varnothing$ on $\nset{102}$; thus for
every linearly ordered abelian group $R$ and every $R$-valued matroid valuation $\nu$ of $M$ some
$a\colon\nset{102}\to R$ satisfies $\Lb{\init M\nu a}=\varnothing$.
\item Let $C\subseteq\PP$ be finite and $N=\prod_{p\in C}p$. If $\ell>N$ is a prime satisfying
\eqref{eq:avoid}, there is a witness for $C$ on $\nset n$ for some
$n\le(18N+54)(2\fl{\log_2\ell}+1)$.
\item Let $C$ and $N$ be as in (c), $L=\fl{\log_2N}$, and let $k=74(1+L)$ or
$k=6L+6\fl{\log_2L}+106$, where $\fl{\log_20}=0$. There is a prime $\ell$ with
$2^k<\ell<2^{k+1}$ such that, with $h=\card{s_\ell}$,
\[
\card{\Pts N\ell}=8N+22+(18N+54)h\le8N+22+(36N+108)k,
\]
and there is a witness for $C$ on $\nset{\card{\Pts N\ell}}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) The first sentence is \cref{lem:one-prime}(a) with $b=N$; full ground, simplicity and rank three
are \cref{lem:prism}(ii). By \cref{prop:bases}(i) and $N\ne0$, $\Lb S\subseteq\CN N$ whenever
$\fD\subseteq S\subseteq\bases{\prism N\ell}$, and $\Lch{\prism N\ell}\subseteq\CN N$. Let
$p\in\CN N$. Then $p\le N<\ell$, so $\ell\ne0$ in the infinite field $\Fbar p$, where a root of the
cyclotomic polynomial $\Phi_\ell$ is a primitive $\ell$-th root of unity; as $\chr\Fbar p=p$ divides
$N$, \cref{lem:avoidance}(b) gives an admissible $t$, and \cref{prop:realization} gives
$p\in\Lch{\prism N\ell}$. Hence $\Lch{\prism N\ell}=\CN N$. By \cref{prop:bases}(ii), as $\ell\ge2$,
every valuation $\nu$, with values in any linearly ordered abelian group and in particular in $\Z$, has
a weight $a$ with $\fD\subseteq\init{\prism N\ell}\nu a\subseteq\bases{\prism N\ell}$, whence
$\Lb{\init{\prism N\ell}\nu a}\subseteq\CN N$; and the second sentence of \cref{prop:transfer}(d)
with $\mathcal G=\fD$ and $C=\CN N\subseteq\PP$ gives the four equalities.

For (b) to (d) we transport the prism: if $N\ne0$, $\ell\ge2$ and $\Lch{\prism N\ell}=\CN N$, then
for a bijection $e\colon\Pts N\ell\to\nset n$ with $n=\card{\Pts N\ell}$ the matroid $e(\prism N\ell)$
is a witness for $\CN N$, since $e$ carries realisations, valuations and initial families of
$\prism N\ell$ to those of $e(\prism N\ell)$, so that \cref{lem:prism}(ii), \cref{prop:bases} and
\cref{prop:transfer}(c), (d) apply as in (a).

(b) The word $s_2$ is the single letter $\mathsf d$, so $h=1$ and \cref{lem:one-prime}(b) gives
$\card{\Pts12}=8+22+72=102$. As $\CN1=\varnothing$, \cref{prop:bases}(i) with $N=1$ gives
$\Lch{\prism12}=\varnothing=\CN1$, and the transport with $\ell=2$ gives a witness for $\varnothing$
on $\nset{102}$; an inclusion in $\varnothing$ is an equality. Neither (a) nor \eqref{eq:avoid}
enters.

(c), (d) A prime dividing $N$ divides, hence equals, one of the factors, so $N\ne0$ and $\CN N=C$.
In (c), (a) gives $\Lch{\prism N\ell}=\CN N$, and $\ell\ge2$, so the transport gives a witness for $C$
on $\nset n$ with $n=\card{\Pts N\ell}$, and by \cref{lem:one-prime}(b), with $h=\card{s_\ell}$,
$n\le(18N+54)(h+1)\le(18N+54)(2\fl{\log_2\ell}+1)$. In (d), \cref{lem:one-prime}(c) gives a prime
$\ell$ with $2^k<\ell<2^{k+1}$ and $N<\ell$ satisfying \eqref{eq:avoid}, with the displayed count, and
the argument of (c) gives the witness on $\nset{\card{\Pts N\ell}}$.
\end{proof}

For the linear characteristic set alone, K$\Lambda$RMA Research \cite[\S B]{Karma2026} state simple
orientable matroids of rank three with linear characteristic set $C$, and with
$\{0\}\cup(\PP\setminus C)$, on $16\fl{\log_2N}+10s_2(N)+3\le26\fl{\log_2N}+13$ points, where
$N=\prod_{p\in C}p$ and $s_2(N)$ is the number of binary digits $1$ of $N$.

\begin{proof}[Proof of \cref{thm:main}]
Let $C\subseteq\PP$ be finite and $N=\prod_{p\in C}p$; then $N\ne0$ and $\CN N=C$. If $C=\varnothing$,
let $\ell=2$; then $N=1$, $\card{\Pts N\ell}=102$ and $\Lch{\prism N\ell}=\CN N$ as in the proof of
(b). Otherwise \cref{thm:construction}(a) gives a prime $\ell>N$ satisfying \eqref{eq:avoid} and
$\Lch{\prism N\ell}=\CN N$. Let $e\colon\Pts N\ell\to\nset n$ be a bijection with
$n=\card{\Pts N\ell}$, $M=e(\prism N\ell)$ and $\fD'$ the set of images $e(U)$ of the members $U$ of
$\fD$. By the transport, $M$ is a witness for $C$, and $\fD'\subseteq\bases M$ by
\cref{prop:bases}(i). If $\fD'\subseteq S\subseteq\bases M$, then $S'=\{U:e(U)\in S\}$ satisfies
$\fD\subseteq S'\subseteq\bases{\prism N\ell}$ and $\Lb S\subseteq\Lb{S'}$, as $v\circ e$ realises $S'$
whenever $v$ realises $S$; so $\Lb S\subseteq\CN N=C$ by \cref{prop:bases}(i). Finally, for a
valuation $\nu$ of $M$, \cref{prop:bases}(ii) applied to $U\mapsto\nu(e(U))$ gives $a$ with
$\fD\subseteq\init{\prism N\ell}{\nu\circ e}a$, and then $\fD'\subseteq\init M\nu{a\circ e^{-1}}$.
\end{proof}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

@misc{clarelab2026math,
  author    = {{clareLab}},
  shortauthor = {{ClareLab}},
  title     = {{clareLab/math}},
  howpublished = {GitHub repository, batch B0178 at commit 53beba2c and batch B0181 at commit 5c3f73c2},
  year      = {2026},
  url       = {https://github.com/clareLab/math}
}

@misc{li2026math,
  author    = {Yifeng Li},
  title     = {{yifen9/math}},
  howpublished = {GitHub repository},
  year      = {2026},
  url       = {https://github.com/yifen9/math}
}

@article{CartwrightVarghese2024,
  author = {Cartwright, Dustin and Varghese, Dony},
  title = {Characteristic sets of matroids},
  journaltitle = {European Journal of Combinatorics},
  volume = {118}, date = {2024}, eid = {103939},
  doi = {10.1016/j.ejc.2024.103939},
  eprinttype = {arxiv}, eprint = {2212.00095v2}, eprintclass = {math.CO}
}

@article{BollenDraismaPendavingh2018,
  author = {Bollen, Guus P. and Draisma, Jan and Pendavingh, Rudi},
  title = {Algebraic matroids and {Frobenius} flocks},
  journaltitle = {Advances in Mathematics}, volume = {323},
  date = {2018}, pages = {688--719}, doi = {10.1016/j.aim.2017.11.006},
  eprinttype = {arxiv}, eprint = {1701.06384v4}, eprintclass = {math.CO}
}

@thesis{Bollen2018,
  author = {Bollen, Guus Pieter},
  title = {{Frobenius} Flocks and Algebraicity of Matroids},
  type = {phdthesis}, institution = {Technische Universiteit Eindhoven},
  location = {Eindhoven}, date = {2018}, isbn = {978-90-386-4650-3},
  url = {https://www.math.ru.nl/~bosma/Students/GuusBollenPhD.pdf}
}

@book{Oxley2011,
  author = {Oxley, James}, title = {Matroid Theory}, edition = {2},
  series = {Oxford Graduate Texts in Mathematics}, number = {21},
  publisher = {Oxford University Press}, location = {Oxford}, date = {2011},
  isbn = {9780198566946}, doi = {10.1093/acprof:oso/9780198566946.001.0001}
}

@article{Kahn1982,
  author = {Kahn, Jeff}, title = {Characteristic sets of matroids},
  journaltitle = {Journal of the London Mathematical Society}, series = {2},
  volume = {26}, number = {2}, date = {1982-10}, pages = {207--217},
  doi = {10.1112/jlms/s2-26.2.207}
}

@article{KelleyOwen2017,
  author = {Kelley, Zander and Owen, Sean W.},
  title = {Estimating the number of roots of trinomials over finite fields},
  journaltitle = {Journal of Symbolic Computation}, volume = {79},
  part = {1}, date = {2017}, pages = {108--118},
  doi = {10.1016/j.jsc.2016.08.008},
  eprinttype = {arxiv}, eprint = {1510.01758v4}, eprintclass = {math.NT}
}

@online{BercziEtAl2026,
  author = {B{\'e}rczi, Krist{\'o}f and Geh{\'e}r, Bogl{\'a}rka and Imolay, Andr{\'a}s and
            Lov{\'a}sz, L{\'a}szl{\'o} and Padr{\'o}, Carles and Schwarcz, Tam{\'a}s},
  title = {Interaction between skew-representability, tensor products,
           extension properties, and rank inequalities},
  date = {2026-10-05}, version = {2}, eprinttype = {arxiv},
  eprint = {2507.10709v2}, eprintclass = {math.CO},
  url = {https://arxiv.org/abs/2507.10709v2}
}

@online{Karma2026,
  author = {{K$\Lambda$RMA Research}},
  title = {Characteristic spectra of orientable matroids},
  version = {1.0.3}, date = {2026},
  url = {https://github.com/karma012382/matroid-char-spectra-lean4-v1/tree/2d4739dac5c62730f17d43481b1d7a73d215c022}
}

@article{Gordon1988,
  author = {Gordon, Gary}, title = {Algebraic characteristic sets of matroids},
  journaltitle = {Journal of Combinatorial Theory, Series B},
  volume = {44}, number = {1}, date = {1988}, pages = {64--74},
  doi = {10.1016/0095-8956(88)90096-2}
}

@article{Brylawski1982,
  author = {Brylawski, Tom},
  title = {Finite prime-field characteristic sets for planar configurations},
  journaltitle = {Linear Algebra and its Applications}, volume = {46},
  date = {1982}, pages = {155--176},
  doi = {10.1016/0024-3795(82)90033-7}
}

@online{CartwrightSlides2021,
  author = {Cartwright, Dustin}, title = {Characteristic sets of matroids},
  organization = {University of Tennessee, Knoxville}, type = {Lecture slides},
  date = {2021-12-17}, pagetotal = {18},
  url = {https://web.math.utk.edu/~dcartwr1/slides/characteristic-sets.pdf}
}

@article{Cartwright2018,
  author = {Cartwright, Dustin},
  title = {Construction of the {Lindstr{\"o}m} valuation of an algebraic extension},
  journaltitle = {Journal of Combinatorial Theory, Series A},
  volume = {157}, date = {2018}, pages = {389--401},
  doi = {10.1016/j.jcta.2018.03.003}, eprinttype = {arxiv},
  eprint = {1704.08671v3}, eprintclass = {math.CO}
}

@online{Pendavingh2018,
  author = {Pendavingh, Rudi},
  title = {Field extensions, Derivations, and Matroids over Skew Hyperfields},
  date = {2018-04-20}, version = {3}, eprinttype = {arxiv},
  eprint = {1802.02447v3}, eprintclass = {math.CO},
  url = {https://arxiv.org/abs/1802.02447v3}
}

@article{BollenCartwrightDraisma2022,
  author = {Bollen, Guus P. and Cartwright, Dustin and Draisma, Jan},
  title = {Matroids over one-dimensional groups},
  journaltitle = {International Mathematics Research Notices},
  volume = {2022}, number = {3}, date = {2022}, pages = {2298--2336},
  doi = {10.1093/imrn/rnaa175}, eprinttype = {arxiv},
  eprint = {1812.08692v2}, eprintclass = {math.CO}
}

@article{KuhnePendavinghYashfe2023,
  author = {K{\"u}hne, Lukas and Pendavingh, Rudi and Yashfe, Geva},
  title = {Von {Staudt} constructions for skew-linear and multilinear matroids},
  journaltitle = {Combinatorial Theory}, volume = {3}, number = {1},
  date = {2023}, eid = {16}, doi = {10.5070/C63160429},
  eprinttype = {arxiv}, eprint = {2012.07361v1}, eprintclass = {math.CO}
}

@online{Ganz2026,
  author = {Ganz, David}, title = {Multilinear characteristic sets of matroids},
  date = {2026-12-16}, version = {1}, organization = {Hexagon 2612.03102v1},
  url = {https://hexagonmath.org/2612.03102v1}
}

@online{LarsonLe2026,
  author = {Larson, Matt and Le, Tuong},
  title = {Duals of algebraic matroids need not be algebraic},
  date = {2026-09-02}, version = {1},
  eprinttype = {arxiv}, eprint = {2609.02834v1}, eprintclass = {math.CO},
  url = {https://arxiv.org/abs/2609.02834v1}
}

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

The main results of this paper are derived from five results of the repository \cite{clarelab2026math}. In
batch \href{https://github.com/clareLab/math/tree/\rev/batches/B0178}{\texttt{B0178}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}), the second part of
the result \texttt{R0457} is \cref{thm:main} with the clauses on $\fD$ replaced by
$\Lb{\init M\nu a}\subseteq C$. In batch
\href{https://github.com/clareLab/math/tree/\revb/batches/B0181}{\texttt{B0181}} (commit
\href{https://github.com/clareLab/math/tree/\revb}{\texttt{\StrLeft{\revb}{8}}}),
\cref{thm:spectra,thm:prescription} are derived from the result \texttt{R0464},
\cref{prop:reciprocal} is \texttt{R0463}, and parts (a) and (b) of \cref{thm:arithmetic} are
\texttt{R0465} and \texttt{R0466}. The Lake project
\href{https://github.com/yifen9/math/tree/main/papers/P0058/lean}{\texttt{papers/P0058/lean}} of
\cite{li2026math}, which requires \texttt{B0178}, serves \cref{thm:main} and the finite-set
construction of \cref{sec:prism,sec:roots,sec:planes}; the Lake project
\href{https://github.com/yifen9/math/tree/main/papers/P0058/lean-spectra}{\texttt{papers/P0058/lean-spectra}},
which requires \texttt{B0181}, serves the classification, the prescription, the cofinite results
and the arithmetic results.

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them. A path such as \texttt{B0181/Statements/Main.lean} denotes the file
\path{batches/B0181/B0181/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\revb}{\texttt{\StrLeft{\revb}{8}}}, the commit of the
tag \texttt{B0181}, and the names in it are relative to the namespace \texttt{B0181}. A path such as
\texttt{B0178/Statements/Main.lean} denotes the file \path{batches/B0178/B0178/Statements/Main.lean}
of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, the commit of the tag
\texttt{B0178}, and the names in it are relative to the namespace \texttt{B0178}; batch \texttt{B0181}
contains an unchanged copy of each such file that it uses. A path such as
\texttt{P0058Spectra/Theorems.lean} denotes the file
\path{papers/P0058/lean-spectra/P0058Spectra/Theorems.lean} of \cite{li2026math}, a Lake project that
requires batch \texttt{B0181}, with names relative to the namespace \texttt{P0058Spectra}; a path such
as \texttt{P0058/Theorems.lean} denotes the file \path{papers/P0058/lean/P0058/Theorems.lean} of
\cite{li2026math}, a Lake project that requires batch \texttt{B0178}, with names relative to the
namespace \texttt{P0058}. Rows naming \texttt{B0181/} or \texttt{P0058Spectra/} paths are thus
declarations of batch \texttt{B0181} and of \path{papers/P0058/lean-spectra}, rows naming only
\texttt{B0178/} or \texttt{P0058/} paths are declarations of batch \texttt{B0178} and of
\path{papers/P0058/lean}, and the row of \cref{cor:equal-sets} uses both. A path such as
\path{Mathlib/NumberTheory/Bertrand.lean} denotes that file of Mathlib at the commit
\texttt{fc4f59e5} recorded in the \path{lake-manifest.json} of both projects. A declaration written
with the mark \texttt{private} is a private declaration of the file named with it.

\input{leanmap}

\end{document}